%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,tikz,booktabs}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!35!black,
  urlcolor=blue!45!black]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={From Forbidden Families to Single Forbidden Hypergraphs},
  pdfauthor={Heng Li, Xizhi Liu},
  pdfsubject={Extremal hypergraph theory}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[enumerate,1]{label=\textnormal{(\roman*)}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\crefname{claim}{Claim}{Claims}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\crefname{question}{Question}{Questions}
\crefname{appendix}{Appendix}{Appendices}
\crefname{equation}{}{}
\creflabelformat{equation}{#2\textup{(#1)}#3}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\cR}{\mathcal R}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\xx}{\boldsymbol{x}}

\newcommand{\pp}{\boldsymbol{Q}}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\type}{type}
\newcommand{\Syst}{\mathcal S}
\newcommand{\R}{\mathfrak R}
\newcommand{\C}{\mathcal C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Alg}{\overline{\Q}\cap\mathbb R}

\newcommand{\sg}{\mathrm{sg}}
\newcommand{\vp}{\mathrm{vp}}

\newcommand{\aside}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newenvironment{prop}{\begin{proposition}}{\end{proposition}}
\newcommand{\hchi}{\chi_{\mathrm s}}

\newcommand{\ch}{\mathrm{ch}}

\title{From Forbidden Families to Single Forbidden Hypergraphs}
\author{%
  Heng Li\thanks{School of Mathematics, Shandong University, Jinan, China,
    and Extremal Combinatorics and Probability Group (ECOPRO),
    Institute for Basic Science (IBS), Daejeon, South Korea.
    Email: \href{mailto:heng.li@sdu.edu.cn}{\texttt{heng.li@sdu.edu.cn}}.}
  \and
  Xizhi Liu\thanks{School of Mathematical Sciences,
    University of Science and Technology of China, Hefei, China.
    Email: \href{mailto:liuxizhi@ustc.edu.cn}{\texttt{liuxizhi@ustc.edu.cn}}.}%
}
\date{}

\begin{document}
\maketitle

\input{sections/introduction}
\input{sections/repr}
\input{sections/classes}
\input{sections/product}
\input{sections/axis}
\input{sections/simultaneous}
\input{sections/reduction}
\input{sections/assembly}
\input{sections/links}
\input{sections/relations}
\input{sections/grid}
\input{sections/scalar}
\input{sections/rows}
\input{sections/physical}
\input{sections/facets}
\input{sections/consequences}

\section*{Declaration on the use of AI}
Generative AI was used to develop and check arguments and to prepare and revise the manuscript.

\phantomsection
\pdfbookmark[1]{References}{references}

\input{bibliography}
\appendix
\input{sections/strip}
\input{sections/palette}
\input{sections/interpolation}
\input{sections/roots}

\input{sections/tensor}

\end{document}

%% file: sections/introduction.tex
\begin{abstract}
Let $r\ge3$ and let $\F$ be a finite nonempty family of $r$-graphs,
each with at least one edge. We construct a connected $r$-graph
whose uniform Tur\'an densities determine the corresponding densities
of $\F$ by explicit maps depending on an order bound. A second
construction encodes the ordinary density in every nondegenerate
test by fixed maps preserving transcendence and the field generated
by each algebraic input. We can also prescribe $\binom{r+1}{2}-2$
densities independently within fixed intervals whenever the values
are polynomial-time computable.
\end{abstract}

\section{Introduction}

How much information is lost when we replace a finite family of
forbidden hypergraphs by a single forbidden hypergraph? To make this
question precise, let $\F$ be a nonempty family of $r$-uniform
hypergraphs, or \emph{$r$-graphs}, each with at least one edge.
The \emph{Tur\'an number} $\ex(n,\F)$ is the maximum number of edges
in an $\F$-free $r$-graph on $n$ vertices. Here $\F$-free means
containing no member of $\F$ as a subgraph. By the averaging
argument of Katona, Nemetz, and Simonovits~\cite{KNS}, the limit
\begin{align*}
 \pi(\F)\coloneqq\lim_{n\to\infty}\frac{\ex(n,\F)}{\binom nr}
\end{align*}
exists. We call it the \emph{Tur\'an density} of $\F$.
We abbreviate $\pi(\{H\})$ to $\pi(H)$ and
use the same convention for the other densities below.

For graphs the Erd\H{o}s--Stone--Simonovits theorem~\cite{ErSimon,ErStone}
gives $\pi(\F)=\pi(F)$ for any member $F$ of minimum chromatic number.
Already for triples, forbidding two hypergraphs together can give a
strictly smaller density than forbidding either one alone. Balogh~\cite{Balogh}
found the first nonprincipal family of triple systems, answering a
question of Mubayi and R\"odl~\cite{MRnon}. Mubayi and
Pikhurko~\cite{MPnon} constructed nonprincipal pairs for every $r\ge3$.

Could some other $r$-graph have the required density? More generally,
Baber and Talbot~\cite[Question~31]{BT} asked how many forbidden
graphs are needed to realize a given density (see also
Pikhurko~\cite[Question~26]{Ppatterns}). Whether one always suffices
remains open.

Several arithmetic properties first found for families are now
known for single forbidden graphs. Baber and Talbot~\cite{BT}
obtained an irrational density for a finite family of $3$-graphs,
and Yan and Peng~\cite{YP} obtained one for a single $3$-graph.
For each $r\ge3$, Liu and Pikhurko~\cite{LPdegree} proved that
the algebraic degrees are unbounded for finite families, and
Ai, Ding, Liu, and Yang~\cite{ADLY} proved this for single $r$-graphs.
Xiao and Yang~\cite{XYfields} showed that the density of a single
$r$-graph can generate any prescribed number field contained in
$\mathbb R$.

We study what happens if we allow an explicit, strictly increasing
change of variable. For example, given a family of triples, we
construct one connected triple system whose ordinary density
determines the ordinary density of the family and whose codegree
density determines its codegree density. The maps depend on a bound
on the orders of the forbidden graphs. In a second construction we
fix the maps once and for all. Either output density then determines
the \emph{ordinary} density of the family. Both statements hold
simultaneously for all the nondegenerate tests defined below.

\subsection{Uniform Tur\'an densities}

Throughout, unless specified otherwise, $r\ge3$ and $\F$ is finite
and nonempty, with an edge in each member. We identify a graph $H$
with its edge set, write $v(H)=|V(H)|$, and take copies to be
injective but not necessarily induced. Write $[r]=\{1,\ldots,r\}$
and let $\binom Vj$ denote the family of $j$-subsets of $V$.

We can measure edge density on a restricted set of ordered tuples.
A \emph{test system} $\cS\subseteq 2^{[r]}$ specifies which groups
of coordinates we may restrict. For each $S\in\cS$ choose an arbitrary
relation $Q_S\subseteq V^S$. The tuples passing all the tests form the set
\begin{align*}
 K_{\cS}(\pp)\coloneqq
 \bigl\{\xx\in V^r\colon x_1,\ldots,x_r\text{ are distinct and }\xx|_S\in Q_S\text{ for all }S\in\cS\bigr\}.
\end{align*}
An $r$-graph $G$ on $V$ is \emph{$(d,\eta,\cS)$-dense} if for every choice of $\pp=(Q_S)_{S\in\cS}$,
\begin{align}
 \bigl|\{\xx\in K_{\cS}(\pp)\colon \{x_1,\ldots,x_r\}\in G\}\bigr|
 \ge d|K_{\cS}(\pp)|-\eta |V|^r. \label{eq:test}
\end{align}
The \emph{$\cS$-uniform Tur\'an density} $\pi_{\cS}(\F)$ is the supremum of all $d\in[0,1]$ such that for every $\eta>0$ there are arbitrarily large $\F$-free $(d,\eta,\cS)$-dense $r$-graphs.

With no tests we recover ordinary Tur\'an density. A single test on
the first $\ell$ coordinates, $1\le\ell<r$, gives the minimum
$\ell$-degree Tur\'an density
\begin{align*}
 \pi_{\{[\ell]\}}(\F)
 =\lim_{n\to\infty}\max_{\substack{v(G)=n\\G\text{ is }\F\text{-free}}}
 \frac{\delta_\ell(G)}{\binom{n-\ell}{r-\ell}},
\end{align*}
where $\delta_\ell(G)$ is the least number of edges through an
$\ell$-set. Lo and Markstr\"om~\cite{LoM} proved the existence of
this limit. We derive its equivalence with~\eqref{eq:test} by sampling
after \cref{gf:sample}. At the two extremes, $\ell=1$ gives ordinary
density and $\ell=r-1$ gives \emph{codegree density}, denoted by
$\gamma(\F)$.

Testing all $j$-sets of positions gives uniform density with respect
to $j$-graphs, for $1\le j<r$. This is the equivalence of Reiher,
R\"odl, and Schacht~\cite[Proposition~2.5]{RRS}, whose proof also
applies to finite families. For instance, when $r=3$ and $j=1$,
we test triples in $X_1\times X_2\times X_3$ for arbitrary vertex
sets $X_1,X_2,X_3$. See Reiher~\cite{Reiher} for further background.

\subsection{Simultaneous transfer}

Two parameters of the test system determine the change of variable.
To define them, observe that a test on $S$ can incorporate any test
on a subset of $S$. Thus, by~\cite[Proposition~2.4]{RRS}, passing
to the downward closure
\begin{align*}
 \cL\coloneqq\{\varnothing\}\cup\{A\subseteq[r]\colon A\subseteq S\text{ for some }S\in\cS\}
\end{align*}
does not change the density.

If $\cL$ contains every $(r-1)$-set, then $\pi_{\cS}(\F)=0$.
Indeed, fix $F\in\F$ and count its injective copies in a
$(d,\eta,\cS)$-dense $G$ on $n$ vertices. Fix the images of all
vertices outside one edge. Each remaining edge condition and each
restriction enforcing injectivity with the fixed vertices now
involves only a proper subset of that edge. We may therefore use
\cref{eq:test} to replace its indicator by $d$ at a cost of at most
$\eta n^{v(F)}$ after summing over the fixed images. Repeating this
for all edges gives at least $d^{|F|}(n)_{v(F)}-|F|\eta n^{v(F)}$
copies, where $(n)_a=n(n-1)\cdots(n-a+1)$. For $d>0$ this is positive
once $\eta$ is sufficiently small and $n$ is sufficiently large.

We call every other system \emph{nondegenerate}. For such a system put
\begin{align*}
 t=t(\cS)&\coloneqq\min\{|A|\colon A\subseteq[r],\ A\notin\cL\},&
 k&\coloneqq\binom rt,&
 s&\coloneqq\left|\cL\cap\binom{[r]}t\right|.
\end{align*}
We call $t$ the \emph{level} of $\cS$. It is the first size at which
a test is missing. Of the $k$ sets of that size, exactly $s$ are
tested. The second parameter is the exponent
\begin{align*}
 p=p(\cS)\coloneqq k-\max\{s,1\}.
\end{align*}
In particular, $1\le t\le r-1$ and $1\le p\le k-1$. For integers $q,p\ge1$ define
\begin{align}
 J_{q,p}(a)\coloneqq 1-\bigl(q+(1-a)^{-1/p}\bigr)^{-p}
 \quad (0\le a<1),\qquad J_{q,p}(1)\coloneqq1. \label{eq:map}
\end{align}

\begin{theorem}[Simultaneous transfer]\label{main}
For every $r\ge3$ and $n_0\ge r$ there are positive integers $q_1,\ldots,q_{r-1}$ with the following property. For every finite nonempty family $\F$ of $r$-graphs, each having an edge and at most $n_0$ vertices, there is a single connected $r$-graph $H$ such that
\begin{align}
 \pi_{\cS}(H)=J_{q_t,p}\bigl(\pi_{\cS}(\F)\bigr)
 \qquad\text{for every nondegenerate }\cS\subseteq 2^{[r]}, \label{eq:main}
\end{align}
where $t=t(\cS)$ and $p=p(\cS)$. One may take $q_{r-1}$ sufficiently large and then, in decreasing order of $t$, take each $q_t$ sufficiently large depending on $r,n_0$ and the preceding choices. The thresholds and the construction are effective.
\end{theorem}

The construction requires no prior knowledge of the densities.
In the degenerate case both densities vanish. In every other case,
a change of coordinates turns~\eqref{eq:main} into the translation
\begin{align}
 (1-\pi_{\cS}(H))^{-1/p}=q_t+(1-\pi_{\cS}(\F))^{-1/p}. \label{eq:shift}
\end{align}
Indeed, a random injection of $V(F)$ into a sufficiently large
$\F$-free host misses at least one edge of $F$. Thus
$\pi_{\cS}(\F)\le\pi(\F)\le1-1/|F|$ for every $F\in\F$, so both
sides are finite. In particular, the output determines the input.

For triples, \cref{tab:triples} lists the maps for all tests up to
permutation. The same $H$ satisfies
\begin{align*}
 \pi(H)=1-\frac{1}{(q_1+1/\sqrt{1-\pi(\F)})^2}
 \qquad\text{and}\qquad
 \gamma(H)=1-\frac{1-\gamma(\F)}{1+q_1(1-\gamma(\F))}.
\end{align*}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llcccc@{}}
\toprule
Tests & Density & $t$ & $s$ & Theorem~\ref{main} & Class in Theorem~\ref{th:program}\\
\midrule
$\varnothing$ & Ordinary & 1 & 0 & $J_{q_1,2}$ & $V_{3,1}$\\
$\{1\}$ & Minimum vertex degree & 1 & 1 & $J_{q_1,2}$ & $V_{3,1}$\\
$\{1\},\{2\}$ & Two singleton tests & 1 & 2 & $J_{q_1,1}$ & $V_{3,2}$\\
$\{1,2\}$ & Codegree & 1 & 2 & $J_{q_1,1}$ & $V_{3,2}$\\
$\{1\},\{2\},\{3\}$ & Uniform & 2 & 0 & $J_{q_2,2}$ & $A$\\
$\{1\},\{2,3\}$ & Vertex--pair & 2 & 1 & $J_{q_2,2}$ & $A$\\
$\{1,2\},\{1,3\}$ & Cherry & 2 & 2 & $J_{q_2,1}$ & $C_3$\\
\bottomrule
\end{tabular}
\caption{The transfers for triples. The first column lists the maximal
nonempty tests up to permutation. The last column groups systems
that receive the same value in Theorem~\ref{th:program}.}\label{tab:triples}
\end{table}

For the single test $\cS=\{[\ell]\}$, Ai, Ding, Liu, and
Yang~\cite[Theorem~1.1]{ADLY} obtained $J_{1,r-\ell}$ by tree
suspensions. Starting with one forbidden graph and fixing $\ell$,
iteration gives $J_{q,r-\ell}$. Theorem~\ref{main} allows a finite
family as input and realizes the maps for all $\ell$ and every
other nondegenerate system on the same graph. Here $q_1$ may
depend on $n_0$.

\paragraph{Relation to the earlier version.}
In the earlier version of this paper~\cite[Theorems~1.1 and~1.2]{LLearlier},
we used separate constructions for several densities. For triples,
for instance, we obtained one graph for all tests with support of
size two, including codegree, and another for the cherry test.
Theorem~\ref{main} gives one connected graph for all nondegenerate
tests at once, in every uniformity $r\ge3$. For ordinary density
the earlier construction used $\Phi_{q,r}$, which we retain
separately in Proposition~\ref{prop:root} of Appendix~\ref{app:roots}.
The algebraic properties of that map are given
in~\cite[Proposition~7.1]{LLearlier}.

\subsection{Transferring the ordinary density}

Can we dispense with the bound $n_0$? We can if we ask each
test to recover the same input, namely $\pi(\F)$. In fact, the
uniformity of the output may differ from that of the input.
We indicate uniformities by superscripts and allow the empty
input family, with ordinary density one.

\begin{theorem}[Simultaneous numerical transfer]\label{th:main}
There is a computable strictly increasing homeomorphism
$h\colon[0,1]\to[0,1]$ with the following property.
For every $r\ge3$ there are a computable construction $T_r$ and
effective rationals $1/2<c_{r,\Syst}<c_{r,\Syst}+d_{r,\Syst}<1$
for every nondegenerate $\Syst\subseteq2^{[r]}$. For every finite
family $\F$ of $3$-graphs, with an edge in each member, the output $H=T_r(\F)$ is a single
connected $r$-graph satisfying, simultaneously for all these systems,
\begin{equation}\label{eq:universal}
 \displaystyle
 \pi_{\Syst}^{(r)}(H)=\Psi_{r,\Syst}\bigl(\pi^{(3)}(\F)\bigr),
 \qquad \Psi_{r,\Syst}(x)=c_{r,\Syst}+d_{r,\Syst}h(x).
\end{equation}
Each $\Psi=\Psi_{r,\Syst}$ is continuous, strictly increasing and
computable. For every $x\in[0,1]$,
\[
 x\in\overline{\Q}\ \Longleftrightarrow\ \Psi(x)\in\overline{\Q},
 \qquad
 \Q(\Psi(x))=\Q(x)\quad\text{if }x\in\overline{\Q}.
\]
From a defining polynomial and isolating interval for $x$ one can
compute such data for $\Psi(x)$. The same assertion holds for
families in any source uniformity $k\ge2$, with the same functions.
\end{theorem}

Once $r$ is fixed, the algorithm takes only the forbidden family
as input. Since all the maps use the same $h$, any two nondegenerate
densities of the output determine each other by rational affine
formulas. For triples the resulting order is
\begin{equation}\label{eq:triplechain}
       \pi(H)>\gamma(H)>\pi_{\sg}(H)=\pi_{\vp}(H)>
       \pi_{\ch}(H)>1/2,
\end{equation}
where $\sg,\vp,\ch$ stand for the uniform, vertex--pair, and
cherry tests in \cref{tab:triples}. Consider the equality in
\eqref{eq:triplechain}. Both tests here recover $\pi(\F)$. In
\cref{main} the same two tests apply $J_{q_2,2}$ to their
respective inputs $\pi_{\sg}(\F)$ and $\pi_{\vp}(\F)$. Any strict
inequality between these inputs would persist.

There is also an arithmetic distinction. For instance,
$J_{1,2}(1/2)=2\sqrt2-2$, so a shift can enlarge the field.
To control the field we shall first prescribe a desired output
and then solve for the input to the shift. This leads to a
realization theorem in which different classes of tests may
receive independent values.

\subsection{Independent prescription of densities}
A name of a real number $a$ is a program which, on input $n$ in
unary, returns a dyadic rational within $2^{-n}$ of $a$.
A \emph{polynomial-time name with a bound} also specifies a polynomial
bounding the number of bit operations at every precision. All our
algorithms on such pairs are required to work on valid pairs. A
sequence is uniformly computable if one algorithm gives the required
approximation on input $(i,n)$. No time bound is implied.

\begin{theorem}[Realization from programs]\label{th:program}
For each $r\ge3$ there is an effective partition of the nondegenerate
tests into $N_r=\binom{r+1}{2}-2$ classes $b$, with pairwise
disjoint nontrivial closed intervals $I_b=[c_b,c_b+d_b]\subset(1/2,1)$ having rational endpoints.
Given one polynomial-time name with a bound for each $z_b\in[0,1]$,
one can construct a single connected $r$-graph $H$ such that
\begin{equation}\label{eq:program}
       \pi_{\Syst}^{(r)}(H)=c_b+d_bz_b
                      \qquad\text{for every $\Syst$ in class $b$.}
\end{equation}
The partition and intervals are independent of the names and time
bounds. For $r=3$ the classes are given in \cref{tab:triples}
and the intervals are ordered as in~\eqref{eq:triplechain}.
\end{theorem}

We describe the classes and give representatives in \cref{sec:sclass}.
In particular, ordinary density, the minimum $\ell$-degree densities
for $2\le\ell<r$, and the uniform densities for $\binom{[r]}j$,
$1\le j\le r-2$, all belong to distinct classes. Adding tests can
only decrease the density, and the order of the intervals respects
this constraint. The forbidden graph is common to all the tests,
although their extremal sequences of hosts may differ.

Given polynomial-time computable $y_b\in I_b$, take
$z_b=(y_b-c_b)/d_b$. Thus we may prescribe any algebraic numbers
in the indicated intervals. Even rational choices show that,
with one representative per class, the closure of the attainable
tuples contains the box $\prod_b I_b$.

\paragraph{Transcendence and undecidability.}
For all sufficiently large $r$, Li, Liu, and Liu~\cite[Theorems~1.1
and~1.2]{LLLtrans} obtained transcendental ordinary densities for
finite families and proved that comparison with a rational threshold
is undecidable. For every $r\ge3$, Li and Liu~\cite[Corollary~1.2(i)]{LLturing}
proved undecidability of equality of ordinary densities for single
forbidden graphs even with one graph fixed.

The next corollary uses the freedom to choose the input in each
class. In part~\textup{(i)} a single connected graph has transcendental
density for every nondegenerate test. In part~\textup{(ii)} we fix
one rational threshold in the interior of each class interval.
The same computation controls all the comparisons at once. If it
halts, one construction gives strict inequalities below all the
thresholds and the other gives strict inequalities above them.

\begin{corollary}\label{cor:inputs}
For each $r\ge3$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some connected $r$-graph has transcendental density for
every nondegenerate test simultaneously.
\item Fix a universal Turing machine and rationals $\tau_b$ in
the interiors of the intervals in \cref{th:program}. There are
a connected $r$-graph realizing all the $\tau_b$ and computable
assignments $w\mapsto H_w^\pm$ of connected $r$-graphs with
rational densities. If the machine runs forever on $w$, then
both densities equal $\tau_b$ for each test in class $b$. If it
halts, then simultaneously for every class $b$ and every test
$\Syst$ in it,
\[
       \pi_{\Syst}^{(r)}(H_w^-)<\tau_b<\pi_{\Syst}^{(r)}(H_w^+).
\]
Thus for any one test, equality to a fixed rational in the
interior of its interval is undecidable even under either
one-sided promise.
\end{enumerate}
\end{corollary}
\begin{proof}
For \textup{(i)} use the same $z=\sum_{j\ge1}2^{-j!}$ in all
classes. The nonzero binary digits have unbounded gaps, so $z$ is
irrational. The truncation at $j!$ has denominator $2^{j!}$ and
error at most $2^{1-(j+1)!}$. Liouville's inequality gives
transcendence. Computing the factorials up to $n+2$ gives a
polynomial-time name.

For \textup{(ii)} put $z_b^*=(\tau_b-c_b)/d_b$ and choose a
common $a\ge2$ with $2^{-a}<\min_b\{z_b^*,1-z_b^*\}$. Use
\cref{th:program} with the $z_b^*$ and then with
\[
 z_{b,w}^\pm=\begin{cases}
   z_b^* &\text{if the machine never halts on }w,\\
   z_b^*\pm2^{-t-a} &\text{if it first halts at step }t.
 \end{cases}
\]
Simulate $n$ steps, using $z_b^*$ if there is no halt by then,
and round within $2^{-n-1}$. The error is at most $2^{-n}$
and the polynomial time bound is computable from $w$. On a halt
the gap on each side is $d_b2^{-t-a}$, which can be arbitrarily small.
\end{proof}

\subsection{Rational codegree densities}

Gao, Pikhurko, Rong, and Sun~\cite{GPRS} realized every rational
number in $[0,1)$ as the codegree density of a finite family.
For a single connected graph we obtain the following consequence
of the freedom to choose $q_1$ last in \cref{main}.

\begin{corollary}\label{cor:residue}
For every $r\ge3$, every positive integer $m$ and all sufficiently large integers $n$, there exists a connected $r$-graph $H$ with $\gamma(H)=1-m/n$.
\end{corollary}

\begin{proof}
By the result of Gao et al.~\cite{GPRS}, for each $i\in\{0,\ldots,m-1\}$ we can choose a finite family $\F_i$ with $\gamma(\F_i)=i/(m+i)$. Fix $n_0$ large enough for all these families and choose $q_{r-1},\ldots,q_2$ as in \cref{main}. Write $n=am+i$, where $0\le i<m$. For large $n$ we may take $q_1=a-1$ and apply \cref{eq:shift} to $\F_i$. Since $p=1$ for codegree density, the resulting $H$ satisfies
\begin{align*}
 \frac{1}{1-\gamma(H)}&=a-1+\frac{m+i}{m}=\frac nm. \qedhere
\end{align*}
\end{proof}

Starting with zero would give only $1-1/(q_1+1)$. The $m$ starting
families account for the $m$ residue classes of $n$ modulo $m$.

\subsection{Proof sketches}

\paragraph{The shift in Theorem~\ref{main}.}
The ordinary case explains the formula. Write $a=\pi(\F)$.
Partition the vertices into $q+1$ parts, put an almost extremal
$\F$-free graph in one distinguished part, and add every edge
meeting at least two parts. Give the distinguished part proportion
$b/(q+b)$ and each other part proportion $1/(q+b)$. The proportion
of missing edges tends to
\begin{align*}
 \frac{q+(1-a)b^r}{(q+b)^r}=\frac{1}{(q+b)^{r-1}}
 \qquad\text{when } b=(1-a)^{-1/(r-1)}.
\end{align*}
The resulting edge density is $J_{q,r-1}(a)$. We need one forbidden
graph for which this bound is sharp, with the analogous property
for every other test.

At level $t$, labels on $t$-sets take the place of vertices in the
partition. We represent the problem by finite relations whose
entries label faces of sizes $t,\ldots,r-1$. A test that fixes
$s>0$ of the $k$ primary labels leaves $k-s$ free. This accounts
for the exponent in~\eqref{eq:map}. Trees of copies of the
forbidden relations make the resulting bounds sharp for a finite
list of obstructions.

\paragraph{From a list to one graph.}
We take a product of larger relations. Each factor satisfies a
density condition and contains several disjoint copies of
obstructions from the list. Projection to the factors gives
the upper bounds by \cref{lem:plant}.

For the lower bounds, suppose the product admits a legal coloring.
We find a coordinate common to the large numbered color classes.
In the corresponding factor at least one of the planted copies
avoids all exceptional values. We read a coloring on this copy
from the sections of the product coloring. The copy is an
obstruction, so some rule fails. We lift that violation back to
the product, contradicting legality. A Ramsey argument then gives
one graph at each level. A bound on its higher-level densities
independent of $q$ allows us to choose the shifts in decreasing
order of the level.

\paragraph{Prescribing a density in Theorem~\ref{th:program}.}
Taking links reduces the problem to coloring vertices or facets.
In each case the quantity to optimize is an average or a minimum
over rows. The two optimizations use the same finite rules for
checking the digits of a prescribed number. To separate the
intervals for the classes, we also need a bound below one on
ordinary density that is uniform in the length of the program.
For vertices this follows from the product. For facets we work
with a bounded number of vertex parts and use the common coordinate
to find parts on which the colors agree.

Both constructions end in the same way. On a disjoint union each
density is the maximum of the component densities. We arrange
which component attains each maximum and then connect the components
without changing any density.

\paragraph{The numerical transfer.}
A single change of variable $h$ gives polynomial-time names for
the images of all ordinary input densities. It moves each algebraic
point by a rational amount. Giving the same name to every class
in \cref{th:program} yields \cref{th:main}.

\paragraph{Organization.}
Sections~\ref{g:repr}--\ref{g:final} prove \cref{main}.
Section~\ref{sec:reduction} reduces \cref{th:main} to
\cref{th:program} and the interpolation theorem.
Sections~\ref{sec:sclass} and~\ref{sec:return} assemble the graph
and reduce the construction to two types of relations.
Sections~\ref{sec:statement}--\ref{sec:facets} construct and realize
these relations. We conclude in \cref{scope} with applications and
an open question. The appendices give the representation and
interpolation arguments, a separate construction for ordinary
density, and the auxiliary product estimates.

%% file: sections/repr.tex
\section{A finite representation of uniform densities}\label{g:repr}

The palette description for triples illustrates the two features of
the representation we need. Given $x<y<z$, the palette determines
whether $xyz$ is an edge from the labels of $xy,xz,yz$, read in
this order. For the uniform test one counts the proportion of
allowed triples of labels. For the vertex--pair test one fixes a
label in any one of the three positions and minimizes the proportion
of completions over both the label and its position.

Lamaison~\cite[Theorems~1.1 and~5.1]{Lamaison} proved that palettes
determine both densities for a forbidden $3$-graph. Lin, Sun, Wang,
and Zhou~\cite{LSWZ} proved a palette theorem for $(r-2)$-uniform
density in every uniformity. In our setting the labels may occur on
faces of several sizes, and a test may prescribe several labels
simultaneously.

\aside{Joint tests.}
Let $\R$ be a finite nonempty collection of systems on $[r]$.
A host is $(d,\eta,\R)$-dense if it satisfies~\eqref{eq:test}
for every $\cS\in\R$ separately. We write $\pi^{(r)}_{\R}(\F)$
for the joint density, omitting $r$ when clear. We take all
systems to be closed downwards.

We give two descriptions of the densities. The first uses finite
relations and allows us to form products. In the second we assign
independent random variables to faces. This will allow us to
pass to links by conditioning on the appropriate variables.

\subsection{Finite relations}
Fix a nondegenerate system $\cS$ of level $t$. With $\cL,k,s$
as in the introduction, put
\begin{align*}
 \cP&\coloneqq\{A\subseteq[r]\colon t\le |A|<r\},&
 K&\coloneqq|\cP|,& I&\coloneqq\cL\cap\cP,&
 \cI&\coloneqq\{\sigma I\colon \sigma\in\mathfrak S_r\},
\end{align*}
where $\sigma I\coloneqq\{\sigma A\colon A\in I\}$. Thus $\cP$
indexes the faces to be labeled, and $\cI$ describes the positions
prescribed by the test as the order of the vertices varies.

A \emph{relation} $Y$ has a finite nonempty domain $V_j(Y)$ for
each $t\le j<r$. These domains are disjoint. We call $j$ the
\emph{sort} of an element of $V_j(Y)$. A \emph{record} of $Y$
is an allowed tuple $(x_A)_{A\in\cP}$ with $x_A\in V_{|A|}(Y)$
and distinct entries within each sort. The $k$ positions of
sort $t$ are the \emph{primary positions}, numbered from $1$
to $k$ in a fixed order. All other positions are \emph{auxiliary}.

A homomorphism $Y\to Z$ consists of maps $V_j(Y)\to V_j(Z)$,
one for each sort, taking each record of $Y$ to a record of $Z$
in the given order. A \emph{copy} is a homomorphism injective
in every sort.

For $I'\in\cI$, a \emph{row} on $I'$ specifies an entry at each
position in $I'$, with distinct entries within each sort.
Complete the row by choosing the remaining entries independently
and uniformly from their respective domains. A repetition in any
sort counts as a failure. Write $\delta_{\cI}(Y)$ for the minimum
probability of obtaining a record, taken over all $I'\in\cI$ and
all rows on $I'$.

Let $\cR$ be the collection of sets of primary positions prescribed
by the members of $\cI$. Every member of $\cR$ has size $s$.
If $s>0$, transitivity implies that each primary position belongs
to the same positive number of members of $\cR$. If $s=0$,
downward closure gives $\cI=\{\varnothing\}$, so $\delta_{\cI}(Y)$
is simply the probability of a record.

For a finite nonempty family $\D$ of relations, each containing a record, let
\begingroup
\thickmuskip=4mu plus 3mu
\begin{align*}
 \pi_{\cI}(\D)\coloneqq
 \lim_{N\to\infty}\max\{\delta_{\cI}(Y)\colon Y\text{ contains no copy of a member of }\D,\ |V_j(Y)|=N\text{ for every }j\}.
\end{align*}
\endgroup
We write $\pi_{\cI}(Y)$ when forbidding just $Y$. We justify the limit below.

We now associate a relation $A_t(F,<)$ with an ordered $r$-graph
$(F,<)$. The elements of sort $j$ are the \emph{covered} $j$-sets,
that is, the $j$-sets contained in edges of $F$. An edge with
vertices $v_1<\cdots<v_r$ gives the record
\begin{align*}
 \bigl(\{v_i\colon i\in A\}\bigr)_{A\in\cP}.
\end{align*}
If two edges share a face, they use the same element for it,
even when the face occurs in different positions. Set
\begin{align*}
 \D_t(\F)\coloneqq \{A_t(F,<)\colon F\in\F,\ <\text{ a linear order on }V(F)\}.
\end{align*}

The next lemma reduces the computation of the density of $\F$ to
maximizing the minimum completion probability of a row. Its proof
in Appendices~\ref{g:stripsection}
and~\ref{g:rep-proof} explains why we can omit the labels on
faces of size less than $t$.

\begin{lemma}\label{g:representation}
For every nondegenerate test system $\cS$ of level $t$,
\begin{align*}
 \pi_{\cS}(\F)=\pi_{\cI}(\D_t(\F)).
\end{align*}
In particular, if $A_t(H,<)\to Y$ for some ordering of $H$, then $\pi_{\cS}(H)\le\pi_{\cI}(Y)$.
\end{lemma}

A projection from a product may identify elements. To apply
\cref{g:representation} to such a projection, we first compare
forbidding copies with forbidding homomorphisms. A \emph{blowup}
of a relation replaces each element by a nonempty class of clones
and each record by all choices of one clone for each entry.

\begin{lemma}\label{gf:sample}
The limit defining $\pi_{\cI}(\D)$ exists. It is an upper bound on the $\limsup$ of the maxima whenever the smallest domain size tends to infinity. If the ratio of the largest to the smallest domain size stays bounded, the maxima converge to $\pi_{\cI}(\D)$.

For every $\varepsilon>0$, if all domains are sufficiently large and $\delta_{\cI}(Y)\ge\pi_{\cI}(\D)+\varepsilon$, then for some $D\in\D$ a positive proportion of the injections from $D$ to $Y$ preserving sorts give copies. The same holds for any prescribed blowup of this $D$, with a proportion that may also depend on the blowup.
\end{lemma}

\begin{proof}
In each sort $j$ take $L_j$ independent uniform samples with
replacement, where $L\le L_j\le CL$ and $C$ is fixed. Sample
independently across sorts. A tuple of indices is a record in the
sample if its image is a record of $Y$.

Fix a row of indices and expose their images. Suppose these images
are distinct within each sort. In a random completion, the probability
that two indices of the same sort coincide or that a new index
was prescribed is at most $K^2/L$. Otherwise the unexposed images
are independent uniform elements. Thus the expected completion
probability of the sampled row is at least $\delta_{\cI}(Y)-K^2/L$.

Changing one unexposed sample in sort $j$ affects at most a fraction
$K/L_j$ of the completions. By the bounded differences inequality
of McDiarmid~\cite{McD} and a union bound, the probability that some
row has distinct prescribed images but loses more than a fixed
$\varepsilon>0$ is at most
\begin{align*}
 |\cI|(CL)^K\exp(-\Omega_{K,\varepsilon}(L))
\end{align*}
for large $L$. With $L$ and the $L_j$ fixed, the probability
of any repetition within a sort tends to zero as the domain sizes
of $Y$ tend to infinity.

Let $\alpha$ be the lower limit of the maxima for equal domain
sizes. Take $L_j=L$ for all $j$, choosing arbitrarily large $L$
along a sequence on which these maxima tend to $\alpha$. If
$\D$-free relations with growing minimum domain size had row
values exceeding $\alpha$ by a fixed positive gap, sampling
with a loss smaller than half this gap would contradict the
choice of $L$. This proves the upper bound, and in particular
the existence of the limit for equal domain sizes.

Conversely, for prescribed $L_j\in[L,CL]$, sample from an
arbitrarily large $\D$-free relation of equal domain sizes and
minimum at least $\alpha-\varepsilon$. With positive probability
the sample is injective within sorts and has minimum at least
$\alpha-2\varepsilon$. This proves convergence for bounded ratios.

Now let $\delta_{\cI}(Y)\ge\alpha+\varepsilon$. Take $L$ large
and fixed, with all $L_j=L$. With probability at least $1/2$ the
sample is injective within sorts and its minimum exceeds the maximum
for a $\D$-free relation of these sizes. Such a sample contains a copy
of some $D\in\D$. A union bound over the finitely many placements
of members of $\D$ gives the required positive proportion.

For the blowup assertion, prescribe a blowup of each $D\in\D$
before fixing the threshold on the host domain sizes.
To duplicate an element of $D$, sample the images of all other
elements independently. Let $Z$ be the conditional probability of
a homomorphism when the remaining image is chosen uniformly.
The two clones can be mapped independently given the other images,
so the probability after duplication is $\E[Z^2]\ge\E[Z]^2$.
Iteration gives a positive lower bound on the homomorphism density
for the prescribed blowup of the selected $D$. The proportion of
maps identifying two elements of the same sort tends to zero.
Since $\D$ is finite, a single threshold makes this proportion less
than half the corresponding lower bound for every possible choice
of $D$.
\end{proof}

\aside{Forbidding homomorphisms.}
We may equivalently forbid all homomorphisms from members of $\D$.
Indeed, let $\D'$ consist of their homomorphic images. Above
$\pi_{\cI}(\D')$ the sampling lemma forces a blowup of some
image large enough to contain the original member. Thus
$\pi_{\cI}(\D')=\pi_{\cI}(\D)$.

In particular, if $X$ maps to every member of $\D$, then
$\pi_{\cI}(X)\le\pi_{\cI}(\D)$, as in the product argument of
Xiao and Yang~\cite[Lemma~2.1]{XYfields}. Taking $X=A_t(H,<)$
and $\D=\{Y\}$ gives the last assertion of \cref{g:representation}
from the first.

\aside{A single tested face.}
We now prove the minimum degree identity used in the introduction.
A minimum $\ell$-degree bound implies the corresponding test bound
by summing over the prescribed roots. Conversely, in a sequence
satisfying the test at $d$ with vanishing error, only $o(n^\ell)$
ordered roots have normalized degree below $d-\eps$. Use precisely
those roots as the test.

Take $M$ independent vertices, first fixing
$M$ large and then letting the order of the host tend to infinity.
With probability $1-o(1)$ they are distinct and contain no bad root.
For each prescription of $\ell$ indices, condition on the sampled
root. If it is good, the bounded differences estimate in the proof
of \cref{gf:sample} gives probability at most $\exp(-\Omega_{r,\eps}(M))$
of normalized degree below $d-2\eps$. A union bound over the at most
$M^\ell$ prescriptions gives an induced example of minimum degree
at least $(d-2\eps)\binom{M-\ell}{r-\ell}$ for every sufficiently
large $M$. This argument works for arbitrary forbidden families.

For $\ell=1$ use the usual deletion argument. Starting above
density $d+\eps$, delete vertices of degree below $d\binom{m-1}{r-1}$
at the current order $m$. The excess over $d\binom mr$ never
decreases, so a positive fraction of the vertices remains.

\subsection{Ordered rules on independent face variables}
We next describe a simultaneous lower bound for a collection of
tests by a single random construction. For every nonempty subset
$A$ of an ordered $r$-set take an independent uniform variable
$z_A$ on $[0,1]$, including one for
the entire set. An \emph{ordered rule} is a measurable indicator
$W$ of these variables. On $[n]$ sample one variable for every
nonempty face of size at most $r$. Accept an $r$-set if its variables,
read in increasing order, give $W=1$. In particular, intersecting
edges use the same variables on their common faces.

The rule \emph{avoids} $\F$ if the probability of accepting all
edges of any ordered member is zero. Its \emph{row bound} for
$\R$ is at least $d$ if, for every $\cS\in\R$ and every permutation
of its nonempty faces induced by relabeling $[r]$, the resulting
set $T$ of faces satisfies
\begin{equation}\label{eq:rule}
           \E[W\mid z_A,\ A\in T]\ge d
           \qquad\text{almost surely}.
\end{equation}
Independent finite colors with arbitrary prescribed laws are
obtained by partitioning the unit interval. The full face variable
allows randomization even after all the proper faces are given.

\begin{lemma}[Ordered rules]\label{lem:palette}
Let $\R$ be a collection of systems omitting the full set.
Then $\pi^{(r)}_{\R}(\F)$ is the supremum of the row bounds of
ordered rules avoiding $\F$. Moreover, for every $\eta>0$ sampling
a rule of row bound at least $d$ on $n$ vertices gives a
$(d,\eta,\R)$-dense graph with probability $1-o(1)$ uniformly
over the rule.
\end{lemma}

In applying this lemma to finite colors, the row bound must hold
for every prescription of positive probability, including repeated
colors. Recall that in a finite relation the prescribed labels
within each sort must be distinct.

\aside{Symmetry and linearity.}
If an ordered rule avoids $\F$ and has row bound at least $d$,
the following symmetric rule still avoids $\F$ and has row bound
at least $d$.
Give every vertex a further independent uniform rank, sort the vertices
of each edge by rank, and apply the rule in this order. An independent
pair of uniforms can be encoded by one uniform. Given all ranks and
the tested variables, the conditional acceptance probability is at
least $d$ by~\eqref{eq:rule} for the induced permutation of the test.
Taking the conditional expectation given only the tested variables
preserves this inequality. The optimal row bound may increase.
Avoidance holds since the ranks on any proposed copy give one
common order almost surely.

If two blocks meet in at most one vertex, only singleton variables
can occur in both. In \cref{sec:return} we will discard those variables
for covering tests. Here we discard variables private to one edge.

\begin{corollary}[Truncating the face labels]\label{cor:truncate}
Suppose distinct edges in each member of $\F$ meet in at most
$h$ vertices. For a system of level $t>h$ we have $\pi_{\cS}(\F)=0$.
For $t\le h<r$, let $\D_{t,h}(\F)$ and $\cI_{\le h}$ be obtained
from $\D_t(\F)$ and $\cI$ by deleting positions of sizes above $h$
and their sorts. Then
\[
                 \pi_{\cS}(\F)=\pi_{\cI_{\le h}}\bigl(\D_{t,h}(\F)\bigr).
\]
If $t=1$, the relations in the maximum on the right may be required
to be invariant under permutations of the $r$ vertex positions.
\end{corollary}

For instance, for linear $r$-graphs only vertex labels are needed.
Testing $\{1,2\}$ or testing $\{1\}$ and $\{2\}$ separately then
gives the same density. We prove both representations and this
corollary together in Appendix~\ref{g:rep-proof}.

%% file: sections/classes.tex
\section{Adding independent classes}\label{weak:section}

Fix $t$ and a family $\D$ of relations as in \cref{g:repr}. We
first describe the partition from the introduction by a coloring
rule. Our aim is to find finitely many violations of this rule
whose exclusion already gives the desired density. The same
forbidden relations will work for all test systems of level $t$,
even though the optimal proportions of the classes may vary.

For an integer $q\ge1$, color the primary domain of $Y$ with colors $*,1,\ldots,q$. Write $U$ for the class of color $*$ and $W_i$ for the class of color $i\in[q]$. The coloring is \emph{legal} with respect to $\D$ if
\begin{enumerate}[label=\textup{(\roman*)}]
 \item no record has all its primary entries in one $W_i$, and
 \item the restriction of $Y$ to $U$ in the primary domain, with all auxiliary domains retained, contains no copy of a member of $\D$.
\end{enumerate}
There is no restriction on a record whose primary entries have at least two colors.

We allow any nonempty collection $\cI$ of sets of positions, each containing the same number $s$ of primary positions, where $1\le s<k$. We also allow $\cI=\{\varnothing\}$, in which case $s=0$. In either case $p=k-\max\{s,1\}$.

\begin{proposition}\label{weak:obstruction}
For every $q\ge1$ there is a finite family $\B_q$ of relations, none admitting a legal coloring with colors $*,1,\ldots,q$, such that simultaneously for every such $\cI$,
\begin{align*}
 \pi_{\cI}(\B_q)=J_{q,p}\bigl(\pi_{\cI}(\D)\bigr).
\end{align*}
The family $\B_q$ can be constructed from $\D$ and $q$ alone.
\end{proposition}

\begin{proof}
Fix $\cI$ and write $\alpha\coloneqq\pi_{\cI}(\D)$. To see that
$\alpha<1$, take any $D\in\D$. Every random injection of $D$ into
a $\D$-free relation misses at least one of its $|D|$ records.
Averaging over the rows gives $\alpha\le1-1/|D|$.

We begin with the lower bound. We choose the class sizes so that
the loss from prescribing primary entries in $U$ balances the loss
from prescribing them in a single $W_i$. Set
\begin{align*}
 b\coloneqq(1-\alpha)^{-1/p}\qquad\text{and}\qquad u\coloneqq(q+b)^{-1}.
\end{align*}
Take $U$ of proportion $bu$ and each $W_i$ of proportion $u$, up to rounding. By \cref{gf:sample} we may place a $\D$-free relation of minimum at least $\alpha-o(1)$ on $U$ and the auxiliary domains. Add all records whose primary entries have at least two colors.

Suppose first that $s>0$. When the prescribed primary entries lie
in $U$, a record can be missing, apart from repetitions, only if
all $p$ free primary entries also lie in $U$. The probability of a
missing record is thus at most $(1-\alpha)(bu)^p+o(1)=u^p+o(1)$.
For prescribed primary entries in one $W_i$ the same bound follows
from the size of $W_i$. In all other rows only repetitions can
prevent a record.

For the empty row we sum the contributions of all $q+1$ classes.
The probability of a missing record is at most
\begin{align*}
 qu^k+(1-\alpha)(bu)^k+o(1)=u^{k-1}+o(1).
\end{align*}
Since a legal coloring restricts to every subrelation, this proves the lower bound for any family of relations admitting no legal coloring.

\aside{A tree for one additional color.}
For $q=1$, form a tree of depth $k$. At each internal node put
a fresh copy of some $D\in\D$, keeping all its records. Its primary
elements index the branches to the next level. Each root-to-leaf
path selects $k$ primary elements. Add one record on these elements
in any order, with fresh auxiliary elements. Let $\B_1$ contain
all choices of copies and orders.

In a legal coloring every copy has a primary element in $W_1$.
Following such a branch at every step gives a leaf whose added
record is monochromatic on the primary positions, a contradiction.

\aside{Embedding the tree.}
Now $u=1/(1+b)$ and $1-u=bu$. Suppose a relation of large equal
domain sizes has minimum at least $d_1>d>1-u^p$. We first show
that any proportion $1-u$ of its primary domain can supply the
copy needed at a node, after pruning if necessary.

For the empty row the density controls the whole relation, whereas
we will need a bound at each primary element. Define the
\emph{average degree} of an element to be the probability of a
record when we place the element in a uniformly chosen primary
position and choose all remaining entries independently and
uniformly.

Delete primary elements of average degree less than $d$ one at a
time. Write $N_0$ and $N$ for the initial and current primary
sizes. Normalize the record count by dividing by the product of
the auxiliary domain sizes, each raised to its number of positions.
The normalized count is at least
\begin{align*}
 d_1N_0^k-d\sum_{N<j\le N_0}kj^{k-1}
 \ge(d_1-d)N_0^k+dN^k-O_k(N_0^{k-1}).
\end{align*}
Indeed, when the primary size is $j$, a deletion costs at most
$dkj^{k-1}$ in the normalized count, since each lost record uses
the deleted element in exactly one position. The count is at most
$N^k$. As $d_1>d$, a positive fraction of the primary elements
therefore remain. For $s>0$ we make no deletions and put $N=N_0$.

We claim that every set of at least $buN$ remaining primary
elements, together with all auxiliary domains, contains a member
of $\D$. We may also exclude any bounded number of elements.

Indeed, suppose first that $s>0$ and fix a row in the restriction.
The probability that all $p$ free primary entries lie in the set
is at least $(bu)^p$. Since the unconditional failure probability
is at most $1-d$, the conditional completion probability is at least
\begin{align*}
 1-\frac{1-d}{(bu)^p}>1-\frac1{b^p}=\alpha .
\end{align*}
For $s=0$ we fix a primary element of the set and condition on
the other $k-1$ primary entries lying in the set. The same estimate
now bounds the average degree from below. Averaging over the fixed
element gives the bound for the record probability. In both cases
the gap above $\alpha$ is uniform over the sets under consideration,
so excluding boundedly many elements costs only $o(1)$. The claim
follows from \cref{gf:sample}.

For $s>0$ fill the primary positions of one fixed row first.
Build these $s$ levels using arbitrary disjoint copies. At each
resulting node the probability of failure under independent
completion is at most $1-d+o(1)$, by averaging over all auxiliary
entries. The error allows for repeated prescribed auxiliary entries.
For $s=0$ build just the first level. Put the selected element
in a position attaining at least its average degree, so that
the same bound holds. This position may depend on the branch.

In both cases $p$ primary positions remain. Fix $c<1$ with
$1-d<cu^p$. With $\ell$ positions left, maintain
\[
 \Pr(\text{failure}\mid\text{choices so far})<cu^\ell .
\]
For $\ell>0$ the left side is the average of the next failure
probabilities. By Markov's inequality, more than a fraction
$1-u$ of the choices keep the bound with $\ell-1$ in place
of $\ell$. By the claim we can place the primary elements of the
next copy among these choices, avoiding all previously used elements. At a leaf a fraction greater than $1-c$ of
the auxiliary choices work, so fresh elements are available.
With no auxiliary positions the record is already present.
This embeds a member of $\B_1$.

\aside{Iteration.}
Put $\B_0=\D$. For $i=1,\ldots,q$ apply the one-color construction
to $\B_{i-1}$ to obtain $\B_i$. Suppose a member of $\B_i$ had a
legal coloring with respect to $\D$ using $*,1,\ldots,i$. Outside
$W_i$ this coloring uses only $*,1,\ldots,i-1$, so by induction
the restriction avoids $\B_{i-1}$. Merging all colors except $i$
into $*$ now gives a legal coloring for the one-color construction
with respect to $\B_{i-1}$, a contradiction.

It remains to compute the density. The identity
$(1-J_{1,p}(x))^{-1/p}=1+(1-x)^{-1/p}$ shows that each step adds
one to $(1-x)^{-1/p}$. Thus $q$ steps give $J_{q,p}(x)$. Since we
allowed every order at each leaf, the construction is independent
of $\cI$.
\end{proof}

%% file: sections/product.tex
\section{Finding a coordinate in a product}\label{sec:product}

We will replace $\B_q$ by a single forbidden relation by taking a
product of extensions of its members. First we consider the primary
domains alone. The number of factors may be much larger than the
order of any one of them, so all our estimates must be uniform in
the number of factors.

Let $E_1,\ldots,E_N$ be relations on $[n]$ consisting of ordered
$k$-tuples of distinct elements, where $k\ge3$. Their \emph{product}
is the relation on $X\coloneqq[n]^N$ whose records are the tuples
$(\xx_1,\ldots,\xx_k)$ satisfying
$(x_{1,i},\ldots,x_{k,i})\in E_i$ for every $i\in[N]$. A record
is a \emph{transversal} of $B_1,\ldots,B_k\subseteq X$ if
$\xx_j\in B_j$ for each $j$.

We give $X$ the uniform probability measure $\mu$. Fixing the value
of one coordinate of a set $B\subseteq X$ gives a \emph{section}
of $B$, which we measure in the product of the remaining coordinates.

For each $i\in[N]$, let $\cR_i$ be a collection of $s_i$-subsets of $[k]$, where $1\le s_i<k$, with each position belonging to the same positive number of members. Put $p_i\coloneqq k-s_i$. Suppose that for each $R\in\cR_i$ and every injection of $R$ into $[n]$ there are at least
\begin{align}
 (1-k\lambda^{p_i})n^{p_i}\label{eq:factor}
\end{align}
completions in $E_i$. Neither $p_i$ nor $\cR_i$ need be the same in different factors.

\begin{lemma}[Transversals]\label{gt:tensor}
There are constants $C>1$ and $\tau>0$ depending only on $k$ such that the following hold for every $N\ge1$, all sufficiently small $\lambda>0$ and all sufficiently large $n$ depending only on $k,\lambda$. Put $\nu\coloneqq\lambda^{1+1/(2k)}$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
 \item If $\mu(B_j)\ge C\lambda$ for every $j$, then $B_1,\ldots,B_k$ have a transversal.
 \item If $S\subsetneq[k]$, $\mu(B_j)\ge\nu$ for $j\in S$ and $\mu(B_j)\ge3/4$ for $j\notin S$, then $B_1,\ldots,B_k$ have a transversal.
 \item If $\mu(B_j)\ge\lambda/4$ for every $j$ and there is no transversal, then some $B_j$ has a section of measure at least $\tau$.
 \item If $B_1,\ldots,B_k$ have no transversal, then $\prod_{j\in[k]}\mu(B_j)\le C\lambda^2$.
\end{enumerate}
\end{lemma}

We prove the lemma in Appendix~\ref{app:tensor}. Parts (i) and (ii)
give criteria for finding a single record. Parts (iii) and (iv)
describe what happens when no such record exists. In particular,
(iii) finds a section of measure bounded away from zero even when
each set has measure of order $1/q$. Part (iv) will allow us to
compare these sections.

We first address a related question. How can we find several
records at once when shared elements must have consistent images?

\subsection{Lifting bounded-degree relations}\label{sec:bags}
In the notation of \cref{g:repr}, the degree of a relation is the
maximum degree of the graph joining two elements when they occur
together in a record. The product is taken in each sort separately.
We allow any number of sorts and $K$ positions in total.

\aside{A two-variable coupling.}
For independent $U,X$ suppose a set of forbidden pairs has
conditional probability at most $1/8$ given either entry.
We can avoid it while preserving both marginals and keeping the
density relative to the product law below two. Indeed, apply
\cref{gl:law} in Appendix~\ref{app:tensor} to the indicator of
the allowed pairs. The correction on these pairs is at most
$(3/8)/(1-3/8)=3/5$. We will use $U$ for the earlier neighbors
of a vertex and $X$ for a trial image of that vertex.

\begin{lemma}[Lifting with prescribed sets]\label{lem:bags}
Fix $K,B$ and $0<\rho\le1$. There is an effective
$\epsilon_0>0$ with the following property. Suppose that in each factor, whenever
one fixes any one entry of a record and draws the rest independently
and uniformly in their sorts, the failure probability is at most
$\epsilon_0$. Then every
relation $D$ of degree at most $B$ maps to the product with each
element sent into a prescribed subset of measure at least $\rho$
in its sort. If one factor has sufficiently large domains in terms
of the order of the relation, we can also require injectivity.
\end{lemma}

\begin{proof}
We first treat prescribed sets of measure at least $1-\zeta$,
where $\zeta$ will depend only on $B$. We construct a random
homomorphism with uniform individual images. The key point is to
keep the dependence between images local, so that we can apply
the local lemma regardless of the order of $D$.

Write $v(D)$ for the total number of elements of $D$. Properly
color the graph of co-occurrences of $D$ with $B+1$ colors. In a
single factor assign images in color order. At each element we use
only the images of its earlier neighbors and a fresh independent
random seed. For a domain of size $m$ we require each image to
be uniform and each value to have conditional probability at most
$2/m$ given the past.

At most $R=K(B+1)^{K-1}$ records contain a given element. Choose
$0<\theta<1$ and $\epsilon_0>0$ so that
\[
       R\theta\le1/8,\qquad R2^B\epsilon_0/\theta^{K-1}\le1/8.
\]
On a record with $j$ entries assigned, require failure probability at
most $\theta^{K-j}$ under independent uniform completion for
$1\le j<K$, and success at $j=K$. Every singleton meets its requirement.

Suppose we are assigning $v$. Let $U$ be the random vector of
images of its earlier neighbors and $X$ an independent uniform
trial value. Let $F$ consist of the pairs $(U,X)$ violating the
requirement on some record incident with $v$. To apply the coupling
we check the conditional probability of $F$ in both directions.

Fix a realized $U$. On each incident record the mean failure
probability after one more draw equals the current failure
probability. At the next step the permitted bound increases by a
factor of $1/\theta$ until the last entry, when we require success.
Thus Markov's inequality excludes at most a fraction $\theta$ of
the choices per record, including at the last step. The forbidden
fraction of values of $X$ is at most $R\theta$.

Now fix $X$. If the entries of $U$ were independent uniform draws,
the mean failure probability on each incident record would be at
most $\epsilon_0$. The actual law of $U$ has density at most $2^B$
relative to these draws. Indeed, expose the images of the earlier
neighbors in chronological order and apply the conditional bound
at each of at most $B$ steps. Markov's inequality and a sum over
the incident records now give a forbidden probability over $U$ of
at most $R2^B\epsilon_0/\theta^{K-1}$.

Apply the two-variable coupling to $U,X$. The new law avoids $F$ and
preserves both marginals. Given $U$ use its conditional law of $X$
for the image of $v$. Each conditional atom is at most $2/m$ since
the density is at most two and the law of $U$ is unchanged.
All kernels are fixed recursively from the earlier laws before sampling.
Within a color class the draws can be conditionally independent,
since no record meets the class twice.

Repeat independently in all factors. This gives a random homomorphism whose individual images are uniform.
Each image uses only seeds within distance $B+1$, since paths of
dependence decrease in color. Thus the events of missing the allowed
sets have a dependency graph of maximum degree at most
$D_0=(B+2)^{2B+4}$. Taking $\zeta=1/(4(D_0+1))$, the symmetric
Lov\'asz local lemma gives probability at least $(1-x)^{v(D)}$ of avoiding all these
events, since $x=1/(D_0+1)$ satisfies $\zeta\le x(1-x)^{D_0}$.

For arbitrary prescribed sets of measure at least $\rho$, we give
each element several candidates for its image. Choose $t$ with
$(1-\rho)^t\le\zeta$ and replace each domain by its $t$th power.
Allow a record of vectors if every choice of one coordinate from
each of the $K$ vectors gives an original record. With one vector
fixed, a union bound over these choices multiplies the old failure
bound by at most $t^K$. Decrease $\epsilon_0$ by this factor.

Under uniform measure on the product of the new domains, the $t$
candidates for an element are independent. Thus the set in which
at least one candidate belongs to its prescribed set has measure
at least $1-\zeta$. Apply the first case and retain one successful
candidate for each element. The definition of the new relation
ensures that every record survives these choices.

For injectivity, in one large factor require the candidate lists
for distinct elements of the same sort to be disjoint. Before
conditioning on success, a collision between two such lists has
probability at most $2t^2/m$ in a domain of original size $m$,
by exposing the later vector last and using the conditional
density bound of two. A union bound is smaller than
$(1-x)^{v(D)}$ for large $m$. This proves the last assertion.
\end{proof}

\subsection{A common coordinate for the large color classes}\label{sec:coordinate}

Our next aim is to show that most color classes are close to
cylinders on a single coordinate. We first find a coordinate
separately for each large class. We then use the fact that the
classes are disjoint and cover almost the entire product. If many
classes used different coordinates, the corresponding cylinders
would overlap too much.

For \cref{sec:facets} we must allow the color of a point to depend
also on $k-1$ vertex colors. In \cref{g:axis} the maps below are
identical, so one can ignore the indices and the Ramsey selections.

Set $\lambda=1/q$. We use the following two kinds of factors $E_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A row factor has a balanced collection $\cR_i$ as above,
with each prescribed row missing at most a $\lambda^{p_i}$
fraction of completions.
\item An average factor has average degree at least $1-\lambda^{k-1}$
at every element, averaging over the position of that element.
\end{enumerate}
In (b) take all singleton rows in \cref{gt:tensor}. In either case
the one-entry failure probability is at most $k\lambda+O_k(1/n)$
in each position. In (a) this follows by averaging over the
remaining prescriptions in a row containing the given position.

An index $I$ is an increasing $(k-1)$-tuple from a linearly ordered
set of vertex colors. For an increasing $k$-tuple $P$ write
$P_{\hat a}$ for the index obtained by omitting position $a$.
Use a map $f_I$ on $X$ for each index. The condition on the maps is
\begin{equation}\label{eq:noindex}
 f_{P_{\hat1}}(\xx_1)=\dots=f_{P_{\hat k}}(\xx_k)=\ell
 \quad\text{is impossible on a record, for every numbered color }\ell.
\end{equation}
There can also be one exceptional color $*$.

\begin{lemma}[Common coordinate]\label{g:cylinder}
Fix $0<\delta,\kappa<1$ and a nonnegative integer $m$. There is
$\eta>0$ such that the following holds for large $q$ and then
large $n$. Suppose there are $q+m$ numbered colors, the maps
satisfy~\eqref{eq:noindex}, and $*$ has measure at most $\eta$
at each index. After restriction to a vertex color set of any
prescribed finite size, there are a coordinate $j$ and at least
$(1-\delta)q$ numbered colors $\ell$ such that, at every retained
index $I$,
\begin{equation}\label{eq:largebase}
 A_\ell(I)=\{x\in[n]\colon
      \Pr[f_I(\xx)=\ell\mid x_j=x]\ge3/4\},\qquad
 |A_\ell(I)|/n\ge(1-\kappa)\lambda .
\end{equation}
Here $\xx$ is a uniform product point.
All thresholds are effective. The number of vertex colors required
at the start is independent of $n,N$. In fact $n$ can be chosen
independently of the number of vertex colors.
\end{lemma}

\begin{proof}
Fix small $\epsilon>0$. We use two thresholds for sections,
\[
 \theta=\lambda^{1/(2k)},\qquad \nu=\lambda\theta .
\]
We use $\theta^k=\sqrt\lambda$ to identify a coordinate and
$\nu\theta^{k-1}=\lambda^{3/2}$ to estimate the error outside
a cylinder. Take $q$ large enough that $\theta<\tau$.

For a numbered color $\ell$ put $U_I=f_I^{-1}(\ell)$.
Call a coordinate value \emph{heavy} if its section of $U_I$
has measure at least $\theta$. Choose a coordinate with the
largest proportion $y_I$ of heavy values and denote their set
by $D_I$. In this coordinate let $Z_I$ consist of the values
with section measure at least $\nu$.

For each numbered color we record five yes-or-no answers and use
Ramsey's theorem to make them constant over the indices. The first
asks whether at least $k$ coordinates have heavy values. The other
four record which of the following inequalities hold.
\[
 \mu(U_I)\ge\lambda/2,\qquad \mu(U_I)\ge(1-\epsilon)\lambda,
 \qquad y_I\ge\lambda/(4k),\qquad y_I>\lambda .
\]
No coordinate names are recorded, so the number of answers
is independent of $n,N$. Allow spare colors for the placements below.

\aside{One coordinate for one color.}
Fix $\ell$ with $\mu(U_I)\ge\lambda/2$.
We use the following observation twice. On the $k$ indices of
a tuple $P$, choose one coordinate for each index. Fix in each
designated position a heavy value for its chosen coordinate,
possibly drawn at random independently of the other choices.
Fill all unassigned positions of the selected coordinates
independently and uniformly. By independence between positions,
the product of the $k$ resulting section measures has expectation
at least $\theta^k$.

If every selected coordinate gives a record, a transversal of the
remaining sections would give a record of color $\ell$. Thus on this
event the product is at most $C\lambda^2$ by \cref{gt:tensor}(iv),
or zero if no coordinate remains. On the complementary event the
product is at most one. Comparing with the expectation above, we
see that the probability that at least one selected coordinate fails
is at least
$\theta^k-C\lambda^2=\sqrt\lambda-C\lambda^2$.

Suppose at least $k$ coordinates had heavy values at every index.
We could then choose the $k$ coordinates successively so that they
are distinct. The one-entry bound would give failure probability
$O_k(\lambda)$, contradicting the preceding lower bound. Hence
at each index at most $k-1$ coordinates have heavy values.

We also have $y_I\ge\lambda/(4k)$ everywhere. Otherwise, at every
index, deleting all heavy cylinders would leave a set of measure
at least $\lambda/4$. By \cref{gt:tensor}(iii) one of these
remainders has a section of measure at least $\tau>\theta$,
contrary to the deletion of all heavy cylinders.

We now apply the observation a second time to show that the
maximizing coordinates agree on every tuple $P$. If they did
not, each chosen coordinate would be designated in at most $k-1$
positions. Draw each designated value uniformly from its $D_I$.

In a row factor choose a row omitting an undesignated position.
Such a row exists by balance. Repetitions on the row cost
$O_k(1/(n\lambda))$. At least one of the $p_i$ free positions
still has a uniform entry, so the change of law off the row
multiplies the failure bound by at most $(4k/\lambda)^{p_i-1}$.
In an average factor fix one designated value and argue in the
same way with the remaining at most $k-2$ designated positions.
In both cases failure has probability $O_k(\lambda+1/(n\lambda))$,
again a contradiction.

Any two indices differing by one element are facets of a common
tuple. Since we can pass between any two indices by changing one
element at a time, the maximizing coordinate $i_\ell$ is the
same at every index.

\aside{The size of the cylinder.}
No record in factor $i_\ell$ can use $Z_I$ at one position
and the respective $D_I$ at all others. The remaining sections
would have product of measures at least
$\nu\theta^{k-1}=\lambda^{3/2}>C\lambda^2$, contradicting (iv)
as before.

Write $p=p_{i_\ell}$. Leave spare vertex colors in every gap
and at both ends so we can place any retained index at any
position. We claim $y_I\le\lambda$. Otherwise $y_I>\lambda$
throughout, including at the spare indices. Prescribe distinct
heavy values on a row. All-heavy completions alone then give
failure probability greater than $\lambda^p$. For an average
factor put the same heavy value at the same index in each
position in turn. This gives failure above $\lambda^p$ even
after averaging.

Next put $I$ in a free position and again prescribe distinct
heavy values on a row. For an average factor fix one heavy
value in another position. Counting missing completions with
the entry at $I$ in $Z_I$ and all others heavy gives
\[
  \frac{|Z_I|}{n}\left(\frac{\lambda}{4k}\right)^{p-1}
       \le k\lambda^p .
\]
Thus $|Z_I|/n=O_k(\lambda)$. Outside the cylinder $C_I$ on $D_I$
the sections have measure below $\theta$, and off $Z_I$ even
below $\nu$. Hence
\[
 \mu(U_I\setminus C_I)\le \theta |Z_I|/n+\nu=O_k(\nu),
 \qquad \mu(U_I)\le y_I+O_k(\nu).
\]

\aside{One coordinate for many colors.}
All numbered classes therefore have measure at most
$\lambda+O_k(\nu)$, including the small ones.
Retain the classes of measure at least $(1-\epsilon)\lambda$.
The fraction discarded is at
most $(\eta+o(1))/\epsilon$, by summing the deficits from the
upper bound. Each retained cylinder has measure at least
$(1-\epsilon)\lambda-O_k(\nu)$ and differs from its class by
$O_k(\epsilon\lambda+\nu)$. In particular the part of its base
with section measure at least $3/4$ has proportion at least
$(1-O_k(\epsilon))\lambda-O_k(\nu)$, by Markov's inequality.

At one index let $b_i$ be the measure of the union of the retained
bases in coordinate $i$. By independence of the coordinates,
\[
  \sum_i b_i\le 1+o(1),\qquad
  \prod_i(1-b_i)\le O_k(\epsilon+\eta/\epsilon)+o(1).
\]
The product measures the points outside all retained cylinders.
For small $\epsilon$ and then small $\eta$, some $b_j>1/2$,
since otherwise $\log(1-b_i)\ge-2b_i$. The product over the
other coordinates is at least $1-\sum_{i\ne j}b_i\ge1/2-o(1)$.
It follows that $b_j\ge1-O_k(\epsilon+\eta/\epsilon)-o(1)$.
Each retained base has measure at most $\lambda$.
The coordinates $i_\ell$ agree across indices, so the colors
assigned to $j$ prove the assertion. All small errors here
are uniform as $q$ grows with $m$ fixed and $n$ sufficiently large.
\end{proof}

\subsection{Reading colors in the chosen coordinate}\label{sec:read}
Apply \cref{g:cylinder} with $\delta/2$ and reserve $m$ of the
$q+m$ colors. From now on, call the remaining $q$ colors
\emph{numbered}. Among these, call the colors selected by the
lemma \emph{regular}. Since $m$ is fixed and $m\le\delta q/2$
for large $q$, at least $(1-\delta)q$ numbered colors are regular.
For a uniform $\xx\in X$ put
\[
 p_I(a\mid x)=\Pr[f_I(\xx)=a\mid x_j=x],
\]
where $j$ is the chosen coordinate. Take $\kappa<1/(100k)$
and $C\delta<1/4$, with $C$ from \cref{gt:tensor}.

\begin{lemma}\label{lem:read}
Let $s$ be the row size of factor $j$, taking $s=1$ for an
average factor. After a further Ramsey selection, for each
retained index $I$ all but at most $(s-1)\binom q2$ values $x$
have at most one regular color of probability at least $\nu$.
At such a value, if no numbered color has probability at least
$C\lambda$, their total probability is at most
\begin{equation}\label{eq:light}
                    C\delta+C\lambda+q\nu<1/2 .
\end{equation}
\end{lemma}
\begin{proof}
For each pair of regular colors record whether there are $s$
distinct values at which both probabilities are at least $\nu$.
Use Ramsey's theorem to make the answers constant over the indices.
If some pair has a positive answer, we can prescribe such values
on a row, choosing them successively to ensure distinctness.

For either color $\ell$ in the pair, consider the box of completions
using $A_\ell$ at every free position. A record in this box would
lift by \cref{gt:tensor}(ii) in the remaining factors, contrary
to~\eqref{eq:noindex}. Hence both boxes are missing. They are
disjoint, since two colors cannot both have conditional probability
at least $3/4$ at the same value. Their combined measure is at least
$2((1-\kappa)\lambda)^{k-s}>\lambda^{k-s}$, a contradiction.
For an average factor use spare points to place the same index
and value in each position in turn and average the resulting bounds.

Thus each pair accounts for at most $s-1$ exceptional values.
Since only numbered colors can be regular, there are at most
$\binom q2$ such pairs. This proves the first assertion. The three terms
in~\eqref{eq:light} bound the contributions of the irregular colors,
one possible regular color of probability at least $\nu$, and all
remaining regular colors, respectively.
\end{proof}

%% file: sections/axis.tex
\section{One forbidden relation at a fixed level}\label{g:axis}
We will replace the list in \cref{weak:obstruction} by one relation.
The upper bounds will follow by projecting a product onto its
factors. For the lower bounds we must rule out a legal coloring
of this product.

Recall that $k$ counts the primary positions and $K$ counts all
positions. A collection $\cI$ as in \cref{weak:section} is
\emph{balanced} if it consists of the empty row or if each primary
position belongs to the same positive number of distinct primary
rows. Permutation invariance gives this property for the collections
arising from test systems. It also gives it for their union when
the nonempty rows prescribe the same number of primary positions.
If an empty row occurs alongside nonempty ones, averaging allows
us to drop it in the limit.

\begin{proposition}\label{g:positive}
Let $\D$ be a finite nonempty list of relations with at least one
record each, of degrees at most $B$. For all sufficiently large $q$
one can construct a relation $Y$ with no legal coloring for $\D$
by $*,1,\ldots,q$, satisfying simultaneously for every balanced $\cI$
\[
     \pi_{\cI}(Y)=J_{q,p}(\pi_{\cI}(\D)),
          \qquad p=k-\max\{s,1\}.
\]
The threshold for $q$ is effective in $K,B$ alone.
\end{proposition}

The order of $Y$ may depend on the entire list. What matters for
the applications is that we can choose $q$ before we know the
orders of the members of $\D$.

We first show how to require that each factor contain several
disjoint copies from a given list. We will use the same observation
with different factors in \cref{sec:facets}.

\begin{lemma}[Planting a finite list]\label{lem:plant}
Let $\mathcal B$ be a finite nonempty list and $d<\beta<1$ with
$\pi_{\cI}(\mathcal B)\le\beta$. Fix $a\ge1$. For every sufficiently
large $n$, take all relations on $[n]$ in each sort which
\begin{enumerate}[label=\textup{(\roman*)}]
\item have minimum $\cI$-row value at least $d$, using minimum
averaged primary degree for the empty row, and
\item contain $a$ pairwise disjoint members of $\mathcal B$,
allowing copies of the same member.
\end{enumerate}
Any relation mapping to every one of these factors has
$\cI$-density at most $\beta$. Condition (ii) can be omitted
if only an upper bound $\beta>d$ is wanted. A lower bound on
$\beta-d$ suffices to choose $n$ effectively.
\end{lemma}
\begin{proof}
Consider hosts with growing domains and row value exceeding $\beta$
by a fixed margin. In the empty-row case first prune as in
\cref{weak:obstruction}, retaining a minimum averaged degree above
$\beta$ by half this margin. By \cref{gf:sample} we can plant $a$
disjoint copies from the list. Sample the remaining points of each
sort.

Fix a row and expose its prescribed images. We discard completions
that meet a planted or prescribed index, as well as those with
collisions. If $M$ bounds the orders in the list, this costs at
most $O_K((1+aM)/n)+o(1)$, where the last term tends to zero with
the host size. Hence the expected row value is at least
$\beta-O_K((1+aM)/n)-o(1)$, even when all prescribed elements
are planted. For the empty row we make the same estimate at a
fixed root and average over its possible positions.

Changing one remaining draw costs at most $K/n$. As in
\cref{gf:sample}, bounded differences and a union bound over
$O_K(n^K)$ prescriptions give positive probability that all the
required bounds hold for sufficiently large $n$. Thus the finite
family of factors has density at most $\beta$. The blowup
consequence of \cref{gf:sample} gives the assertion for any relation
mapping to every factor. Omitting the planting step proves the
other assertion.
\end{proof}

\begin{proof}[Proof of \cref{g:positive}]
Put $\lambda=1/q$.
For each balanced collection take the factors of \cref{lem:plant}
with
\[
 \mathcal B=\B_q,\quad
 a=1+(k-2)\binom q2,\quad
 d=1-(q+1/2)^{-p},\quad \beta=J_{q,p}(\pi_{\cI}(\D)).
\]
By \cref{weak:obstruction} these parameters work, since
$\beta-d\ge(q+1/2)^{-p}-(q+1)^{-p}>0$. Use a common large $n$
and take the product $Y$ of all these factors, repeating them
if necessary to have at least two. Projection gives each upper
bound. The lower examples in \cref{weak:obstruction} will give
all reverse inequalities once we prove that $Y$ has no legal coloring.

Suppose, to the contrary, that $Y$ has a legal coloring. For each
factor $i$ let $E_i$ be the projection of its records onto the
primary positions. We can choose the auxiliary witnesses in each
factor separately. Thus a primary tuple belongs to the product of
the $E_i$ if and only if it has an auxiliary completion in $Y$.
In particular, no numbered class contains a record of this product.

For a nonempty row we can extend any injective prescription on the
primary positions to the whole row. It follows that the $E_i$
satisfy the row or average bounds of \cref{sec:coordinate}.

\aside{Controlling the exceptional class.}
To lift a member of $\D$ we return to the full factors. In each
factor averaging the minimum bound gives a failure probability of
at most $\Delta=k\lambda+K^2/n$ even with one primary entry
prescribed. We next obtain a bound for auxiliary entries as well.

In each auxiliary sort discard any value whose prescription in
some position gives failure probability greater than $\sqrt\Delta$.
By Markov's inequality the discarded fraction is at most
$K\sqrt\Delta$. We retain all primary values. Conditioning the
other entries to survive now gives a one-entry failure bound of
$2\sqrt\Delta$ for large $q,n$. We use this restriction only when
lifting copies.

Fix $\eta>0$. If the $*$ class has measure at least $\eta$, 
\cref{lem:bags} embeds a member of $\D$ in the restricted product,
with all primary images in this class. Here $q$ need only be large
in terms of $K,B,\eta$, and $n$ can depend on the order of that
member for injectivity. This contradicts legality.

\aside{Using the planted copies.}
Apply \cref{g:cylinder,lem:read} with $m=0$ and identical maps.
Since the row size is at most $k-1$, one of the
$1+(k-2)\binom q2$ planted members of $\B_q$ in factor $j$
avoids every exceptional value. At each of its primary elements
choose any numbered color of section probability at least
$C\lambda$ if possible. Otherwise give it $*$, which has
probability at least $1/2$ by~\eqref{eq:light}.

Since the planted member admits no legal coloring, one of two
violations occurs. A monochromatic numbered record lifts by
\cref{gt:tensor}(i), as we can supply auxiliary witnesses separately
in each factor. For a starred copy of a member of $\D$, use its
starred sections as the allowed sets in \cref{lem:bags}. They have
measure at least $1/2$ in the restricted product of the remaining
factors, and the images are already distinct in factor $j$.
In either case the lifted configuration violates legality in $Y$.

The choices are effective. Choose $\kappa,\delta$ and then $\eta$
in \cref{g:cylinder}. Take $q$ large for that lemma and for
\cref{lem:bags} at measures $\eta,1/2$. Only now do we choose $n$
for the product estimates, injectivity and planting. In particular
the program determining $\D$ need not be known when $q$ is fixed,
provided its degree bound is known.
\end{proof}

%% file: sections/simultaneous.tex
\section{Proof of simultaneous transfer}\label{g:final}

We now turn the relation constructed at a fixed level into an
$r$-graph. By \cref{g:representation}, to prove the upper bound
it suffices to find one suitable ordering of the graph. For the
lower bound we must exclude copies in every ordering. The Ramsey
argument below provides both properties.

\subsection{From relations to hypergraphs}

Fix a finite set of colors and a finite list of ordered $r$-graphs
$J$, each with specified colors on its covered $t$-sets. Repetitions
of $J$ with different specifications are allowed. A coloring of the
primary domain of $Y$ exhibits a specification if some homomorphism
$A_t(J,<)\to Y$ respects all its colors.

\begin{lemma}\label{lem:ramsey}
Suppose that every coloring of the primary domain of $Y$ exhibits
a specification on the list. One can construct an ordered $r$-graph
$(B,<)$ with $A_t(B,<)\to Y$ such that every coloring of its
$t$-sets contains an order-preserving copy of some $J$ with the
specified colors.
\end{lemma}

\begin{proof}
Label some of the $j$-sets of an ordered set by elements of
$V_j(Y)$, for $t\le j<r$. Use one relation symbol per label on
increasing tuples, with at most one label per set. Two structures
agreeing on an induced substructure amalgamate freely. Take the
union of the label relations, extend the two orders and leave sets
meeting both new parts unlabeled. Thus the ordered class is Ramsey
by Hubi\v{c}ka and Ne\v{s}et\v{r}il~\cite[Corollary~4.2 of the preprint]{HN}.

Build a labeled structure $B_0$ by concatenating two kinds of
pieces. First include one labeled $t$-set for each primary label.
Next, for each specification and each homomorphism
$A_t(J,<)\to Y$, include the ordered vertex set of $J$ with its
covered faces labeled by the homomorphism.

Our aim is to find a copy of $B_0$ in which the color of each
labeled $t$-set depends only on its label. The label determines
the type of such a set. List the types as $D_1,\ldots,D_m$. For
each $i$ choose $B_i$ so that every coloring of the copies of $D_i$
in $B_i$ yields a copy of $B_{i-1}$ on which all copies of $D_i$
have the same color. These finite conditions can be checked by
enumeration. Starting with $B_m$ and applying them in reverse order
gives the desired copy of $B_0$.

Take as edges of $B$ those $r$-sets in $B_m$ whose face labels
form a record of $Y$. The labels give the required homomorphism.
On the selected copy of $B_0$ the pieces of the first kind define
a coloring of the primary domain of $Y$. By hypothesis this coloring
exhibits a specification. The piece of the second kind corresponding
to its homomorphism contains the required copy.
\end{proof}

\aside{Two variants.}
First, suppose each $J$ has at most $h$ covered faces of any one
size $t<j<r$. Within each piece of $B_0$ give these faces distinct
tags in $[h]$ for each $j$. Include the tags in the labels and
keep only edges with distinct tags at each size. This preserves
all pieces, and the types of labeled $t$-sets are unchanged.

Second, give vertices unary part labels in $[L]$. Use in $B_0$
all part assignments increasing along every edge of $J$, and
include a $t$-set for each primary type $(I,z)$, where $I$ is
an increasing list of parts and $z$ a primary label. After the
Ramsey selection keep only edges with increasing parts. Thus
if every coloring of these pairs exhibits a specification on
some such $J$, we obtain a strongly $L$-colorable $B$.
The unary labels do not affect free amalgamation. We use this
variant in \cref{sec:facets}.

\aside{The application at level $t$.} For $\D=\D_t(\F)$ and the colors $*,1,\ldots,q$, use two kinds of
specifications. Take an edge with all its $t$-sets colored $i$
for each $i\in[q]$, and each ordered member of $\F$ with all covered
$t$-sets colored $*$. A relation $Y$ with no legal coloring for
$\D$ satisfies the hypothesis of \cref{lem:ramsey}, since a copy
is in particular a homomorphism.

Now fix an arbitrary order $<'$ on $B$. Suppose that $A_t(B,<')$
embeds in a legally colored relation for $\D$. Pull the colors back
to the covered $t$-sets of $B$ and color the remaining $t$-sets
arbitrarily. Apply the Ramsey conclusion in the original order of
$B$. A numbered monochromatic edge contradicts independence. In
the other case we obtain a member of $\F$ whose covered $t$-sets
are all starred. The order that $<'$ induces on this copy gives a
member of $\D$ inside the starred class, since $\D$ includes every
ordering of each member. This too contradicts legality.

\subsection{Separating the levels}

We will take a disjoint union with one component for each level.
At a given level we want the corresponding component to have the
largest density. The tags in the first variant above allow us to
bound the densities of this component at all higher levels by a
constant independent of $q$.

\begin{lemma}\label{cap}
There is a constant $c<1$ depending only on $r,n_0$ such that for every $t\in[r-1]$ and all sufficiently large $q$ there is an $r$-graph $H_t$ with
\begin{align*}
 \pi_{\cS}(H_t)&=J_{q,p(\cS)}\bigl(\pi_{\cS}(\F)\bigr)
    &&\text{if }t(\cS)=t,\\
 \pi_{\cS}(H_t)&\le c &&\text{if }t(\cS)>t
\end{align*}
for all nondegenerate systems $\cS$, provided $v(F)\le n_0$ for all $F\in\F$.
\end{lemma}

\begin{proof}
Take $Y$ from \cref{g:positive} and apply the first variant of
\cref{lem:ramsey} with the specifications above and $h=2^{n_0+r}$.
Call the result $H_t$. In the prescribed order $A_t(H_t,<)\to Y$,
so \cref{g:representation,g:positive} give
\[
 \pi_{\cS}(H_t)\le\pi_{\cI}(Y)
 =J_{q,p(\cS)}\bigl(\pi_{\cS}(\F)\bigr)
 \qquad\text{if } t(\cS)=t .
\]
Conversely, by the coloring argument above, the legal examples in
\cref{weak:obstruction} avoid $\D_t(\{H_t\})$ in every order.
This gives the lower bound by \cref{g:representation}.

For $j>t$ the tags alone map $A_j(H_t,<)$ into the complete
relation with $h$ elements per sort. It has at most $h^{2^r}$
records, so its forbidden density is at most $c=1-h^{-2^r}$
for any rows, by the random injection bound in \cref{weak:obstruction}.
Apply \cref{g:representation}.
\end{proof}

For $r$-graphs $B_i$ with at least one edge each,
\begin{equation}\label{eq:union}
 \pi_{\cS}\left(\bigsqcup_{i=1}^m B_i\right)=\max_{1\le i\le m}\pi_{\cS}(B_i).
\end{equation}
Avoiding any one $B_i$ suffices for the lower bound. Above the
maximum find the copies in turn, deleting the vertices already used.
These deletions affect only $O(n^{r-1})$ tuples in~\eqref{eq:test},
so the error still tends to zero at every step.

\begin{lemma}[Connecting components]\label{lem:connect}
From an $r$-graph $H_0$ with an edge one can construct a connected
$r$-graph $H$ preserving $\pi_{\cS}(H_0)$ simultaneously for all
systems with $\pi_{\cS}(H_0)>1/2$.
\end{lemma}
\begin{proof}
Take a tree on the components. For each tree edge choose
vertices $x,y$, one in each component, and add the
edges $D\cup\{x\},D\cup\{y\}$ on a fresh $(r-1)$-set $D$.
This gives a connected $H$ with $\pi_{\cS}(H)\ge\pi_{\cS}(H_0)$.

For the reverse inequality we may assume a singleton is tested,
since by \cref{g:repr} ordinary density equals the density for one
singleton test. Take a symmetric rule of row bound
$d>\pi_{\cS}(H_0)>1/2$. By \cref{lem:palette} it accepts $H_0$
with positive probability.

Condition on all variables on the old vertices. Each new edge
uses just one old singleton variable, so its conditional probability
is at least $d$ almost surely. The two edges using the same $D$
therefore succeed together with probability at least $2d-1>0$.
Different pairs use disjoint fresh variables and hence are
conditionally independent. Thus the rule accepts $H$ with positive
probability, proving the reverse inequality.
\end{proof}

\begin{proof}[Proof of \cref{main}]
We choose the parameters in decreasing order of $t$. This lets us
use the orders of all previously constructed graphs when choosing
$q_t$. Make the choices simultaneously for all input families,
of which there are only finitely many up to isomorphism. Once the
graphs $H_j$ with $j>t$ are known, take $q_t$ large enough for
\cref{cap} and such that, for every family,
\[
 1-\frac1{q_t+1}>\max\left(\{1/2,c\}\cup\{1-1/|H_j|\colon j>t\}\right).
\]
Construct $H_t$ with this $q_t$. It has an edge by \cref{lem:ramsey}
with every $t$-set colored $1$.

For a test of level $t$, the value on $H_t$ is at least
$1-1/(q_t+1)$. On $H_j$ it is at most $c$ for $j<t$ by \cref{cap},
and at most $1-1/|H_j|$ for $j>t$ by a random injection.
Thus $H_t$ attains the maximum in~\eqref{eq:union}.
Apply \cref{lem:connect} to the union to obtain~\eqref{eq:main}
for all tests at once. The choices are effective by
\cref{g:positive,lem:ramsey}.
\end{proof}

\subsection{Several tests on the same host}
So far we have optimized the densities separately. If the same
host has to satisfy all tests in a collection $\mathfrak C$, the
joint density from \cref{g:repr} satisfies
$\pi_{\mathfrak C}^{\mathrm{joint}}(\F)\le
\min_{\cS\in\mathfrak C}\pi_{\cS}(\F)$.

\begin{corollary}\label{collection}
The graph $H$ in \cref{main} can be chosen to satisfy, in addition to \cref{eq:main},
\begin{align*}
 \pi_{\mathfrak C}^{\mathrm{joint}}(H)
 =J_{q_t,p}\bigl(\pi_{\mathfrak C}^{\mathrm{joint}}(\F)\bigr)
\end{align*}
for every nonempty collection $\mathfrak C$ of nondegenerate systems with the same $t$ and $p$. In particular, equality with the minimum of the individual densities holds for $H$ if and only if it holds for $\F$.
\end{corollary}

\begin{proof}
Take the union of the rows in \cref{g:representation}, as allowed
in Appendix~\ref{g:rep-proof}. The nonempty rows prescribe $k-p$
primary entries and the union is balanced by permutation invariance.
If both empty and nonempty rows occur, averaging gives the empty
row bound. Thus \cref{g:positive} already treats the joint condition.

For the joint density $H_t$ again attains the maximum
in~\eqref{eq:union}, since the upper bounds on every other
component hold for each test separately. The proofs of
\eqref{eq:union} and \cref{lem:connect} carry over, using any
tested singleton if there is one. Finally, all the densities in
the comparison undergo the same strictly increasing map $J_{q_t,p}$,
which proves the last assertion.
\end{proof}

For example, on four positions the systems $\{\{1,2\},\{2,3\},\{4\}\}$ and $\{\{1,2\},\{3,4\}\}$ both have $t=2$ and $p=4$. Thus \cref{collection} applies to this pair, although neither system is contained in the downward closure of any relabeling of the other.

%% file: sections/reduction.tex
\section{From ordinary densities to programs}\label{sec:reduction}

A transfer independent of the order of the input must, for
instance, give the same output densities after we add arbitrarily
many isolated vertices to each forbidden graph. The running time
of the construction may of course change. We factor the transfer
through a single real number $z$, as follows.
\[
 \pi^{(3)}(\F)\ \xrightarrow{\ h\ }\ z\ \xrightarrow{\ z\mapsto(c_b+d_bz)_b\ }\ \big(\pi_{\Syst}^{(r)}(H)\big)_{\Syst}.
\]
The second map follows from \cref{th:program} provided we can
supply a polynomial-time name for $z$ together with a time bound.
The elementary algorithm below computes ordinary densities, but
its running time is too large for the grid construction. We
therefore seek a single change of variable $h$ that gives such
a name for every input. We can also require that $h$ move each
algebraic number by a rational amount.

\begin{theorem}[Effective interpolation]\label{th:interp}
Let $(a_i)_{i\ge1}$ be a uniformly computable sequence in $[0,1]$.
There is a computable increasing homeomorphism $h$ of $[0,1]$ onto
itself such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item given $i$, one can compute a polynomial-time name with a bound
for $h(a_i)$,
\item $h$ maps the real algebraic points of the interval bijectively
onto themselves, and $h(a)-a\in\Q$ for every such point $a$.
\end{enumerate}
The bijection in \textup{(ii)} and its inverse are effective on
algebraic descriptions. One may require $h(1/2)=1/2$.
\end{theorem}

We prove this theorem in Appendix~\ref{sec:interp}. In (i) the
polynomial bounds the time needed to approximate $h(a_i)$ once
we have its name. Producing the name itself may take arbitrarily
long. In particular, we need never decide whether two terms of
the sequence coincide.

\begin{lemma}\label{lem:sample}
The ordinary densities of finite forbidden families are uniformly
computable, even when the uniformity $k\ge2$ is part of the input.
\end{lemma}
\begin{proof}
Let $\mathcal Q$ be the family of all homomorphic images of
members of $\F$, including the members themselves. A sufficiently
large fixed blowup of each image contains the corresponding
member of $\F$. Hence $\pi^{(k)}(\mathcal Q)=\pi^{(k)}(\F)$ by the
blowup theorem of Brown and Simonovits~\cite{BrownSimon}.

For $M\ge k$ let $a_M=\ex(M,\mathcal Q)$. We claim that
\begin{equation}\label{eq:sample}
 \frac{k!\,a_M}{M^k}\ \le\ \pi^{(k)}(\F)\
                     \le\ \frac{a_M}{\binom Mk}.
\end{equation}
For the lower bound take balanced blowups of an extremal
$\mathcal Q$-free graph on $M$ vertices. Any copy of a member
of $\F$ would project to a member of $\mathcal Q$. For the upper
bound average over the $M$-sets of a large $\mathcal Q$-free graph.
The gap between the bounds is at most
$1-(M)_k/M^k\le\binom{k}{2}/M$. Thus we obtain precision $2^{-n}$
by taking $M\ge 2^n\binom{k}{2}$ and computing $a_M$ by exhaustive
search over graphs and maps. This also covers the empty family.
\end{proof}

\begin{proof}[Proof of \cref{th:main} from \cref{th:program,th:interp}]
List all finite descriptions of forbidden families as
$\F_1,\F_2,\ldots$, allowing every source uniformity $k_i\ge2$.
By Lemma~\ref{lem:sample}
the sequence $a_i=\pi^{(k_i)}(\F_i)$ is uniformly computable.
Apply Theorem~\ref{th:interp} once to this entire sequence.
For a test $\Syst$ in class $b$ of Theorem~\ref{th:program} put
\begin{equation}\label{eq:Psi}
                      \Psi_{r,\Syst}(x)=c_b+d_b\,h(x).
\end{equation}
Given $\F$, find its index $i$ and compute a polynomial-time
name with a bound for $h(a_i)$. Use this name in every class.
Theorem~\ref{th:program} now gives a single connected graph
satisfying~\eqref{eq:universal}.

For algebraic $x$ we have $h(x)=x+q_x$ with $q_x\in\Q$. Since
$d_b$ is a nonzero rational, $\Psi_{r,\Syst}(x)=c_b+d_bq_x+d_bx$
generates $\Q(x)$. Conversely, if $\Psi_{r,\Syst}(x)$ is
algebraic, so is $h(x)$, and hence so is $x$ by
Theorem~\ref{th:interp}(ii). The effective bijection there
also gives the asserted algorithm on algebraic descriptions.
\end{proof}

\aside{Recovering the other coordinates.}
For tests $\Syst,\mathcal T$ in classes $b,b'$ respectively,
every graph produced in this proof satisfies
\[
 \pi_{\mathcal T}^{(r)}(H)=c_{b'}+
    \frac{d_{b'}}{d_b}\big(\pi_{\Syst}^{(r)}(H)-c_b\big).
\]
Thus the nondegenerate densities of $H$ generate the same field
even for a transcendental input. For an algebraic input this
field is also the one generated by the input.

More generally, choose a separate ordinary family $\F_b$ for each
class $b$. Supplying the name of $h(\pi(\F_b))$ in class $b$ to
\cref{th:program} realizes all the resulting values on one graph.
The common choice $\F_b=\F$ recovers \cref{th:main}.

%% file: sections/assembly.tex
\section{How the components fit together}\label{sec:sclass}

We prove \cref{th:program} by constructing one component for
each class of tests. Two operations on graphs let us compute
the densities of a component by passing to tests of smaller
uniformity. Neither operation depends on the test.

\subsection{Two bounds and two operations}

Write $\hchi(G)$ for the least number of vertex colors making every
edge rainbow. For a $k$-graph $G$ and $L\ge k$,
\begin{equation}\label{eq:strong}
 \hchi(G)\le L\ \Longrightarrow\
 \pi(G)\le u_k(L):=1-1/\binom Lk,\qquad
 \pi(G)<(L)_k/L^k\ \Longrightarrow\ \hchi(G)\le L .
\end{equation}
Indeed, a strong $L$-coloring embeds $G$ in a blowup of
$K_L^{(k)}$. The first implication follows from the blowup
theorem and averaging over $L$-sets. For the second, if $G$
has no strong $L$-coloring, every complete $L$-partite graph
avoids $G$. The bound $1-1/|G|$ in \cref{g:final} may approach
one as the input program grows. In~\eqref{eq:strong} it suffices
to bound the number of colors independently of the program.

The \emph{support} of a test system is the union of its members.
We say the system \emph{covers} if its support consists of all
positions. Recall from \cref{g:repr} that $\pi_{\R}$ denotes the
joint density for a collection $\R$ of systems. Let
$\mathfrak C(\R)$ consist of those systems in $\R$ that cover.
For a collection $\mathfrak C$ of covering systems on $[k+1]$ put
\[
 \operatorname{lk}_i\Syst=\{I\setminus\{i\}\colon i\in I\in\Syst\},
 \qquad
 \mathfrak L(\mathfrak C)=
 \{\operatorname{lk}_i\Syst\colon \Syst\in\mathfrak C,\ i\in[k+1]\},
\]
relabeling the remaining positions on $[k]$. All systems in this
section are downward closed and omit the full set.

\begin{theorem}[Restricting to covering tests and taking links]\label{thm:slink}
There are effective operations $\mathcal M,\mathcal U$ taking
a $k$-graph $F$ with an edge to a $k$-graph and a $(k+1)$-graph
respectively, such that
\begin{align}
 \pi_{\R}^{(k)}(\mathcal M F)
 &=\pi_{\mathfrak C(\R)}^{(k)}(F),\label{eq:smask}\\
 \pi_{\mathfrak C}^{(k+1)}(\mathcal U F)
 &=\pi_{\mathfrak L(\mathfrak C)}^{(k)}(F).\label{eq:slink}
\end{align}
Here $k\ge3$, $\R$ is a collection on $[k]$ with a covering
member, and $\mathfrak C$ is a nonempty collection of covering
systems on $[k+1]$. A given bound on the strong chromatic number
of $F$ yields effective bounds on those of both outputs.
\end{theorem}

Combining the operations, put $\mathcal P F=\mathcal M(\mathcal U F)$.
For every collection $\R$ with a covering member we obtain
\begin{equation}\label{eq:siter}
 \pi^{(k+1)}_{\R}(\mathcal P F)
       =\pi^{(k)}_{\mathfrak L(\mathfrak C(\R))}(F).
\end{equation}
Thus we can pass to the links of the covering members even
when other members of $\R$ do not cover.

\subsection{Where to stop}

Start with $k=r$ and $\R=\{\Syst\}$, taking downward closures
throughout. Let $\C_k$ consist of $k-1$ distinct facets of a
$k$-set and all their subsets. Apply the following rules in order.
\begin{enumerate}
\item If $\R$ contains $\C_k$ up to permutation, stop in class $C_k$.
\item If no member covers, stop in class $V_{k,s}$, where $s$
is the largest support size, increased to one if it is zero.
\item If $k=3$, stop in class $A$.
\item Otherwise replace $\R$ by $\mathfrak L(\mathfrak C(\R))$,
decrease $k$ by one and repeat.
\end{enumerate}
If a link contained every facet, the original system would
contain all $k-1$ facets through the deleted position, so the
first rule would already have applied. Thus every collection
encountered is nondegenerate.

At a stop in $C_k$ the joint density equals $\pi_{\C_k}$, since
every nondegenerate system is contained in $\C_k$ up to permutation.
At a stop in $A$ some member tests all three singletons and each
member contains at most one pair. Hence the joint density lies
between $\pi_{\vp}$ and $\pi_{\sg}$. Our construction will make
these two bounds equal, with common examples for the lower bounds.

For example, on four positions the system of all six pairs has
all three singletons in each link and belongs to $A$. Two triples
give a link with two pairs at a common position, hence class $C_3$.
A single triple stops at once in $V_{4,3}$.

\aside{Representatives of all classes.}
In the following table $3\le k\le r$ and $t=r-k$. Close the
displayed systems downwards.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Class & One representative on $[r]$\\
\midrule
$C_k$ & Any $k-1$ distinct facets\\
$A$ & All $(r-2)$-sets\\
$V_{k,1}$ & All $t$-sets\\
$V_{k,s}$, $2\le s<k$ & All $t$-sets and one $(t+s)$-set\\
\bottomrule
\end{tabular}
\end{center}
In fact, every nondegenerate system with $a\ge2$ facets belongs
to $C_{a+1}$. Taking a link cannot increase the number of facets.
By successively deleting positions common to all $a$ facets we
retain all of them and preserve coverage down to arity $a+1$.

The second representative descends to the singleton system on
triples. In the last two rows the complete layer forces coverage
for exactly $t$ steps. After these steps the extra set leaves at
most $s$ positions in the support, with equality if every deleted
position belongs to that set. Neither row ever yields more than
one facet. Thus every class occurs, and the number of classes is
\[
          (r-2)+1+\sum_{k=3}^r(k-1)=\binom{r+1}{2}-2 .
\]
This counts the classes used in our construction. We need no
assumption that tests in a class give equal densities on arbitrary
forbidden graphs.

\subsection{The intervals}

The target values increase from left to right in the list
\begin{equation}\label{eq:order}
 C_r,\ldots,C_4,\quad(C_3,A),\quad
 (V_{3,2},V_{3,1}),\quad\ldots,\quad
 (V_{r,r-1},\ldots,V_{r,1}).
\end{equation}
Each $C_k$ with $k\ge4$ forms a group by itself. For $r=3$ the
list begins with $(C_3,A)$. To \emph{realize a group above $a$},
first choose disjoint nontrivial closed intervals with rational
endpoints in $(a,1)$, one per class in the indicated order.
Then, for each class $b$ in the group, given a polynomial-time
name with a bound for $y_b$ in its interval, construct a $k$-graph
$G_b$ satisfying the following conditions.
\begin{itemize}
\item its joint density on every terminal collection of class
$b$ is $y_b$,
\item on terminal collections of every other class in that
group its density lies strictly below the other interval,
\item $\hchi(G_b)$ is bounded effectively before the name is given.
\end{itemize}
All interval choices and constructions are to be effective.

\begin{lemma}[Vertex colors]\label{lem:vertex}
For $k\ge3$ the group $(V_{k,k-1},\ldots,V_{k,1})$ can be
realized above any given rational $a<1$. The graphs can be
taken linear and have density zero on every covering system.
\end{lemma}

\begin{lemma}[Facet colors]\label{lem:facet}
For $k\ge4$ the group $C_k$ can be realized above any given
rational $a<1$. The same holds for the group $(C_3,A)$.
\end{lemma}

We prove these lemmas in \cref{sec:physical,sec:facets}, respectively.
Consider first how they apply to triples. Construct the cherry
and uniform components, then place the codegree and ordinary
intervals above the ordinary density bounds of both components.
The two linear components for these last intervals have density
zero on both covering tests. Within each pair the second
condition above is essential. In particular, the component
attaining the uniform value must have cherry density below
the cherry interval.

\begin{proof}[Proof of \cref{th:program}]
Process the groups in~\eqref{eq:order}, lifting each component
of arity $k$ to arity $r$ by $r-k$ applications of $\mathcal P$.
For each new group take $a$ to be the maximum of $1/2$, the
earlier right endpoints and the bounds~\eqref{eq:strong} on the
ordinary densities of the earlier lifted components. The bounds
on the strong chromatic numbers in the theorem and the two
lemmas allow us to choose all intervals before we receive the
programs. For $I_b=[c_b,c_b+d_b]$ prescribe $y_b=c_b+d_bz_b$.

Fix a test whose descent stops at arity $k$. By~\eqref{eq:siter}
the lifted component for its class has the prescribed density.
Every earlier group lies below this value by the choice of $a$,
and every other component in the same group does so by
construction. Consider a component from a later group, of arity
$j$ before lifting.
\begin{itemize}
\item If $j<k$, the order of the groups forces the stop to be
in $C_k$. The link at the position common to the $k-1$ facets
contains every facet. Applying~\eqref{eq:siter} once more gives
density zero.
\item If $j\ge k$, the later group must be a vertex group.
For $j>k$, the collection at arity $j$ has a covering member
since the descent continued past $j$. For $j=k$, the stop is
in $C_k$ or $A$, so again the collection has a covering member.
In either case the component has joint density zero by
\cref{lem:vertex}.
\end{itemize}
By~\eqref{eq:union} the disjoint union therefore has the prescribed
density for every test. All these values exceed $1/2$, so
\cref{lem:connect} makes the union connected while preserving them.
\end{proof}

%% file: sections/links.tex
\section{Two operations on forbidden graphs}\label{sec:return}
We now prove \cref{thm:slink}. In both constructions we place
copies of $F$ on blocks meeting pairwise in at most one vertex.
For the upper bounds we shall discard the singleton variables.
The events that the rule accepts the individual blocks will then
be independent.

\subsection{Choosing blocks with small intersections}
The following lemma lets us prescribe the order of the vertices
in each block. We use it again in \cref{sec:physical} to pass
from a relation to a linear forbidden graph.

\begin{lemma}\label{lem:thin}
Fix a finite set $U$ and finitely many tuples in $U$, each
with a prescribed color at every position from a fixed finite
alphabet. Suppose every coloring of $U$ realizes some prescription.
One can replace each point by a cluster and select finitely many
lifts of the tuples, with the same property for all colorings of
the enlarged set. Each lift has distinct entries and two lifts
intersect in at most one point.
\end{lemma}
\begin{proof}
Replace each point by a cluster of size $N$. For each tuple
choose $\lceil N^{4/3}\rceil$ independent random lifts, sampling
uniformly without replacement within each cluster so that even
repeated entries receive distinct representatives.

Fix a coloring of the enlarged set and assign to each point a
most frequent color in its cluster. Some tuple realizes its
prescription under this coloring of $U$. Each lift of that tuple
then succeeds with probability bounded below by a positive
constant for large $N$. A binomial tail bound and a union bound
over the $\exp(O(N))$ colorings give $\Omega(N^{4/3})$ successful
lifts for every coloring with high probability.

The expected number of pairs of lifts meeting in at least two
points is $O(N^{8/3}/N^2)=o(N^{4/3})$. Hence for some outcome we
can delete one lift from each such pair and still have a success
for every coloring. Exhaustive search makes the construction
effective.
\end{proof}

\subsection{Two constructions and their lower bounds}
Label $V(F)=[f]$. Each block has $f$ leaves labeled $1,\ldots,f$
and, in the second construction, one additional vertex called
the root. Distinct blocks will meet in at most one vertex.
For both lower bounds we use the ordered rules of
Lemma~\ref{lem:palette}.

\aside{Leaving a position free.}
Find a strong coloring of $F$ with $L=\hchi(F)$ colors by finite
search and put $q=1+\binom Lk$. We require a system of unrooted
blocks with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $q$-coloring of its vertices has a monochromatic block.
\item For each permutation of $[f]$ some total order of the vertices
reads the labels of every block in that permutation.
\end{enumerate}
Place a copy of $F$ on the labeled leaves of each block and take
the union to form $\mathcal M F$.

Start with a rule avoiding $F$ and give each vertex a further
independent uniform color in $[q]$. Accept a tuple if it uses at
least two new colors or the old rule accepts it. By (i), any copy
of $\mathcal M F$ would contain a monochromatic block on which
the old rule accepts $F$. This has probability zero.

A covering test sees every new color, so its row bound persists.
A noncovering test leaves at least one color free, giving
conditional acceptance probability at least $1-1/q$. This
suffices by~\eqref{eq:strong}, since the right side
of~\eqref{eq:smask} is at most $u_k(L)$.

To construct the blocks take $Lq$ parts, each a copy of
$\binom{[N]}{f!}$. Read each set as an increasing vector, indexing
its coordinates by the permutations of $[f]$ in a fixed order.
Allow a block if the $L$ colors of $F$ go to distinct parts
and its leaf vectors satisfy
\[
      z_{\sigma(1)}(\sigma)<\dots<z_{\sigma(f)}(\sigma)
                      \quad\text{for every permutation }\sigma .
\]
Sorting by coordinate $\sigma$, with ties broken arbitrarily,
gives (ii). The parts give a strong coloring of the resulting
graph.

For (i), give each $f!$-set the vector of its colors in the $Lq$
parts. For large $N$, Ramsey's theorem gives $f\cdot f!$ points
on whose $f!$-subsets this vector is constant. In the common
vector choose $L$ parts with the same color and assign them to
the $L$ color classes of $F$. Divide the points in order into
$f!$ runs of length $f$, one per permutation. In run $\sigma$
give the $j$th point to leaf $\sigma(j)$. The resulting block is
monochromatic and satisfies the required inequalities.

Finally apply \cref{lem:thin} with all monochromatic prescriptions.
The parts and orders lift to the new vertices, giving (ii) and
a strong coloring with at most $Lq$ colors.

\aside{Raising the uniformity.}
Take two parts $\{u_{i,a}\}$ and $\{v_{i,a}\}$ indexed by
$i\in[f]$ and $a\in\mathbb F_p$ for a prime $p>f$. Use the blocks
\[
 \{u_{i,a}\}\cup\{v_{j,a+ij}\colon j\in[f]\},
 \qquad \{v_{j,b}\}\cup\{u_{i,b-ij+1}\colon i\in[f]\}.
\]
In each block the first vertex is the root, and the first
subscript of each leaf gives its label. Two distinct roots in
the same part have at most one common leaf, since the equation
for its label has at most one solution in $\mathbb F_p$. Blocks
with roots in opposite parts could meet twice only if
$b=a+ij$ and $a=b-ij+1$ simultaneously. Thus the blocks form
a linear system.

On each block append the root to every edge of $F$ on its
labeled leaves. Let $\mathcal U F$ be the union. Color each
vertex by the strong color of its label, using disjoint palettes
in the two parts. This gives $\hchi(\mathcal U F)\le2L$.

On an ordered $(k+1)$-set with least vertex $x$, apply the old
rule to the remaining $k$ vertices. For each nonempty face $J$
of that $k$-set, including the whole set, use the variable of
$\{x\}\cup J$. The least vertex of a proposed copy of
$\mathcal U F$ roots a block. Acceptance of this block would
give a copy of $F$ accepted by the old rule, so avoidance is
preserved. The variables used by the new rule and prescribed by
a test correspond exactly to the faces of its link at the
position of $x$. Thus the row bounds for $\mathfrak L(\mathfrak C)$
give the required bounds for $\mathfrak C$.

\subsection{A common order for the upper bounds}
Every covering system tests all singletons. To remove their
variables we use a more general observation that also applies
to collections containing systems of different levels.

\begin{lemma}[Discarding small faces]\label{lem:smallfaces}
Let $2\le t<r$. If every system in $\R$ tests all $(t-1)$-sets,
the supremum in \cref{lem:palette} is unchanged when the ordered
rule is required to ignore all variables on faces smaller than $t$.
\end{lemma}
\begin{proof}
On a countable vertex set, fix all variables on faces smaller
than $t$. Every test sees these variables whenever they occur
in an edge. By Fubini, almost every choice preserves both the
zero probability of every forbidden copy and the conditional
bounds for every edge on the remaining faces.

The resulting rule may depend on the edge. Delete the small
faces from each test and apply \cref{g:strip} to the constant
sequence of these rules. Downward closure gives
\eqref{eq:compacttest} with zero error, so the common rule has
the required properties.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:slink}]
Suppose one of the two left sides exceeds the corresponding
right side. Retain only the covering systems on the left.
By \cref{lem:smallfaces} with $t=2$ there is an ordered rule
avoiding the constructed graph, with row bound $d$ strictly
above the right side and using no singleton variables. Distinct
blocks now use disjoint randomness. It remains to find one
vertex order in which each block is accepted with positive
probability.

For $\mathcal M F$, the rule accepts $F$ with positive probability
in some order by \cref{lem:palette}. Property (ii) realizes this
order on every block simultaneously.

For $\mathcal U F$ we derive two rules on the leaves by putting
the root first or last. In either rule, assign to each nonempty
leaf face $J$ the variable of $J\cup\{\text{root}\}$ and, when
$|J|\ge2$, also the variable of $J$. The groups so obtained are
independent. If a link tests $J$, downward closure ensures that
the original system tests every variable in this group.
Conditioning on just the tested groups thus gives the row bound
$d$. Since the original rule satisfies all permutations of each
test, this holds for every link in $\mathfrak L(\mathfrak C)$
with either choice of root position.

By \cref{lem:palette} each choice gives a leaf order in which
$F$ is accepted with positive probability. Put the two parts
in succession. Sort the second part by leaf label in the order
obtained with the root first, and the first part in the order
obtained with the root last. Break ties arbitrarily. Every block
is then accepted with positive probability. In both constructions
independence gives a positive probability of accepting the whole
graph, a contradiction.
\end{proof}

%% file: sections/relations.tex
\section{From a prescribed value to finite rules}\label{sec:statement}

Fix a terminal class from \cref{sec:sclass} and a target value $y$
in its interval. We seek a component attaining $y$ on this class.
For every other class in the same group its density must lie below
the corresponding interval. We deal first with attaining $y$.

The example of triples separates two choices in the proof. For
both codegree and cherry density we fix two entries of a record
and minimize the probability of completing it. The calculation in
\cref{sec:degree} therefore serves both purposes. The difference
appears when we assign the colors to the graph. For codegree we
color vertices (\cref{sec:physical}), whereas for the cherry test
we color pairs (\cref{sec:facets}). In general the choices are as
follows.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Terminal class & Location of labels & Objective on records\\
\midrule
$V_{k,1}$ & Vertices & Average\\
$V_{k,s}$, $2\le s<k$ & Vertices & Minimum over $s$ fixed entries\\
$A$ & Pairs of a triple & Average\\
$C_k$ & Facets & Minimum over $k-1$ fixed entries\\
\bottomrule
\end{tabular}
\end{center}
We can thus carry out the optimization on a single domain with $k$
ordered positions, the one-sort case of \cref{g:repr} with $r=k$
and $t=k-1$. The final step realizes the resulting rules on
vertices or on facets.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    every node/.style={align=center,inner sep=2.5pt},
    patharrow/.style={->,thin,shorten >=1pt}]
  \node (grid) at (0,0)
    {Check the digits of $x$ on a grid (\cref{lem:grid}).};
  \node (avg) at (-3.6,-1.12)
    {\textit{Average} (\cref{prop:scalar})\\
     Complete a square at each corner.};
  \node (row) at (3.6,-1.12)
    {\textit{Minimum row} (\cref{prop:degree})\\
     Pass marked mass back to the root.};
  \node (both) at (0,-2.55)
    {Replace the typed rules by forbidden relations (\cref{lem:cert}).\\
     Add numbered colors to shift $\alpha=P(x)$ to $y$ (\cref{sec:calibration}).};
  \node (vertex) at (-3.6,-3.98)
    {\textit{Vertex colors} (\cref{sec:physical})\\
     Realize the rules on a linear $k$-graph.};
  \node (facet) at (3.6,-3.98)
    {\textit{Facet colors} (\cref{sec:facets})\\
     Use a bounded number of vertex parts.};
  \draw (grid.south) -- (0,-.46);
  \draw[patharrow] (0,-.46) -| (avg.north);
  \draw[patharrow] (0,-.46) -| (row.north);
  \draw (avg.south) |- (0,-1.835) -| (row.south);
  \draw[patharrow] (0,-1.835) -- (both.north);
  \draw (both.south) -- (0,-3.265);
  \draw[patharrow] (0,-3.265) -| (vertex.north);
  \draw[patharrow] (0,-3.265) -| (facet.north);
\end{tikzpicture}
\end{center}

The calculation runs from $x$ to $y$. To construct a graph for a
given $y$, we first work backwards, solving~\eqref{eq:calibration}
for $x$. We give the steps common to both objectives here so that
the two optimizations can be read independently.

\subsection{Relations, palettes, and types}

For upper bounds we use finite relations. For lower bounds we
sample from weighted palettes. The difference between them is
important when two prescribed positions receive the same color.

A \emph{weighted palette} consists of a finite probability space
of colors and a set of allowed records of length $k$. Colors in a
record may repeat. Its \emph{scalar value} is the probability that
$k$ independent draws form an allowed record. To define its
\emph{$s$-row value}, fix any $s$ positions and prescribe colors
from the support, allowing repetitions. Complete the record by
independent draws in all remaining positions. The row value is the
minimum success probability over the positions and prescriptions.

For a relation the law is uniform, the prescribed entries must be
distinct, and any collision in the completed record counts as a
failure. We use $s=0$ for the scalar objective and put
\[
               p=k-\max\{s,1\}.
\]
The \emph{averaged root degree} of an element is the success
probability when we fix it in a uniformly chosen position and
sample the other entries. In $V_{k,1}$ the subscript $1$ denotes
a support size in the classification. Its objective is scalar,
so throughout the calculation for this class we set $s=0$.

Assign each element a type from a fixed finite set. A \emph{typed
prohibition} specifies formal variables, a type for each variable,
and a finite list of required records on these variables. A typing
is legal if it admits no type-preserving homomorphism from any
prohibition. By composition, a legal typing pulls back along a
homomorphism. All requirements are positive. We may require the
presence of a record but cannot test its absence directly.
A choice of types or records abbreviates a finite list of
alternatives. The \emph{profile} of a record is the multiset of
its types. Forbidding a profile forbids every ordering.

The \emph{degree} of a pattern is the maximum degree of the graph
joining formal variables occurring together in a record.
A pattern is linear if two distinct records share at most one
variable. For an ordered $k$-graph $J$, let $A(J)=A_{k-1}(J,<)$ have as variables
the covered facets, namely the $(k-1)$-sets in edges. Each edge
$v_1<\dots<v_k$ contributes the record of its facets in the order of
the omitted vertex. A pattern of this form is called canonical.
For example, $123$ and $124$ give the records $(23,13,12)$
and $(24,14,12)$ on five formal variables. A homomorphism can
identify more variables. We measure degree before identifications.

\subsection{Requirements on the typed prohibitions}

In each optimization, a program for $x$ in a fixed interval will
give typed prohibitions with target value $\alpha=P(x)$. We call
their types \emph{old} to distinguish them from the colors added
when we shift the value. We shall verify four properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Legally typed relations have limiting upper value at most
$\alpha$, and symmetric legally typed palettes approach $\alpha$.
Here symmetric means invariant under all permutations of the entries.
\item All monochromatic profiles are forbidden. The number of types
and the degrees of the prohibitions have effective bounds independent
of the program.
\item There are fixed $d_0\le\alpha$, $\sigma>0$ and an order
threshold with the following separation property. In a legally
typed relation of at least this order and value at least
$d_0-\sigma$, two distinct proposed types at a root have common
completion probability at most $d_0-4\sigma$ under the single-record
prohibitions. In the scalar case average over root positions.
In the row case put the root in the first position and choose
$s-1$ further distinct entries in the next positions so as to give
this bound. They can be chosen away from two specified elements.
\item All prohibitions are linear. For $A$ and $C_k$ they are also
canonical. Their underlying ordered $k$-graphs admit vertex
colorings increasing along every edge, with a uniform bound on
the number of colors.
\end{enumerate}
The bounds and thresholds in \textup{(ii)}--\textup{(iv)} are fixed
before we receive the program. Property \textup{(i)} identifies the
optimum among legally typed relations. To apply the product argument
we must now eliminate the types. Separation in \textup{(iii)} lets
us recover a type from a small sample, while \textup{(ii)} keeps the
degree bounded when we combine many such samples. We return to
\textup{(iv)} when we place the labels on the graph.

\subsection{Certificates of bounded degree}\label{sec:twosamples}

Suppose that a large host has no legal typing. We want to exhibit
a bounded-degree relation that maps to the host and itself has no
legal typing. To do so we shall test all possible typings of one
small sample. We describe the sampling argument separately, since
we use it again for lists of possible types in \cref{sec:agree}.

For $s>0$ call a set $S$ \emph{adequate} at threshold $d$ if,
for every choice of $s$ positions and distinct entries from $S$,
the probability of completion within $S$ is at least $d$.
A point $x$ is \emph{good for} $S$ if the same bound holds with
$x$ first and any $s-1$ distinct points of $S\setminus\{x\}$ in
positions $2,\ldots,s$, again completing within $S$.
For $s=0$ use averaged root degrees throughout.

\aside{Two rounds of sampling.}
A typical sample $S$ controls most points, but even one exceptional
point could prevent us from testing a typing of the whole host.
For each point $x$ we therefore insert an intermediate sample $T_x$.
The points of $T_x$ must be good for $S$, and only $x$ needs to be
good for $T_x$.

Suppose that the whole domain is adequate at $d+\gamma$, where
$\gamma>0$. For every sufficiently large fixed $M$ and then
sufficiently large domain, there is an adequate $M$-set $S$ at
$d$ such that for every point $x$ there is an adequate $M$-set
$T_x$ at $d$, disjoint from $S\cup\{x\}$, with
\[
       \text{every point of } T_x \text{ good for } S,
       \qquad x\text{ good for } T_x .
\]
To see this, apply the sampling estimate of \cref{gf:sample} to a
random $M$-set. The probability that it is inadequate or fails at
a fixed external root is $O_k(M^k)e^{-\Omega_{k,\gamma}(M)}$.
For adequacy, taking a union bound over the $\binom{k}{s}$ choices
of positions costs only a factor depending on $k$. With an external
root fixed, changing one unexposed draw still changes the completion
probability by at most $k/M$.

By averaging, we can choose an adequate $S$ for which at most an
$M^{-2}$ fraction of the domain is bad, counting $S$ itself as bad.
Now fix $x$ and draw $T_x$ separately. The chance of hitting a bad
point or $x$ is at most $1/M+o(1)$. The preceding estimate controls
both remaining failures, so a suitable $T_x$ exists for each $x$.
No simultaneous choice by a union bound over all $x$ is needed.

Write $\pi(\D)$ for the density of a finite list of relations in
the chosen objective.

\begin{lemma}\label{lem:cert}
There is a computable finite list $\D$ of relations admitting no
legal typing on the old types, with $\pi(\D)=\alpha$. Its members
have degree at most $B$ and include a complete relation of order $h$.
Both $B$ and $h$ are effective and independent of the program.
\end{lemma}
\begin{proof}
Let $m$ be a uniform effective upper bound on the number of old
types, as in \textup{(ii)}. Let $b$ and $L$ bound the degree
and order of the prohibitions, respectively. Only $L$ may depend on
the program. With $h=m(k-1)+1$, every typing of the complete relation
of order $h$ gives $k$ points the same type, contrary to
\textup{(ii)}. We shall enumerate all relations with no legal typing
up to the order and degree bounds derived below.

Consider a large host with no legal typing, adequate at $d_0$.
Apply the two rounds of sampling with $d=d_0-\sigma$, choosing $M$
large enough for separation as well. Whenever we make formal copies
of host vertices, the \emph{pullback} on them includes exactly the
records whose images are host records.

A legal typing of an adequate sample determines at most one type
for a good point in the pullback. Two choices would share all
the point's completions into the sample, contradicting (iii).
In particular, in the pullback on two copies of $S$, corresponding
points must have the same type. They share all completions into
the first copy, and the other prescribed entries in (iii) can
avoid the original point.

\aside{Testing one typing.}
Fix a legal typing of $S$. To determine the type of $x$, take the
pullback on $S$, a fresh copy of $T_x$, and a fresh copy of $x$.
Call this a request for $x$. If the typing extends, uniqueness first
determines the types on $T_x$ and then the type at $x$.

If a request fails, retain just that request. Otherwise the forced
types give a typing of the host, which must violate some prohibition.
Retain a request for each formal variable of that prohibition and
add the required records on the requested vertices. Distinct formal
variables receive separate copies even when they have the same
image in the host.

\aside{Keeping the degree bounded.}
Repeat this procedure for each legal typing of $S$. Attaching all
the retained requests to $S$ would give its vertices too many
neighbors. Instead, put all the requests in a single list, assigning
a fresh copy of $S$ to each. Starting with the original $S$, take
pullbacks on each pair of consecutive copies. Any legal typing must
then agree on corresponding points along the list. It therefore
fails on the requests retained for its initial typing.

The resulting relation maps to the host. There are at most
$m^M(L+1)$ requests. Each copy of $S$ meets only its neighbors and
its own request, and the records of a violated prohibition contribute
at most $b$ neighbors at a requested vertex. We may therefore bound
the order and the degree, respectively, by
\[
       h+M+m^M(L+1)(2M+1),\qquad B=h+b+4M+2 .
\]

\aside{The density of the list.}
Fix a positive gap above $\alpha$. In the scalar case first prune
as in \cref{weak:obstruction} to obtain minimum averaged root degree
above $\alpha$ by half the gap. In the row case the row bound already
gives adequacy at $d_0$. In either case, at sufficiently large orders
\textup{(i)} rules out a legal typing. The certificate just constructed
then maps to the host. Since \cref{gf:sample} allows us to forbid
homomorphisms, this proves the upper bound.

For the reverse inequality, sample from the symmetric legal palettes
in \textup{(i)}. The sampled relations inherit the typing. Distinct
sample points may have the same color, but the palette bound includes
all such prescriptions. The sampling estimate now gives the lower
bound.
\end{proof}

\subsection{Adding colors and choosing the input}\label{sec:calibration}
The list in \cref{lem:cert} realizes $\alpha$. We must place its
shifted value in an interval above those chosen for earlier groups
in~\eqref{eq:order}. We first calculate the effect of adding $q$
colors and then invert the calculation to recover the input $x$.

For a chosen objective write $b=(1-\alpha)^{-1/p}$ and $u=1/(q+b)$.
Add $q$ numbered types to the original, or \emph{old}, types.
Keep the old prohibitions, forbid monochromatic records on each
numbered type, and otherwise allow mixed records. For the list
$\D$ of \cref{lem:cert}, a legal extended typing gives a legal
coloring for $\D$ by merging the old types into one star. Thus
no member of $\B_q$ from \cref{weak:obstruction} admits such
a typing. Neither does the product of \cref{g:positive}.

Give the symmetric old palette total mass $bu$ and each numbered
color mass $u$. A row prescribed in one part loses at most
$u^p+o(1)$ and a mixed row loses nothing. The scalar loss tends
to $qu^k+(1-\alpha)(bu)^k=u^{k-1}$. The extended palettes
therefore approach
\begin{equation}\label{eq:join}
                 J_{q,p}(\alpha)=1-(q+b)^{-p}.
\end{equation}
For a scalar objective we may maximize the value over all
weightings of each finite palette and discard zero weights.
At the optimum the partial derivatives on the support agree.
They are $k$ times the averaged root degrees. When the palette
is symmetric, fixing any color in any position now gives its
scalar value. These optimized values still approach the target
whenever the upper bound is proved, since the legal support
cannot violate that bound.

\aside{Calibration.}
In \cref{sec:scalar,sec:degree} the old value is $\alpha=P(x)$,
where $x$ belongs to a fixed rational interval $I$ and $P$ has
one of the two forms
\[
       P(x)=A_0+A_1x,\qquad P(x)=a-\frac{b'}{n+\beta(x)}.
\]
Here $A_1,b'>0$ and $\beta$ is increasing rational affine,
with all coefficients rational. Both functions are strictly
increasing and fractional linear on $I$. Once $q$ is fixed,
choose a nontrivial closed interval with rational endpoints
strictly inside $J_{q,p}(P(I))$ by approximating the endpoints.
For a requested value $y$ in that interval set
\begin{equation}\label{eq:calibration}
       x=P^{-1}\!\left(1-\big((1-y)^{-1/p}-q\big)^{-p}\right).
\end{equation}
Then $J_{q,p}(P(x))=y$. Rational arithmetic and bisection give
a polynomial-time name with a bound for $x$ from one for $y$.
All denominators and positive radicands stay away from zero on
the fixed compact interval. For codegree on triples the equation
is simply $1/(1-y)=q+n+\beta(x)$.

Thus we may choose $q$ \emph{before} writing the program for $x$.
This order of choices requires the bound on $q$ in \cref{g:positive}
to be independent of the order of a long prohibition.

It remains to construct the typed rules. Section~\ref{sec:grid}
verifies the digits. Each digit at depth $t$ must contribute with
weight $64^{-t}$. For the average we obtain this weight by squaring
$8^{-t}$ in \cref{sec:scalar}. For a minimum row, one factor comes
from a site mass and the other from iterating a linear equation
in \cref{sec:degree}.

%% file: sections/grid.tex
\section{Verifying the digits on finite grids}\label{sec:grid}
For each $t$ we shall compute a signed digit of $x$ on a square
grid of side $2^t$. We read the digit at the corner $(0,0)$.
How can a fixed alphabet suffice to check the computation as
$t$ increases? We link successive grids so that the smaller one
determines both the adjacencies and the input on the larger one.
The two objectives use the same checks but assign different costs
to missing sites and steps.

\aside{Choosing the digits.}
Put $\lambda=1/8$ and $B=\lambda^{-2}=64$. Throughout this section
and the next two, $B$ is the base of the expansion. To avoid deciding
on which side of a base-$B$ boundary $x$ lies, we allow signed digits.
For $t\ge1$ approximate $x$ with error at most
$B^{-t}/8$, multiply by $B^t$ and round to the nearest integer
$m_t$, breaking ties downwards. With $m_0=0$ put
\begin{equation}\label{eq:digits}
 d_t=m_t-Bm_{t-1},\qquad |d_t|\le 2B,\qquad
                  x=\sum_{t\ge1}d_tB^{-t}.
\end{equation}
Indeed $|m_t-B^tx|\le1$, so the errors at two successive
depths contribute at most $1+B$ to $|d_t|$. The sum through
depth $t$ telescopes to $m_tB^{-t}$. Thus the supplied program
determines the digits even at a base-$B$ boundary.

\aside{When the computation fits.}
Each grid provides $2^t$ tape cells and $2^t$ rows of computation.
We first find the depth from which these bounds suffice.
Use a fixed one-tape interpreter with the program and its finite data
written on an advice track. A polynomial number of bit operations
can be simulated in polynomial time by scanning the whole finite work
area at each step. Include the time to return the head to the left
endpoint and leave the digit in an absorbing state. The given bound
therefore supplies an effective $t_0\ge3$ such that for every
$t\ge t_0$ the finite advice, including an end marker, fits on a tape of length $2^t$ and
$d_t$ can be computed on unary input $t$ within $2^t-2$ steps.
To find a cutoff one can bound the cost by $A(t+1)^b$ and search
beyond the point where its ratio to $2^t$ decreases. Compute the
finitely many earlier answers directly.

\subsection{The sites and their addresses}
At depth $t$ use the $4^t$ sites
\[
             (i,j)\in(\Z/2^t\Z)^2 .
\]
The four children append two high bits to the coordinates, so the
child with bits $(a,b)$ is $(i+a2^t,j+b2^t)$. Starting at depth two,
join sites to their cyclic successors in each coordinate. We refer to
these two directions as horizontal, distinguishing them from steps
to children. The distinguished corner is $(0,0)$ and the path of
corners takes child $00$ at every step.

The coordinates describe the intended grid. To check it using
a fixed alphabet, we keep only part of each address.
A site carries its depth modulo three, its level category $0,1,2$ or later,
the incoming bits when present, the residues of both addresses
modulo four, and first and last flags in both coordinates.
The first two levels record the actual addresses. These fields are
initialized at the root and updated on parent steps. For instance,
a coordinate of a child is last precisely when its parent coordinate
is last and the new bit is one. The phase, incoming bits and residues
determine the direction and kind of a step between the endpoint states.
Every site has at most one child of each kind, at most one parent
and at most one predecessor and successor in each horizontal
direction. There is no parent at level zero or horizontal step before
level two.

\aside{Checking a horizontal step.}
At depth two the paths from the root determine which pairs of
sites must be neighbors. Suppose that two parents are joined by
a forward step. Which of their children must be joined at the next
depth? The new bits agree in the unchanged coordinate. In the
other coordinate they agree unless the step wraps around, in which
case they are opposite. The last flag of the first parent detects
exactly this carry. For example, at depth two the successor
of coordinate $3$ is $0$. At depth three this step lifts to the
steps from $3$ to $4$ and from $7$ to $0$, in each case with a
change of the high bit. We require this adjacency whenever the
two children in question and the relevant data are present.

Call a rooted part \emph{complete through depth $T$} if it contains
all child steps down to depth $T$ and every horizontal pair required
through that depth by the depth-two paths or the carry rule has an
answer. In the scalar construction both a step $H$ and a negative
label $N$ count as answers. On a required pair we forbid $N$ and
charge a missing answer to the score. In the row construction
every cell has a label and we forbid all incorrect answers on
required pairs. These checks require no children beyond depth $T$.

\subsection{The calculation at one level}
Regard $(i,j)$ as tape cell $i$ at time $j$. We use the steps
between levels to write the unary input on row zero. The cyclic
step from the last row to row zero then lets us check the output
at the very site where the head starts.

\aside{Input.}
At every depth the initial row carries the bit $U_t(i)=\ind_{i<t}$.
Prescribe it through depth two. For $t\ge3$ use
\[
 U_t(i)=
 \begin{cases}
 1 & i=0,\\
 U_{t-1}(i-1)& 0<i<2^{t-1},\\
 0 & i\ge2^{t-1}.
 \end{cases}
\]
The middle case reads the parent's predecessor. The upper half
is zero since $2^{t-1}>t$. Thus $1100$ becomes $11100000$ at
depth three.

\aside{Output.}
Only the corner stores a proposed digit. On each path from the root of
length $t\le t_0$, prescribe inactivity for $t<t_0$ and activity
at $t_0$. At inactive corners prescribe the early digits, including
$d_0=0$. Children of active sites are active. All unused fields
have fixed dummy values.

At an active level prescribe the advice through its end symbol
by successive paths from the corner along the initial row.
Require a blank after the end symbol and after each blank,
stopping at the right boundary. Initialize the head and work
tracks. Each subsequent cell is determined by the cell above it
and its two neighbors, with the interpreter's boundary conventions.
No transition crosses the time boundary. Use the step from
$(0,2^t-1)$ to $(0,0)$ only to compare the final output with
the corner digit.

\begin{lemma}\label{lem:grid}
On a complete rooted part through depth $T$ these checks force the
true site states and digits through $T$. The intended finite
truncations satisfy all the checks. The state alphabet and the
number of neighbors of any one formal site in a check are bounded
independently of the program and of $t_0$.
\end{lemma}
\begin{proof}
Trace the incoming child steps back to the root. Their number
gives the depth and their bits recover the address. At depth two
the root paths force both successor relations, and the carry rule
propagates them to each successive depth. Induction on depth now
gives the prescribed $U_t$. At each active depth, induction on time
determines the computation from this input and the advice. The head
has returned by the last row, so the comparison across the time
boundary forces the corner digit. At earlier depths the root paths
already prescribe it. Conversely, the true grids satisfy these rules
at every truncation since no check uses a step beyond the last level.

List the incorrect assignments on each pattern. Only the paths
and their prescriptions depend on the program, and paths have
bounded degree. Even a check at a single site, such as the first
advice symbol at the corner, has a witness. In the scalar
construction we attach it to the mark at the root or to the
incoming child step elsewhere. In the row construction we use
the $E$ pair representing the site. Thus isolated unmarked
points in the scalar construction can absorb unused mass.
\end{proof}

The remaining task is to give each verified digit its weight
in~\eqref{eq:digits}. In \cref{sec:scalar} this weight comes from
a quadratic term in the score. In \cref{sec:degree} it comes from
two successive uses of the same geometric decay.

%% file: sections/scalar.tex
\section{The scalar objective}\label{sec:scalar}
How can the optimum give the digit at depth $t$ the coefficient
$B^{-t}$? For $R>0$ we have
\[
       2aw-w^2/R=a^2R-(w-aR)^2/R .
\]
With $a=h\lambda^t$ and $R=D+d_t$, the maximum is
$h^2 B^{-t}(D+d_t)$. The difficulty is that the coefficient $a$
depends on the depth. We shall take $w$ to be a difference of
weights at consecutive corners. The linear terms then telescope,
leaving just one term at the origin.

\begin{prop}\label{prop:scalar}
For the scalar objective in arity $k\ge3$ the requirements of
Section~\ref{sec:statement} hold with $P_m(x)=A_0+A_1x$ on a
fixed interval $I=[1/4,1/2]$. The constants are effective rationals
with $0<A_0<A_0+A_1<1$. The number $m$ of types may be taken
arbitrarily large. In addition, a fixed sublist of bounded order
forces the following estimate. If the scalar value is at least
$P_m(1/4)-10^{-7}m^{1-k}$, all type proportions are in
$[.99/m,1.01/m]$. The sublist is independent of the program.
Under the same hypothesis the value is at most
$P_m(1/4)+10^{-8}m^{1-k}$.
\end{prop}

We first fix the total weight of each grid state at one. This
gives a quadratic optimization problem on the grid. When we count
records, the type proportions are also free to vary, and a change
in these proportions affects each term of the quadratic differently.
We shall therefore estimate the terms separately before optimizing
over the type proportions.

\subsection{A weighted grid}
Take a finite set of points, each assigned a state from
Section~\ref{sec:grid}. Within each state the weights sum to one.
The weight of a point $v$ is $w_v$. Unused mass
may be divided among arbitrarily many isolated points.
Section~\ref{sec:canonfast} implements the rules and the objective
by positive prohibitions.

Allow at most one marked origin $o$, of level zero. Steps are
optional and obey the port restrictions of Section~\ref{sec:grid}.
A child is a corner exactly when it is the $00$ child of a corner.
We call these steps \emph{corner steps}. Each
noninitial corner also records its preceding digit, checked on
the incoming corner step. Set
\[
 D=2048B,\qquad 0<h\le(8D)^{-1},\qquad R_v=D+d_v
\]
on corners, with digit zero at level zero. We choose $h$ in
\cref{sec:canonfast}. Its small size will let us control the
type proportions even when we ignore the computation. Write $R_v^-$ for
$D$ plus the stored preceding digit, and $R_\pm=D\pm2B$.

For horizontal steps allow a second label $N$ indicating a nonedge.
A pair of states is eligible if both levels are at least two, the
phases coincide and the residues differ by one modulo four in one
coordinate and agree in the other. This determines the orientation.
Each eligible pair of points may display a step $H$, a label $N$,
or neither. Forbid $N$ between required successors, as specified
by the two paths at level two or the carry rule later. Test the
computations on exhibited steps. Put
\[
 L=\sum_{\text{eligible pairs displaying neither label}} w_v w_u ,
\]
counting each pair once. Thus a required pair admits only $H$ or
no label. In the latter case its weight contributes to $L$, which
lets us charge for an omission using only positive prohibitions.

\subsection{The score and its deficit}
Except on corner steps we compare the child's weight with a fixed
fraction of its parent's weight. On corner steps we reverse this
comparison so that the linear terms will telescope to the origin.
Put $w_{v^+}=0$ if the corner successor of $v$ is absent, and
$w_o=0$ when there is no mark. Use the score
\begin{align}
 S&=2hw_o-\sum_{v\ {\rm corner}}
       \frac{(w_v-\lambda w_{v^+})^2}{R_v}
       -\sum_{\substack{v\ {\rm noninitial\ corner}\\
                         {\rm without\ parent}}}
           \frac{\lambda^2w_v^2}{R_v^-}
       -E_{\rm tree}-2L, \label{eq:score}\\
 E_{\rm tree}&=\sum_{\text{other child ports }v\to u}
                 (w_u-\lambda w_v)^2
         +\sum_{\substack{u\ {\rm noncorner}\\{\rm without\ parent}}}w_u^2 .
 \nonumber
\end{align}
The first sum in $E_{\rm tree}$ uses all child ports except
the $00$ ports of corners, with missing children represented by
weight zero. After expansion the coefficient of each square $w_v^2$
depends only on the state. For example, the extra negative sum in
\eqref{eq:score} provides the same diagonal term as an incoming
corner step. The mixed terms for actual steps are positive.

Complete the tree below the mark by adding all missing descendants
with weight zero. If the mark is absent, add a disjoint tree of
weight zero. The marked path consists of the corners of this tree.
Write $w_t,e_t$ for their weights and digits, using zero digits
at added corners. Put
\[
 V(e)=h^2\sum_{t\ge0}\lambda^{2t}(D+e_t),\qquad E=V(e)-S .
\]
On the path the terms in $E$ combine to give
\begin{equation}\label{eq:corner-square}
 \sum_{t\ge0}\frac{(w_t-\lambda w_{t+1}
                    -h\lambda^t(D+e_t))^2}{D+e_t},
\end{equation}
since the linear terms telescope to $-2hw_o$. All remaining
terms are nonnegative.

\aside{Comparison with the true grid.}
The square identity alone bounds $S$ by $V(e)$. To replace $e$
by the true digits, we compare the cost of the first incomplete
level with the largest possible gain on the entire tail starting
there.

Write $d=(0,d_1,d_2,\ldots)$ for the true digit string. On the
completed tree use the ideal corner weights
\[
 w_j^*=h\lambda^j\sum_{i\ge0}\lambda^{2i}(D+d_{j+i}).
\]
Thus $w_j^*-\lambda w_{j+1}^*=h\lambda^j(D+d_j)$. Each noncorner
site gets $\lambda$ times its parent's ideal weight. Off this tree
put $w_v^*=0$.

Let $t$ be the first level of the marked tree missing a site or
a required horizontal step in the original grid. Take $t=0$ if
the mark is absent.
Such a level exists since the grid is finite. By \cref{lem:grid}
the earlier levels are correct, so $e_j=d_j$ for $j<t$.

For a corner $v$ let $p(v)$ be its corner successor, and for
every other point its parent, reading missing weights as zero.
Each point occurs as $p(v)$ at most four times. Thus the operator
$Pw=(w_{p(v)})_v$ has norm at most two on $\ell_2$. Comparing
$w-\lambda Pw$ with $w^*-\lambda Pw^*$ gives
\begin{equation}\label{eq:corner-error}
 (1-2\lambda)\|w-w^*\|_2
 \le \sqrt{R_+E}+\frac{4Bh\lambda^t}{\sqrt{1-1/B}} .
\end{equation}
Indeed $\|(I-\lambda P)(w-w^*)\|_2$ dominates the left side.
The residuals in~\eqref{eq:corner-square} and~\eqref{eq:score}
have combined norm at most $\sqrt{R_+E}$. It remains to account
for $h\lambda^j(e_j-d_j)$ on the marked path. These terms vanish
for $j<t$ and are bounded by $4Bh\lambda^j$ thereafter. Summing
their squares gives the second term after taking a square root.

\begin{lemma}\label{lem:cleanfast}
Let $d=(0,d_1,d_2,\ldots)$ be the true digit string. Then
\[
 S\le V(d)-E/2,\qquad
 V(d)=h^2\left(\frac{D}{1-1/B}+x\right).
\]
There are finite weighted grids with $S\to V(d)$.
\end{lemma}
\begin{proof}
We claim that at the first incomplete level
\begin{equation}\label{eq:prefix}
                        E>h^2 DB^{-t}/100 .
\end{equation}
Suppose otherwise. By~\eqref{eq:corner-error},
$\|w-w^*\|_2<hD\lambda^t/3$. Each site through level $t$ has
ideal weight at least $hR_-\lambda^t$, hence actual weight at
least $hD\lambda^t/2$. This rules out every site added in the
completion through level $t$. A required horizontal step must
therefore be missing. The depth-two paths or the carry rule
exclude $N$ on that pair, so both labels are absent. The pair
alone contributes at least $h^2D^2B^{-t}/4$ to $L$, contradicting
$L\le E/2$.

Only the tail starting at the first incomplete level can change
the value. Hence $|V(e)-V(d)|\le4Bh^2B^{-t}/(1-1/B)<E/2$, as required.

For the lower bound use $w^*$ on the true grid. Its total mass
is at most $hR_+/((1-1/B)(1-4\lambda))<1/2$. Truncate at level
$T$, split unused weight in each state into many isolated points
and put $N$ on every eligible nonedge. Boundary squares are
$O((4\lambda^2)^T)$ and isolated points have arbitrarily small
sum of squared weights. Formula~\eqref{eq:corner-square} gives the limit.
\end{proof}

\subsection{Stability of the individual terms}
When the type masses vary, the terms in the expansion of the score
acquire different coefficients. We therefore estimate separately
the marked weight by state, the sum of squares within each state,
and the sums of $w_vw_u$ for each step or label and pair of states.
Their ideal values are the limits in the preceding lower construction.

\begin{lemma}\label{lem:momfast}
Each of these quantities differs from its ideal value by
$O(\sqrt E)$, uniformly in the program.
\end{lemma}
\begin{proof}
All quantities are bounded, so take $E$ small enough to ensure $t\ge2$. By~\eqref{eq:prefix} and~\eqref{eq:corner-error},
$\lambda^t+\|w-w^*\|_2=O(\sqrt E)$. Through level $t-1$ all
states and steps agree, so Cauchy--Schwarz bounds the change
in each sum of products by $O(\sqrt E)$.

From level $t-1$ onwards the ideal squared mass is
$O((4\lambda^2)^t)=O(\sqrt E)$ since $4\lambda^2\le\lambda$.
The same holds for the actual squared mass there and off the
tree. These points account for every other step, since a complete
level has all its horizontal ports occupied. Use bounded degree
and $2ab\le a^2+b^2$ for their contributions. Finally, in each
eligible state pair the mass of $N$ equals one minus the step
mass and the unlabeled mass, the latter at most $L\le E/2$.
\end{proof}

\subsection{Encoding the score by positive prohibitions}\label{sec:canonfast}
Start with all records on distinct types. We shall modify a
fixed list of type profiles so that, at unit type masses, the
change in value is a constant plus a positive multiple of $S$.
For the upper bound we must recover a grid from any legally
typed relation, even when some of its records are missing.

\aside{Representing the terms.}
Expanding the negative of the square on a child step gives a
positive mixed term.
To represent a negative diagonal term we count ordered pairs of
distinct points in a state. Their total weight is one minus the
sum of the squared weights in that state.

Take one type for each point state. Each local profile below uses
three entries together with the same $k-3$ distinct filler types.
At unit type masses divide the sum of profile weights by $k!/2$. A
profile on distinct types then has factor two, and a profile with
one repeated type has factor one. Multiply~\eqref{eq:score} by
a fixed integer $K$ clearing denominators, including after halving
the positive coefficients. More precisely first take a common
multiple for the terms independent of $h$ and then take $K$ a
sufficiently large multiple of this integer and $h=1/K$. The
only remaining coefficient is $2Kh=2$. Require
\begin{equation}\label{eq:smallh}
      h\le(8D)^{-1},\qquad
      \frac{k!}{2}K h^2 R_+/(1-1/B)<10^{-9}.
\end{equation}
Use private tag types for each entry of the following list.
\begin{itemize}
\item For a negative diagonal $-a w_v^2$ of state $U$ take $a$
tags of profile $TUU$. They represent an auxiliary symmetric
relation, called the reserve. On distinct points in the same
state a complete reserve contributes $a(1-\sum_{v\in U}w_v^2)$.
\item For a mark of coefficient $2a$ take $a$ private pairs
of types $Y,Z$ of profile $YZU$. For each child step of coefficient
$2a$ between states $U,V$ use $a$ tags of profile $TUV$.
\item For each eligible horizontal state pair use $K$ tags for
$H$ and $K$ for $N$, again of profile $TUV$. Together these
yield a constant minus $2K$ times the unlabeled mass.
\end{itemize}

\aside{Testing the displays.}
A record with an appropriate tag \emph{displays} the corresponding
label. How can a linear pattern exclude both $H$ and $N$ on the
same pair? We use four formal pairs whose endpoints may coincide
under a homomorphism.

Fix an eligible state pair $(U,V)$ in the orientation determined
by the residues. With both left variables in $U$ and both right
variables in $V$, forbid a rectangle with three $H$ entries and
one $N$. Choose the permitted tag types independently at each
entry, subject to the order conventions below. The witnesses
may coincide under a homomorphism, so folding each side to a
single point detects simultaneous labels. Conversely, the two
states fix the horizontal port at each end, so the $H$ pairs
between them form a partial matching in the intended grid.
Three $H$ entries therefore force both sides to fold, leaving
the fourth entry labeled $H$ as well.

To enforce equality of the ends of a displayed configuration,
forbid the premise if their states differ, and forbid the premise
together with a reserve between them if the states agree. Use this
for uniqueness at each port and for uniqueness of the mark.
Each test uses a simple graph of point pairs with fresh formal tag
and filler variables at each occurrence, including each entry of
the rectangle above. In the depth-two test the two paths may
start at separate marked variables. In the carry test the four
edges form a rectangle. Repeated state tests are intersected
before listing the forbidden configurations.

\aside{Orders for triples.}
For $k>3$ take all orders independently on each record. For
$k=3$ we need canonical prohibitions. Represent the points by
spokes from a common apex to separate rim vertices. A binary
display uses the triangle on the two spokes, with the rim pair
as its tag. A mark uses a spoke and one private vertex, allowing
both assignments of the two tag types to the other pairs. Read the
three pairs in order of the omitted vertex. These patterns are
linear, and their degrees are bounded since the tests of unbounded
length are paths. The apex itself is not a variable of the palette.

We restrict the orders of the physical vertices so that we will
only need increasing indices in \cref{sec:facets}. If there are
$a$ point states, list all orders admitting a partition into
at most $2a+6$ consecutive intervals with each triangle meeting
three different intervals. The interval numbers give the coloring
required in \cref{sec:statement}(iv). Single-record bans still
use every order.

\aside{From ordered witnesses to a clean bound.}
Two issues arise in applying the grid estimates to a legally typed
relation. For triples we need a consistent order for the binary
displays. In every arity a test for equality can fail to distinguish
two points when the reserve between them is absent.

Start with all profiles on distinct types, the \emph{rainbow}
baseline. The local correction replaces their contribution on the
special profiles by the allowed mass there. For each point state
normalize its weights to sum to one. For an absent state use a
single isolated point.

We bound the total special mass by summing over profiles the full
mass times the probability of the indicated display under these
normalized laws. The full mass is the product of the $k$ type
masses with multiplicity, times $k!$ for distinct types and
$k!/2$ for a reserve.

For $k>3$ accept a display whenever some tag and order witness
it. For $k=3$ all binary displays in a test must use a common
order. To compare their mass with the record count it suffices
to sample one order whose restriction to each triangle is uniform.

For $k=3$ put the apex and one rim vertex per point into a
uniformly random order. On each side of the apex regroup the
rim vertices by state, independently ordering the states uniformly
at random and preserving the order within each state. Every pair of distinct
points still gives six equiprobable triangle orders. Indeed its
positions relative to the apex are unchanged, and on the same
side either relative order is equally likely.

Read a binary display if some tag witnesses it in the resulting
order. Read a mark in any order. A violation of the binary rules
would realize a listed prohibition. To see this, order its rim
vertices as sampled, breaking ties between formal copies arbitrarily.
Endpoints of a tested pair are distinct by injectivity. The state
blocks and the apex give at most $2a+1$ intervals. Child and
horizontal pairs join different states. Only a reserve pair can
require splitting a block, and each test uses at most one such
pair, to witness a failed equality. Insert the at most two private
mark vertices as singletons wherever needed, using either assignment
of their tag types. Each insertion adds at most two intervals,
giving the bound $2a+6$.

In each order the contributing tags weigh at most their total mass
times the display indicator. Averaging over the six orders and
summing over pairs gives the desired upper expression on average.
Choose an order attaining at least this average. In both arities
the resulting reserve has no loops.

\aside{Completing the reserves.}
Take two points of the same state with no reserve between them.
Keep their total weight fixed and vary the split. The weighted
upper expression is affine in this split because there are no
other same-state interactions and the reserves have no loops.
Put the whole weight at an endpoint maximizing the expression
and delete the other point. Deletion preserves all positive bans.
Repeat until every pair of distinct points in the same state
has a reserve. Now all equality implications are literal and the
matching property is exact. In particular the reserve probability
in a state is one minus the sum of the squared weights. The total
available mass of each state is unchanged.

For the lower bound we can use all available orders, all indicated
tags and all reserves on distinct points. Then the bounds hold
with equality at the level of the clean finite system.

\aside{The local polynomial.}
With the cleaned displays fixed, the resulting correction $H$
is a homogeneous polynomial of degree $k$ in the type masses.
At unit masses the tag counts give
\[
 H(\mathbf1)=H_{\rm fix}+\tfrac{k!}2 KS,\qquad
 H_{\rm fix}=\tfrac{k!}2(a+2Kb')-k!c ,
\]
where $a$ counts reserve tags, $b'$ counts eligible horizontal
state pairs and $c$ counts special rainbow profiles. The first
two counts give the constant parts of the reserve and horizontal
contributions. The last subtracts the baseline.

Let $H_*$ use the ideal moments from \cref{lem:momfast}, so that
$S$ is replaced by $V(d)$. To allow the type masses to vary,
we need to control the gradient of the correction at unit masses.
The two grid lemmas bound its deviation from the ideal gradient
in terms of the loss in value there. Put $A=H_*(\mathbf1)$ and
let $L=\nabla H_*(\mathbf1)$ now denote the ideal gradient. Then
\begin{equation}\label{eq:fastlocal}
       \|\nabla H(\mathbf1)-L\|_2^2\le C(A-H(\mathbf1)).
\end{equation}
Indeed each coefficient differs from its ideal value by
$O(\sqrt E)$, while the loss at $\mathbf1$ is at least $k!KE/4$.
The ideal coefficients are limits of those of the finite truncations.

\subsection{Averaging over translates}
The gradient $L$ in~\eqref{eq:fastlocal} need not have equal
coordinates. We therefore translate the construction so that each
type plays each role once. The sum of the linear terms will then
vanish for every change of masses with total zero.

Use a cyclic type set of order $m$. Put the finitely many local
roles at distinct powers of two and take every translate, using
$m$ greater than twice the largest power. Ordered nonzero differences
are unique by their signs and two-adic valuations. Thus different
translates intersect in at most one type. Each special profile
contains at least two distinct types, so its types identify the
translate to which it belongs.

Give all translates the same finite input. On the designated
profiles use the displayed rules. Take all other rainbow records
and prohibit every nonrainbow profile outside the reserves. In
particular all monochromatic records are prohibited. At uniform
masses the value approached is
\begin{equation}\label{eq:fastmain}
 P_m(x)=\frac{(m)_k}{m^k}
    +m^{1-k}\left[H_{\rm fix}+\frac{k!}2K h^2
                       \left(\frac{D}{1-1/B}+x\right)\right].
\end{equation}
Use the product of the separate conditional point laws within each type, so every special
profile reads just the coordinate of its unique translate. All records in
any local prohibition use the same translate, so a violation would project
to a local one. The finite lower examples are symmetric.

\aside{Summing over translates.}
Moving away from uniform masses decreases the rainbow contribution.
We compare this loss with the possible gain from the sum of the
local corrections.

Let $b$ be the type probabilities, $\mathbf u$ the uniform
vector and $V_0=\|b-\mathbf u\|_2^2$. It suffices to consider values
at least $P_*-10^{-7}m^{1-k}$, where $P_*=P_m(1/4)=1-O(1/m)$.
The monochromatic ban gives $\|b\|_\infty=O(m^{-1/k})$.
By Maclaurin's inequality the rainbow term satisfies
\[
 R(b)=k!e_k(b)\le R(\mathbf u)
 \left(1-\frac{V_0}{1-1/m}\right)^{k/2}\le R(\mathbf u)-V_0/2 .
\]

Write $H_T$ for the cleaned correction on translate $T$ and
$\mathbf1+\xi_T$ for the restriction of $mb$ to its roles. Put $D_0=m\|b\|_\infty\ge1$. Taylor's formula gives
\[
 H_T(\mathbf1+\xi_T)
 \le A+L\cdot\xi_T+O(D_0^{k-2})\|\xi_T\|_2^2 .
\]
To see this, put $z=A-H_T(\mathbf1)$. By~\eqref{eq:fastlocal}
the error in replacing the linear term by $L\cdot\xi_T$ is at most
$\sqrt{Cz}\|\xi_T\|_2\le z+C\|\xi_T\|_2^2/4$. The first summand
cancels the loss $z$ in the constant term. The Hessian on
$[0,D_0]^\ell$ is $O(D_0^{k-2})$, since there are only $\ell$
fixed roles and all coefficients are bounded. This gives the
claimed bound on the remainder.

Now $\sum_T\xi_T=0$ and $\sum_T\|\xi_T\|_2^2=\ell m^2V_0$.
Restoring the factor $m^{-k}$ gives total quadratic error
$O(\|b\|_\infty^{k-2})V_0\le V_0/4$ for large $m$. Thus
\begin{equation}\label{eq:translates}
       \text{value}\le R(\mathbf u)+m^{1-k}A-V_0/4 .
\end{equation}
For the full list this is $P_m(x)-V_0/4$. The constants are
effective from the fixed profiles and geometric series.

\aside{A fixed sublist.}
To separate root types we need only a coarse bound on the type
proportions near the optimum. We can obtain it even after dropping
the checks on the computation that depend on the program.
Keep the profiles, mark and port rules, reserve implications and
horizontal exclusions needed for cleaning and the square identity.
In particular, keep the uniqueness conditions for the mark and
the ports, require that no vertex at level zero has a parent,
and retain the corner-step rules.
On a corner step $v\to u$, the preceding digit stored at $u$
must still equal the digit at $v$, so $R_u^-=R_v$. This local
check does not require the program.
Even with arbitrary digits, $S\le h^2R_+/(1-1/B)$, so
$H(\mathbf1)\le H_{\rm fix}+10^{-9}$ by~\eqref{eq:smallh}.
Hence~\eqref{eq:fastlocal} holds with $L=0$ and
$A=H_{\rm fix}+2\cdot10^{-9}$, since the gradient is bounded and
the loss is at least $10^{-9}$. By~\eqref{eq:translates} the
value is at most $P_*+2\cdot10^{-9}m^{1-k}-V_0/4$.
At the stated threshold this forces $V_0<10^{-4}/m^2$.

\aside{Separation of root types.}
Take $d_0=P_*-10^{-8}m^{1-k}$ and $\sigma=m^{-k}$.
For large $m$ the estimate just proved applies at $d_0-\sigma$.
For two proposed root types $i\ne j$, draw the other $k-1$
types independently. A repeated type or a hit on $\{i,j\}$
blocks at least one proposal, apart from boundedly many reserve
profiles of total probability $O(m^{1-k})$. Each pair of these
collision or hit events has intersection probability $O(m^{-2})$
since $\max b_\ell\le1.01/m$. Thus the loss is at least
\[
 \binom{k-1}{2}\sum_\ell b_\ell^2+(k-1)(b_i+b_j)-O(m^{-2})
 \ge\frac{\binom k2+.98(k-1)}{m}-O(m^{-2}).
\]
This exceeds $1-d_0+4\sigma=\binom k2/m+O(m^{-2})$, as required.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:scalar}]
The numbers of states and local roles, the coefficients, the incidence
bound and $m$ were all chosen independently of the advice. The long
paths increase only the size of the prohibitions. In~\eqref{eq:fastmain}
the coefficients are rational, since $H_{\rm fix}$ counts a fixed
combination of profiles at unit masses. The coefficient of $x$ is
strictly positive. The gap between one and the rainbow baseline is of order
$1/m$ and the correction is $O(m^{1-k})$, so we may also require
$0<P_m(0)<P_m(1)<1$. This proves all the assertions.
\end{proof}

%% file: sections/rows.tex
\section{The minimum row objective}\label{sec:degree}

A lower bound on the minimum row value gives an upper bound on
the mass of completions missing from each row. We shall use one
row at a time to compare the masses at adjacent sites. Two such
comparisons account for the exponent in $B^{-t}$. Going down the
grid, the mass of a site decreases by a factor $\lambda$ at each
step. On the way back to the root, the contribution of its digit
decreases by the same factor. Thus the digit at depth $t$ enters
with weight $\lambda^{2t}=B^{-t}$.

\begin{prop}\label{prop:degree}
Fix $2\le s<k$ and put $p=k-s$. For the minimum $s$-row value the
four requirements in Section~\ref{sec:statement} hold on $I=[1/4,1/2]$
with
\begin{equation}\label{eq:rowtarget}
 P(x)=f_{k,s}(n+\beta(x)),\qquad
 \beta(x)=\frac{u}{4BD}\left(\frac{2B}{B-1}+x\right),
\end{equation}
where $B=64$, $u=10^{-9}$, $D$ is a fixed effective positive
integer and $n$ is sufficiently large.
For $p=1$ take $f_{k,s}(K)=1-1/K$. For $p\ge2$ take a
sufficiently large integer $g$ and set
\begin{equation}\label{eq:padvalue}
  f_{k,s}(K)=\frac{(g)_p}{g^p}\left(1-\frac{p}{gK}\right).
\end{equation}
In each case the whole interval of values can be made arbitrarily
close to one. No allowed record contains $s+1$ entries of a
single type.
The prohibitions are linear, and are also canonical for $p=1$.
\end{prop}

Until Section~\ref{sec:rowpadding} let $k=s+1$. With just one
entry free, we can measure mass in units of the largest loss
allowed in a row. The target then becomes an upper bound on the
total mass. Each choice of disjoint sets of forbidden completions
gives a linear inequality. We use these inequalities first for
type masses and then for degrees at individual points of a table.
The degree comparisons determine the grid and give an estimate
for $\eta=D\beta(x)$ at the root. Since $\eta$ is independent
of $D$, we may choose $D$ after estimating the error.
Write $\beta=\beta(x)$ so that $x,y$ can denote points of the table.

\begin{center}
\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Quantity & Role in the one-free-entry case & See also\\
\midrule
$K,\ \mu_i$ & Total mass and the mass of type $i$ & \eqref{eq:massbudget}\\
$\Delta$ & Sum of the deficits of the blocks & \cref{lem:height}\\
$d_A(v),\ d_A^*(v)$ & Mean mass of all or only marked $A$-neighbors & \eqref{eq:ch-grid-probe}\\
$r_t$ & Mean marked mass at the corner at depth $t$ & \eqref{eq:readcorner}\\
$\eta$ & Target for $\lambda r_0$ & \eqref{eq:ch-grid-local}\\
$e$ & Extra mass outside the blocks & \eqref{eq:massbudget}\\
\bottomrule
\end{tabular*}
\end{center}

\subsection{One free entry}
In a relation on $N$ elements of row value $d$ and type classes
$V_1,\ldots,V_m$ divide all probabilities by $1-d$. Thus the total
mass and type masses are
\[
             K=\frac1{1-d},\qquad \mu_i=K\frac{|V_i|}{N}.
\]
Each row can now miss at most one unit. Our aim is to bound
$K$ above by $n+\beta$ and to approach this bound with finite
palettes. Ban all monochromatic profiles.
If $N\ge km$, the largest type contains a row and therefore has
mass at most one. This bounds all $\mu_i$.

Reserve $M$ named types for the construction, including the
auxiliary types used at the end. We shall need inequalities
$\sum_{i\in I}\mu_i\le1$ on nonempty subsets of the names.
For each inequality introduce $M+1$ disjoint private lists of $s$
fresh marker types. Ban each list completed by a type of $I$ in
every order. We may assume $K\ge m-M$, since otherwise the desired
upper bound in~\eqref{eq:massbudget} already holds. Then
$\sum_i(1-\mu_i)\le M$. Each absent marker contributes one to
this sum, so at least one list has all its types present.
Prescribing that list as a row excludes all the named types in
the proposed inequality, enforcing the bound. Conversely, with markers of
mass one, the complete list loses at most one unit if the inequality
holds, and an affected partial list loses only its missing marker.

Call the names and markers interior types. Add as many exterior
types as needed and index all $m$ types by $\Z/m\Z$. For separation later
we ban profiles of distinct types of sum zero with at least $s$
exterior entries. This removes at most one type from any row and
affects only nonmonochromatic rows containing an exterior entry.
All remaining rules involve only named types.

\aside{Arithmetic with type masses.}
Partition the names used for the comparisons into blocks, each
of total mass at most one. Let $\Delta$ be the sum of the deficits
of these blocks from one. This is exactly the mass we lose by
leaving the blocks unsaturated. We shall use it to pay for the
errors in the comparisons. Identify names with their masses and
represent a variable and its complement by a block $t,\bar t$.

We can impose any fixed feasible rational affine system on
variables in $[0,1]$, exactly when $\Delta=0$ and up to
$O(\Delta)$ in general. Clear denominators, use both directions
for an equality and replace negative terms by complements.
It suffices to impose $\sum_{i=1}^a t_i\le b$ for an integer $b\ge0$,
allowing repetitions. For each occurrence introduce a fresh block
$(u_i,v_{i1},\ldots,v_{ib})$ and require
\begin{equation}\label{copy}
          u_i+t_i\le1,\qquad \sum_i v_{ij}\le1\quad(j\in[b]).
\end{equation}
These inequalities use distinct names within each sum, even
when the original inequality repeats a variable. Summing by rows and
then by columns gives $\sum_i t_i\le\sum_{i,j}v_{ij}+\Delta
\le b+\Delta$. Substituting back the complements costs at most
$\Delta$ per occurrence. Conversely take $u_i=1-t_i$ and
$v_{ij}=t_i/b$ to saturate every block. For $b=0$ all $t_i$
must vanish and the blocks are singletons.

Give each state, filler, tag and guard type its own complementary
pair. A type prescribed to have unit mass forms a singleton block.
Our goal is to encode the answer in part of the mass at the root.
Writing $r_0$ for this marked mass averaged over the slots defined
below, we will prove
\begin{equation}\label{eq:ch-grid-local}
                        \lambda r_0\le\eta+C_0\Delta
\end{equation}
with $C_0$ independent of the program and of $D$.

\subsection{A table of labels}
Use a table with rows in $X$ and columns in $Y$. Each side
consists of $L=1000$ slots of mass $2u$, each with a type per grid
state and a filler type. The slots allow us to assign disjoint
sets of completions to different terms of a degree comparison,
even when the same degree occurs twice.

On $X$ split each corner type into marked and unmarked types.
We will use the total mass of the
corner to record its depth and the marked mass to carry the
answer back to the origin. In each slot prescribe total mass
$u$ for the origins, leaving the split on $X$ free. The mark
plays no role in the grid checks.

A cell has one of eight labels, including a blank. Use $E$ to match
the two copies of a site, $V_a$ for the four child steps and
$H_1,H_2$ for the two forward steps. Only blank cells may meet
a filler. We encode even the blank by a record, so that the
absence of a step can be detected by a positive test.

Take $k-3$ private unit types $J_i$, none for $k=3$. A tag $Q$
is displayed at $(x,y)$ if there is a record
\begin{equation}\label{eq:ch-grid-raw}
       (a,y,x,j_1,\ldots,j_{k-3}),\qquad a\in Q,\quad j_i\in J_i.
\end{equation}
Any simple bipartite pattern of displays is linear and canonical.
Use fresh formal tag and extra variables for every pair. To see
canonicity, order a center first, then the left vertices, the right
vertices and $k-3$ common extra vertices. Each tested pair together
with the center and the extras gives an edge. The facets omitting
the center or an extra vertex are private to that edge. The other
two facets are shared precisely at their corresponding endpoints,
in the order of~\eqref{eq:ch-grid-raw}.

\aside{Excluding two displays on the same cell.}
How can we exclude a second label $A'$ from a cell displaying
$A$? The two records would share both endpoints. To keep the
prohibition linear, take a three-edge path of $A$ displays and
forbid $A'$ between its ends. Folding the path onto one cell
excludes the two labels there. Conversely, if the $A$ cells form
a disjoint union of complete bipartite graphs, the ends of any
such path already form an $A$ cell. This holds for every nonblank
label in the lower examples.

Give each of the eight labels, including the blank, a tag of
mass $2/15$. For small $\Delta$ their total mass exceeds one,
so a row fixing $x,y$ and the extras sees at least one tag.
Exclude each pair of labels by the path rule with $A$ nonblank.
Thus each cell has exactly one label. We may test a negative
answer by listing the other labels, combining all tests on a
cell before doing so.

\subsection{Degrees at a point}
Write $d_A(v)$ for the mass of neighbors of $v$ in a nonblank
label $A$, averaged over the opposite slots. We may also count
only marked neighbors, writing $d_A^*(v)$. The restricted cells
still form a disjoint union of complete bipartite graphs in the
lower palettes.

On a union $T$ of types on one side we can impose, up to
$O(\Delta)$,
\begin{equation}\label{eq:ch-grid-probe}
             \sum_{i\in I_+}d_{A_i}(v)
           \le \sum_{i\in I_-}d_{A_i}(v)
                     \qquad(v\in T),
\end{equation}
allowing either kind of degree and repeated terms. Use at most
$L$ terms and impose equalities in both directions.
Give each term its own opposite slot $U_i$. The idea is to
charge the neighborhood for a positive term and its complement
for a negative term. Thus $a\le b$ becomes
$a+(2u-b)+(1-2u)\le1$.

For the general comparison, a private tag $Q$ selects the rows
on which to impose the inequality. A guard type of mass
$1-2u|I_-|$ supplies the constant term.
Ban the profile consisting of $Q$, the guard, a type in $T$
and the extras. On $T\times U_i$, switching sides if needed,
a cell counts for term $i$ if it has label $A_i$ and, for a
starred degree, the opposite endpoint is marked.
\begin{itemize}
\item For a positive term exclude $Q$ on cells that count, using
three-edge paths of $A_i$ with the required endpoint mark, if any.
\item For a negative term exclude $Q$ on cells that do not count.
At the ends of every three-edge path of $Q$ in this rectangle
forbid any wrong label or missing required mark.
\end{itemize}
If $a_i(v)$ is the indicated mass in $U_i$, the row fixing
$v,Q$ and the extras loses at least
\[
    1-2u|I_-|+\sum_{i\in I_+}a_i(v)
            +\sum_{i\in I_-}(2u-a_i(v))+O(\Delta).
\]
Since the loss is at most one, the constant terms cancel and
give the desired comparison with $a_i(v)$ in place of the mean
degrees. To obtain the means, repeat the construction for every
cyclic shift of the slots, with fresh tags and guards. Each term
visits each slot once. Averaging now gives~\eqref{eq:ch-grid-probe}.
Split mass $1/32$ equally among all comparison tags. For small
$\Delta$ each tag and each extra type is present.

\aside{Checking the converse.}
The comparison constrains one kind of row, but we need a lower
bound for every way of prescribing the entries.
In the lower palettes we copy the same weighted sites into every
slot on each side, including the split into marked and unmarked
mass on $X$. Thus for each fixed $v$ the mass counted by a term
in any opposite slot equals its slot average, even for a starred
degree. The same comparison bound therefore holds for each cyclic
shift separately. Allow all orders of every record consistent with
the profile bans, the chosen label and the restrictions on $Q$.
On a negative rectangle the $Q$ cells are exactly the indicated
cells, so the path rule holds there as well.

Suppose the affine constraints hold and the degree comparisons
have error at most $\varepsilon$. The row through $Q,v$ above
then loses at most $1+\varepsilon$. Suppress the common extras.
An endpoint pair loses at most $14/15+1/32<1$ in tags.
A label tag with an endpoint, or $Q$ with an opposite endpoint
or its guard, loses at most $4Lu<1/100$. The guard with $v$
loses only $Q$. A row missing one extra loses only its type.
All affected profiles use distinct named types, so the marker,
monochromatic and exterior bans cause no further loss on these
rows, even allowing repeated colors in prescriptions.

\subsection{Forcing the grid}
A site may have several representatives on either side of the
table, even in different slots. We first describe when two points
can serve as representatives of the same site. We then show how
a lower bound on the mass of a site forces all four children.

Call two points on one side equivalent if they have the same state
(ignoring the slot and mark) and their rows or columns agree at
every opposite point. We compare only the eight cell labels,
ignoring displays of comparison tags. For each of $E,V_a,H_1,H_2$
require any two neighbors of a point in that label to be
equivalent. A violation is witnessed by distinct states
or by one further point testing a disagreement. Each of these labels
therefore defines a partial matching of classes, complete on each
matched pair.

For every cell $(x,y)$ labeled $V_a$, require $y$ to be a nonorigin
with incoming bits $a$. This is a single-record restriction
on~\eqref{eq:ch-grid-raw} and applies even if $y$ has no $E$
neighbor. The incoming bits determine the only possible parent
label, and the partial matching gives at most one parent class.

Require identical states on an $E$ pair and $E$ between every
pair of opposite origins. An $E$-matched pair of classes is a
site. Represent a site by two variables joined by $E$ and read
a step from the first site's $X$ variable to the second site's
$Y$ variable. In this way every check in \cref{sec:grid} becomes
a simple bipartite pattern of~\eqref{eq:ch-grid-raw}, still of
bounded degree. For a required horizontal step forbid every
wrong answer, including the blank.

Starting from a parent on $X$, we must first find its child on
$Y$ and then find a copy of that child on $X$. For the first step
impose the first equation below for every nonfiller $x\in X$ and
each $a$. For the second impose the other equation for every
$y\in Y$ of nonorigin site state with incoming bits $a$. It is
essential that this equation apply even when $y$ has no $E$
neighbor, since it will give us the existence of that neighbor.
\begin{equation}\label{eq:childratio}
        d_E(x)=8d_{V_a}(x),\qquad d_{V_a}(y)=8d_E(y).
\end{equation}

\begin{lemma}\label{lem:height}
There is an effective $A$ independent of the program such that if
$u\lambda^T\ge A\Delta$, the root generates the entire grid through
depth $T$. At depth $t\le T$ each class of each site has mass
$u\lambda^t+O(\Delta)$ averaged over the slots on its side,
uniformly in $t$.
\end{lemma}
\begin{proof}
The origins have mass $u+O(\Delta)$ per slot and form a single site.
Let $F_0\Delta$ bound the errors in~\eqref{eq:childratio} after
division by eight.
Choose $F$ covering the origin errors with $F/8+F_0\le F$,
then $A>2F$ large enough to ensure all small-deficit assumptions.

Suppose both mean masses have errors at most $F\Delta$ at depth
$t<T$. For a parent representative $x\in X$, the first equation
puts $d_{V_a}(x)$ within $(F/8+F_0)\Delta$ of $u\lambda^{t+1}$.
Since $u\lambda^{t+1}-F\Delta>0$, this gives a child class on $Y$.
Each member $y$ of this class has incoming bits $a$ by the
single-record restriction, so the second equation already applies
to $y$. Its $V_a$ neighbors are exactly the parent $X$ class.
Thus $d_E(y)$ satisfies the same estimate and is positive,
giving the child its $E$ partner on $X$.
Incoming labels and unique parents prevent identifications of
different addresses. The table answers every required horizontal
pair, so Lemma~\ref{lem:grid} supplies the states.
\end{proof}

\subsection{Reading the corners}
As in \cref{sec:scalar}, the mass of a corner supplies the first
factor $\lambda^t$ in the weight of its digit. To obtain the second,
we pass the marked mass back one level at a time.
At a noninitial corner $y\in Y$ of the rooted grid we can read
the marked masses of two consecutive corners in the same column.
Its $V_{00}$ neighbors form the parent class on $X$, and its $E$
neighbors form the current class on $X$. To pass the contribution
of the digit $d_y$ to the parent, impose the following identity at
every noninitial corner on $Y$.
\begin{equation}\label{eq:readcorner}
       4B d_{V_{00}}^*(y)=(2B+d_y)d_E(y)+32d_E^*(y).
\end{equation}
Both directions use at most $8B+32<L$ slots.

In this identity the left side reads the marked mass of the
parent. On the right, the unstarred degree weights the current
digit by the full mass of the corner. The starred degree carries
the contribution from deeper corners.

For small $\Delta>0$ let $T$ be maximal in \cref{lem:height}.
Write $r_t$ for the mean marked mass at the depth-$t$ corner.
Since $32/(4B)=\lambda$, we have
\[
  r_{t-1}=\frac{2B+d_t}{4B}u\lambda^t+\lambda r_t+O(\Delta)
                              \qquad(1\le t\le T).
\]
To see how the exponent doubles, put $c_t=(2B+d_t)/(4B)$.
The first two substitutions give
$\lambda r_0=u(c_1\lambda^2+c_2\lambda^4)+\lambda^3r_2+O(\Delta)$.
In general, multiply the recurrence by $\lambda^t$ and sum from
$t=1$ to $T$. The marked masses at the intermediate corners
cancel, and the errors sum geometrically. By maximality of $T$
we have $\lambda^T=O(\Delta)$, so both the boundary term
$\lambda^{T+1}r_T$ and the omitted tail are $O(\Delta)$. Hence
\[
 \lambda r_0=\frac{u}{4B}\sum_{t\ge1}(2B+d_t)\lambda^{2t}
                        +O(\Delta)=\eta+O(\Delta).
\]
At zero deficit take arbitrarily large $T$. For larger deficits
use $r_0\le2u+O(\Delta)$. This proves~\eqref{eq:ch-grid-local}
with an effective $C_0$ independent of the program and $D$.

\aside{Finite lower palettes.}
Use the grid through depth $N$, with mass $u\lambda^t$ per site
per slot on both sides. This takes at most
$u\sum_{t\ge0}(4\lambda)^t=2u$ per slot. Fill unused mass with
fillers. Set $r_N=0$ and solve the recurrence exactly backwards.
Since $0\le 2B+d_t\le4B$,
\[
            r_t\le \frac{u\lambda^{t+1}}{1-\lambda^2}<u\lambda^t .
\]
Mark mass $r_t$ of the depth-$t$ corner in every $X$ slot.
Use the actual matches and steps, ignoring
marks, and leave all other cells blank. Each nonblank label has
three-step closure. Representatives of a given site have identical
rows across slots, and distinct sites have distinct $E$
neighborhoods. Hence all tests hold even under identifications.

The blocks can be saturated and the only errors occur in the
forward child equations at depth $N$, of order $O(\lambda^N)$.
Thus each row loses at most $1+O(\lambda^N)$ units and
$\lambda r_0\to\eta$.

\aside{Converting the bound to a total mass.}
Each saturated block contributes one unit, regardless of how
much of the root we mark. To make the total depend on the digits,
we use the marked mass to bound an extra term outside the blocks.
Any excess of this term over its target must be offset by the
deficits of the blocks.

Take an integer $D>C_0+1$ and add a name of mass $e$ outside
the blocks. We want $De\le\lambda r_0$. Let $I$ contain the
marked origin types in all $X$ slots, so $\sum_{i\in I}\mu_i=Lr_0$.
Use~\eqref{copy} for the single inequality
\[
                 8DLe+\sum_{i\in I}\bar\mu_i\le |I|.
\]
Include the new blocks in $\Delta$. Even though $e$ occurs
$8DL$ times, each new block contributes its deficit only once.
The complements of the marked types also occur just once.
Thus $8DLe\le Lr_0+\Delta$, giving
$De\le\eta+(C_0+1)\Delta$ by~\eqref{eq:ch-grid-local}.
Hence $e\le\beta+\Delta$. If $B_{\rm tot}$ counts all blocks,
\begin{equation}\label{eq:massbudget}
 K\le m-M+B_{\rm tot}-\Delta+e\le n+\beta,\qquad
                    n=m-M+B_{\rm tot}.
\end{equation}
In the lower palette of depth $N$ write $r_0^{(N)}$ for the
marked mass at the root and take $e_N=\lambda r_0^{(N)}/D$.
Saturate all blocks and give each unnamed type mass one.
The assigned total mass is then $W_N=n+e_N$. Let $\rho_N$ be
the minimum row value after normalization. By the boundary
estimate each row loses at most $1+C\lambda^N$ units for a
constant $C$ independent of $N$. Prescribing the same color of
an exterior type $s$ times excludes that entire type by the
monochromatic ban, so this row loses at least one unit. Thus
\[
  1-\frac{1+C\lambda^N}{W_N}\le \rho_N\le 1-\frac{1}{W_N}.
\]
Since $e_N\to\eta/D=\beta$, we obtain $\rho_N\to 1-1/(n+\beta)$.
Both $M$ and the marker list are fixed before choosing $m$.
All prohibitions so far are linear and canonical with uniformly
bounded degree.

\subsection{Several free entries}\label{sec:rowpadding}
Return to $k=s+p$ with $p\ge2$. We shall divide the types into
groups. If the prescribed entries all lie in one group, we require
the $p$ free entries to lie in distinct groups. At most one of
them can then meet the prescribed group, and we can apply the
preceding construction to that entry. We shall see that a row
meeting several groups has strictly more completions than we need.

Choose $g>p+1$ sufficiently large in terms of $k$, then $n$
large in terms of $g$. Use $g$ groups, each with the preceding
$m=n+O(1)$ types, now called subtypes. A type is a pair consisting
of a group and a subtype. Use just two rules.
\begin{enumerate}
\item If any group occurs at least $s$ times, the only permitted
group multiplicities are $(s,1^p)$ and $(s+1,1^{p-1})$.
\item On the second profile, collect the $s+1$ entries in the
repeated group in all their orders. The relation formed by these
tuples, the \emph{shadow} of this group, must obey the one-free-entry
prohibitions.
\end{enumerate}
For the second rule expand each required shadow record into a
record with $p-1$ additional witnesses in distinct other groups.
Take all choices of orders and witness types, using fresh formal
variables for each record. This preserves linearity and a uniform
degree bound. The monochromatic ban in the shadow ensures that
no type occurs more than $s$ times in a record.

\aside{Counting distinct groups.}
Write $w_i$ for the group probabilities. In $p$ independent
draws let $T$ be the probability of distinct groups and $T_i$
the probability of distinct groups including $i$. If a row in
group $i$ misses a fraction $v$ in its shadow, its value is at most
\begin{equation}\label{eq:groups}
                             T-vT_i .
\end{equation}
Indeed both profiles require distinct free groups, and the
shadow is consulted exactly when $i$ occurs.

A largest group $i$ has $T_i\ge pT/g$. To see this, $\sum_jT_j=pT$,
and swapping $i$ with $j$ compares the outcomes containing just
one of them. Also $T=p!e_p(w)\le T_*=(g)_p/g^p$ by Maclaurin.
With $K=n+\beta(x)$, a largest group has growing order, so some
shadow row misses at least $1/K-o(1)$. The upper bound is therefore
$T_*(1-p/(gK))+o(1)$ as claimed.

For the lower bound use equal groups with the symmetric inner
palettes. A row in one group attains the indicated bound up to
$o(1)$ in the minimum. On any mixed row call a draw a collision
if its group has occurred earlier, including the prescribed groups.
With at most one collision the maximum multiplicity is at most
$s$. If it reaches $s$, the initial profile was $(s-1,1)$ and
all other groups are distinct. Thus a mixed row loses only
$O_k(g^{-2})$ by the union bound over two collisions. A row
in one group loses at least $\binom p2/g+O_k(g^{-2})$ at
the target, by~\eqref{eq:padvalue}. This gives slack on all
mixed rows, including prescriptions with repeated colors.

\subsection{Separating two possible root types}\label{sec:rowsep}
Take $d_0=f_{k,s}(n)$ and $\sigma=n^{-3}$. Consider a legal
relation of order $N\ge n^3$ and value at least $d_0-\sigma$.
We use only the single-record bans. For two proposed root types
in the same group, the sum-zero rule will exclude two different
completion subtypes. We first show that we can choose both to
have substantial mass. For roots in different groups, the
restriction on group multiplicities alone will suffice.

Treat $p=1$ as a single group, so $g=T=T_1=T_*=1$.
In all cases $d_0=T_*(1-p/(gn))$. We need only that almost all subtypes in each group have
nearly equal masses. Indeed $d_0-\sigma\le T\le T_*$ by considering
a row in a largest group. Thus $T_*-T=O_g(1/n)$. For $p\ge2$,
Maclaurin's inequality gives
\[
 \frac{T}{T_*}\le
 \left(1-\frac{\sum_i(w_i-1/g)^2}{1-1/g}\right)^{p/2}.
\]
Consequently $w_i=1/g+O_g(n^{-1/2})$ and
$T_i=pT_*/g+O_g(n^{-1/2})$, also true for $p=1$.

In each group $i$ prescribe $s$ points of a largest subtype.
By the monochromatic ban and~\eqref{eq:groups} its conditional
proportion is at most
\[
        (T_*-d_0+\sigma)/T_i\le (1+O_g(n^{-1/2}))/n .
\]
Call an exterior subtype good if its conditional proportion is
at least $.9/n$. Since $m=n+O(1)$, summing the deficits from
the cap leaves only $O_g(\sqrt n)$ subtypes per group that are
not good. Each good subtype has $\Omega_g(n^2)$ representatives,
so we can avoid two specified points.

For proposed subtypes $i\ne j$ of the same group $\ell$, choose
$s-1$ residues $u_b$ so that
\[
              u_1,\ldots,u_{s-1},\quad -i-\sum_b u_b,\quad -j-\sum_b u_b
\]
are good, distinct and avoid $i,j$ modulo $m$. Independent uniform
choices work with probability $1-O_g(n^{-1/2})$. Each residue is uniform,
and a collision of a completion with a chosen residue requires
$2z=c$, which has at most two solutions. Prescribe the $u_b$.
The sum-zero rule excludes both completion residues, so the common
completion probability is at most
\[
        T-\frac{1.8}n T_\ell<d_0-4\sigma
\]
by the estimate on $T_\ell$.

\aside{Roots in different groups.}
Let the proposed groups be $i,j$. In this case $p\ge2$. Prescribe
$s-1$ further entries of $i$. The first rule for root $i$ bounds
the completion probability by $T$. Among the group
sequences counted in $T$, put one free entry in $i$,
one in $j$ and the rest in distinct other groups. These sequences
have probability bounded below in terms of $g,k$. With root $j$
the two multiplicities become $s$ and $2$, which is forbidden.
As $T\le T_*=d_0+O_g(1/n)$ this constant extra loss suffices.
All estimates are effective by the displayed polynomials and the
fixed number of interior types.

\begin{proof}[Conclusion of the proof of \cref{prop:degree}]
The one-free-entry value follows from~\eqref{eq:massbudget}
and its lower construction. The grouping gives~\eqref{eq:padvalue}
for $p\ge2$. Taking first $g$ and then $n$ large, or just $n$
for $p=1$, gives the assertion about the interval. The canonical
construction for $p=1$ uses an ordered center, two sides and $k-3$
extras, hence has a strong $k$-coloring increasing on every edge.
All type and degree bounds precede the input program. The preceding
separation proves the last needed condition.
\end{proof}

%% file: sections/physical.tex
\section{Putting colors on vertices}\label{sec:physical}

For \cref{lem:vertex} we construct a component for each proper
support size $s$. At size $s$ its density must attain the
prescribed value. At any other size $j$ its density must lie
below the whole interval reserved for $j$. We first realize a
relation by a linear hypergraph in such a way that one projection
gives the upper bounds for every $j$. We then choose the intervals
to separate the components.

\subsection{A linear realization}
The product supplies a relation $Y$ with no legal typing. We
need a linear $k$-graph whose ordered edges map to $Y$ and which
itself admits no legal typing. The map will give the upper bounds.
The failure of typing will give the lower bound at size $s$.

Suppose $Y$ has no legal typing for a finite list of linear
prohibitions. For every homomorphism of a prohibition into $Y$
list the images of its variables as a tuple, prescribing their
types. Every coloring realizes one prescription. Apply
\cref{lem:thin} to lift the tuples so that this remains true and
distinct lifts meet in at most one point. On each lifted tuple
put an edge for every record of its prohibition, retaining the
order of the record. Within a tuple linearity follows from that
of the prohibition, and between tuples it follows from the
intersection bound. Projection sends each ordered edge to a record
of $Y$. Any typing realizes a lifted prescription and hence violates
the corresponding prohibition.

For a list $\D$ of $k$-ary relations write $\pi_j(\D)$ for the
minimum $j$-row threshold, taking the scalar threshold for $j=1$.
Thus $j$ indexes the support at which we test the graph, while
$s$ indexes the support for which we build it. The two indices
agree when we need a matching lower bound.

\begin{lemma}\label{lem:allrows}
Let $H$ be a linear $k$-graph with a choice of edge orders
giving a relation mapping to $Y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On every joint collection of class $V_{k,j}$ at this
arity, the density of $H$ is at most $\pi_j(Y)$. Its density
on any covering system is zero.
\item If the relation of $H$ has no legal typing and symmetric
legal palettes approach $y$ in the $s$-row objective, the
density on every terminal collection of class $V_{k,s}$ is
at least $y$. For $s=1$ use the scalar objective and palettes
with equal averaged root degrees on their supports.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) apply \cref{cor:truncate} with $h=1$. A covering system
has density zero either by degeneracy or because its level is at
least two. Otherwise choose a test of largest support. At level one
the corollary gives symmetric relations on vertex labels. By symmetry
they avoid the relation of $H$ for every choice of edge orders,
including choices which need not arise from a single vertex order.
In particular they avoid the relation $X$ given by the orders
mapping to $Y$. We may prescribe any $j$ entries in a row, using
just the average when $j=1$. By \cref{gf:sample} the joint density
is therefore at most $\pi_j(X)\le\pi_j(Y)$.

For (ii) sample palette colors from the singleton variables.
The row bound holds also for smaller supports by averaging.
By symmetry a copy would give a legal typing in the chosen
edge orders.
\end{proof}

\subsection{Comparing the support sizes}\label{sec:other}
We begin with $s=1$. How can we keep the two-entry row value
bounded away from one while the scalar value approaches one?
Prescribe two entries of the same type. By the rules of
\cref{sec:scalar} all remaining types then belong to a set of
at most $L_k$ types determined by the repeated type, where
$L_k$ is independent of the cyclic order $m$. Indeed only
the reserve profiles can repeat a type, and a fixed type belongs
to boundedly many translates. We take $L_k\ge1$.
There is therefore a constant $a_k<1$ independent of $m$ bounding
the two-entry row value of any sufficiently large relation obeying
just these single-record restrictions and the monochromatic bans.
If the largest type has probability $w$, prescribing two of its
members gives the upper bound
\[
                 \min\{1-w^{k-2}, (L_k w)^{k-2}\}.
\]
The monochromatic ban gives the first bound and the restriction
to $L_k$ types gives the second. For $N\ge km$ the two prescribed
members exist. Using the first bound when $w\ge1/(2L_k)$ and the
second otherwise, we may take $a_k=1-(2L_k)^{-(k-2)}$.

\aside{A fixed list for the other row sizes.}
Use the one-free-entry construction for $s=k-1$, the grouping
in \cref{sec:rowpadding} for $2\le s<k-1$, and the scalar
construction for $s=1$. For each $s$ we need a list $\mathcal Z_s$
that is independent of the program once the local types are fixed.
Every member will violate the single-record rules in every typing.

Start with the complete relation on $m(k-1)+1$ points, where $m$
now counts all old types. For $2\le s<k-1$ add the expansion of
a complete $(s+1)$-graph on $sm+1$ vertices, using $k-s-1$ fresh
points on each edge and any fixed record orders. Some edge has
$s+1$ equal types, and the $(s+1)$-row threshold is zero by
greedy extension. For $s=1$ add all relations of a sufficiently
large fixed order failing the single-record restrictions above.
Sampling as in \cref{gf:sample} bounds the two-entry threshold
by any fixed rational $a'_k$ strictly between $a_k$ and one.

\aside{Bounds before the shift.}
We compare components in the coordinate in which the shift
adds the same integer to each value at a given support size.
Write $b_j(\D)=(1-\pi_j(\D))^{-1/(k-j)}$. For $j\ne s$ fix
rational bounds
\[
               b_j(\mathcal Z_s)\le B_{s,j}.
\]
For $j>s$ the preceding estimates and averaging allow
$B_{s,j}=1/(1-a'_k)$ independently of all size choices.
For $j<s$ take the number of records of the complete member,
by the random injection bound in \cref{weak:obstruction}.

\begin{proof}[Proof of \cref{lem:vertex}]
Adjoin $\mathcal Z_s$ to the list $\D_s$ of \cref{lem:cert}.
The legal lower palettes preserve the intended value, while
$b_j(\D_s)\le B_{s,j}$ for $j\ne s$.

Choose the parameters in decreasing order of support size,
starting at $k-1$. At step $j$ we must place the entire interval
of $b_j(\D_j)$ above every $B_{s,j}$ with $s\ne j$. For $s>j$
the complete member of $\mathcal Z_s$ is already fixed. For $s<j$
the bound is uniform in all choices still to be made. Thus every
bound is known at step $j$, and we can exceed them all by taking
$n$, $g$, or the scalar cyclic order sufficiently large.

Apply \cref{g:positive} to all the lists with a common $q$.
By taking $q$ large we can make every shifted value exceed $a$.
At any fixed row size the common change $b\mapsto
q+b$ preserves all strict comparisons. Across the prescribed
intervals the loss is $(1+o(1))q^{-(k-s)}$, uniformly in the
programs as $q$ grows, giving the order in~\eqref{eq:order}.

For each $s$ the resulting product has no legal extended typing
by \cref{sec:calibration}. Convert it into a linear $k$-graph by
the construction at the start of this section. Apply \cref{lem:allrows} with the extended
palettes in~\eqref{eq:join} for the intended lower bound and the
product thresholds for all upper bounds. The complete member
of each list also bounds its scalar threshold away from one,
uniformly in the program. After the fixed shift this still gives
an upper bound below one, hence a strong coloring bound
by~\eqref{eq:strong}. Choose the intervals and compute the
programs by~\eqref{eq:calibration}.
\end{proof}

%% file: sections/facets.tex
\section{Putting colors on facets}\label{sec:facets}

To prove \cref{lem:facet} we must keep the number of vertex
colors independent of the program. A direct application of the
Ramsey lemma to the product in \cref{g:positive} gives no such
bound. We therefore fix a set of vertex parts and use only edges
meeting each part at most once.

This restriction introduces a difficulty. A vertex color specifies
a part, whereas a facet type is one of the old or numbered types
in the rules on records. The Ramsey conclusion now allows the type
of a facet to depend on the parts of its vertices as well as on
its product label. How can we recover a single type for each
retained point of one factor? We first obtain agreement across
the parts on a sample of bounded size. Two applications of the
sampling argument from \cref{sec:twosamples} then give agreement
throughout the retained factor, contradicting a forbidden copy
there.

\subsection{The products and their two bounds}

For $C_k$ use the one-free-entry construction in
\cref{prop:degree}, with $p=1$. For $A$ use the scalar construction
in \cref{prop:scalar} with $k=3$, $p=2$. In either case let $m$
be the number of old types and extend by $q$ numbered types as
in \cref{sec:calibration}. Write
\[
 b=(1-\alpha)^{-1/p},\qquad y=1-(q+b)^{-p},
\]
where $\alpha$ is the value of the old construction. Fix a rational
$b_0>1$ strictly below the minimum of $b$ on the parameter interval.

For $C_k$ only, give all $q+m$ types distinct residues modulo
$q+m$. Ban also any profile of distinct types of sum zero having
at least $k-1$ numbered types. We will use this rule in
\cref{sec:agree} to distinguish two proposed types by the
completions they exclude. This leaves the lower bound
unchanged. Indeed each numbered type has mass $u=1/(q+b)$
and the old part has mass $bu$. Each old type has mass
at most $u+o(1)$, by prescribing $k-1$ copies of one of its
colors in the old palette and using the monochromatic ban.
The extra rule removes at most one type in any row. When it
acts, the prescribed entries have distinct types including at
least one numbered type, so there is no other loss in that row.

The main factors give the upper bound for the prescribed objective.
On triples we also need an upper bound for the other objective.
For instance, the cherry density of the component for $A$ must lie
below the entire interval for $C_3$. For this purpose we add
auxiliary factors, using \cref{lem:plant} for both families.

Take $\D$ from \cref{lem:cert} and $\B_q$ from
\cref{weak:obstruction} applied to $\D$. On triples put $s=3-p$
and $s'=3-s$ with exponent $p'=3-s'$. For example, $C_3$ has
$s=2$ and uses the scalar bound at $s'=1$.
Apply \cref{weak:obstruction} also to the fixed list $\mathcal Z_s$
of \cref{sec:other}, obtaining $\mathcal Z_{s,q}$. Its $s'$-threshold
is at most $1-(q+B_{s,s'})^{-p'}$. No member admits even a typing
obeying just the extended single-record rules. Indeed, merging
the old types into $*$ would give a legal coloring for $\mathcal Z_s$.

In each family take all factors on $[n]$ satisfying the minimum
in the table and containing $a_*$ disjoint copies from the
indicated list. At row size one use minimum averaged degree.
The minimum in a main factor will let us find adequate samples
after deleting exceptional points. In either family the disjoint
copies ensure that a forbidden copy survives the deletion.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Factors & Row size & Minimum required & List\\
\midrule
Main & $k-p$ & $1-(q+b_0)^{-p}$ & $\B_q$\\
Auxiliary (triples) & $s'$ & $1-(q+1/2)^{-p'}$ & $\mathcal Z_{s,q}$\\
\bottomrule
\end{tabular}
\end{center}
We specify $a_*$ below. Form their product $Y$, repeating factors
to ensure at least two. Since $\pi(\B_q)=y$ in the main objective,
\cref{lem:plant} bounds its value for $Y$ by $y$, and the other
value on triples by $1-(q+B_{s,s'})^{-p'}$. As in \cref{sec:other},
choose $b_0$ for each triple construction above the bound
$B_{s',s}$ from the other one. This gives the required strict
comparisons.

\subsection{What a coloring of the parts would imply}

Color vertices from $[L]$, requiring their colors to increase
along each edge in its prescribed order. For each increasing
$(k-1)$-tuple $I$ of colors consider a map
\[
           f_I\colon V(Y)\longrightarrow
                     [q]\sqcup\{\text{old types}\}.
\]
Thus $I$ records the parts meeting the facet. On triples, for
example, we have one map for each pair of parts, and the maps
may assign different types to the same label.

To test the array, take a canonical prohibition and color its
ordered $k$-graph $J$ as above. Give each covered facet a label
in $Y$ so that the labels on every edge form a record. The test
fails if on every facet the prescribed type equals $f_I(z)$,
where $I$ is the index of the facet and $z$ its label. Call the
array admissible if it passes every such test, including the
single-record tests.

If no array is admissible, the version of \cref{lem:ramsey}
with prescribed parts gives a strongly $L$-colorable ordered
$k$-graph $G$ with $A(G)\to Y$ and no legal typing of $A(G)$.
Indeed, take the canonical prohibitions as specifications.
It remains to exclude admissible arrays with $L$ fixed
independently of the program.

Suppose an admissible array exists. We first restrict attention
to one factor. At each point of that factor we keep a list of
possible types for each index. Our task will be to find a common
choice across indices.
Apply \cref{g:cylinder,lem:read} to the $q+m$ types, reserving
the $m$ old types and using no exceptional color $*$. The
monochromatic bans give~\eqref{eq:noindex}. In the chosen
coordinate $j$, with $\lambda=1/q$, call a type $a$
\emph{available} at $(I,x)$ if
\[
  p_I(a\mid x)\ \ge\
     \begin{cases}
       C\lambda &\text{for a numbered type},\\
       1/(2m)   &\text{for an old type}.
     \end{cases}
\]
Unless $x$ is exceptional in \cref{lem:read}, the list is nonempty
by~\eqref{eq:light}. We use two consequences of admissibility.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A record in factor $j$ cannot exhibit a forbidden profile
of available types at the indices of an increasing edge.
Use \cref{gt:tensor}(i) in the other factors, taking $C\lambda<1/(2m)$.
\item No old prohibition can occur in factor $j$ with an increasing
vertex coloring whose facet indices give available types at the
prescribed labels. Indeed \cref{lem:bags} lifts the entire pattern
through the remaining factors with allowed measure $1/(2m)$.
Use one variable per formal facet, even when some labels agree
in factor $j$. The degree bound is fixed before $q$ and the
one-entry failure probabilities are at most $k\lambda+O_k(1/n)$.
\end{enumerate}
Now fix a sufficiently large set of vertex colors. At each point
where some type is available at every index on these colors,
choose one such type. These choices give a legal extended typing
of the selected points. Indeed, condition (iv) in the list of
requirements in \cref{sec:statement} supplies an increasing
coloring for each prohibition, so (i) and (ii) exclude it.

\subsection{Removing the exceptional points}

We need all the lists at a point to be nonempty. We may delete
a point as soon as it is exceptional at one retained index,
provided fewer than $a_*$ points are deleted.

Retain $R$ vertex colors for the Ramsey selections below.
By \cref{lem:read} the number of points exceptional at some
retained index is less than
\[
           a_*\coloneqq 1+\binom R{k-1}(k-2)\binom q2 .
\]
Delete them from factor $j$. Every list is now nonempty, one
planted copy survives and the minimum drops by at most $O_k(a_*/n)$.

If the factor is auxiliary, the surviving copy belongs to
$\mathcal Z_{s,q}$ and has bounded order independent of the
program. Color each pair of vertex colors by the vector of
available lists on this copy. Ramsey's theorem gives a triple
on whose three pairs the vector is constant. Choose one type
per point from the common lists. By (i) this obeys all the
single-record rules, a contradiction.

\subsection{From one sample to the whole factor}\label{sec:tworounds}

It remains to consider a main factor. The surviving member of
$\B_q$ may grow with the program, so applying Ramsey's theorem
to all its lists could require an unbounded number of vertex
parts. Instead we apply Ramsey's theorem on a single sample of
fixed size. The next claim explains how agreement on this sample
determines the lists at other points.

Use adequacy and goodness as in \cref{sec:twosamples} at threshold
$1-u^p$, where $u=1/(q+b_-)$ and $b_-<b_0$. For $C_k$ take
$b_-=1$. For $A$, writing $P_*=P_m(1/4)=1-3/m+O(m^{-2})$
as in~\eqref{eq:fastmain}, choose
\[
  1-1/b_-^2>d_0=P_*-10^{-8}/m^2,\qquad
  b_-<b_0<(1-P_*)^{-1/2},\qquad b_-^2>m/3.1 .
\]
Since $b_-<b_0$, deletion leaves a fixed positive gap above $1-u^p$.

\begin{claim}\label{cl:propagate}
Fix $2h+1$ ordered vertex colors and an adequate set $S$,
with $h$ and $|S|$ sufficiently large. Suppose that each point
of $S$ has a type available at every index on these colors.
Restrict to the colors in positions $2,4,\ldots,2h$. For each
point good for $S$, the lists at all remaining indices are then
the same singleton.
\end{claim}

We defer the proof of the claim and show how to apply it twice.
The important point is that the colors retained at each application
depend only on their positions in the order.

Take $S$ and the sets $T_x$ of size $M$ from \cref{sec:twosamples}.
For $C_k$ take $M\ge(q+1)^3$. For $A$ take $b_-uM$ above the
order threshold for the scalar rules. Let $h$ be at least the
color bound in condition (iv) of \cref{sec:statement} and large enough for
the claim. Use Ramsey's theorem to make the vector of lists
on $S$ constant over indices on $4h+3$ colors.

\aside{First selection.}
Keep every second color. Every point of every $T_x$ is good for
$S$, so the claim gives agreement there on the remaining $2h+1$
colors. The same selection works for all the intermediate samples
because they all use the same initial set.

\aside{Second selection.}
Keep every second color again. Since $x$ is good for
$T_x$, the claim now gives agreement at every $x$ on the same
$h$ colors. By (i) and (ii) the resulting typing is legal,
contradicting the surviving copy from $\B_q$.

\subsection{Separating the proposed types}\label{sec:agree}

\begin{proof}[Proof of \cref{cl:propagate}]
Choose at each point of $S$ a type common to all its lists.
Let $x$ be good for $S$, and suppose two distinct types occur
on its lists at indices drawn from the even positions.

Fix the position of $x$ in a record. For either proposed index
we can insert one more vertex color so that the facet omitting
that color has the proposed index and occupies the chosen position.
Indeed, there is a spare odd position in every gap and at each
end. The types chosen on $S$ are available for both resulting
sets of indices. Hence by (i) every completion of $x$ from $S$
must obey the single-record rules for \emph{both} proposals.

\aside{The case $C_k$.}
Apply the one-group argument of \cref{sec:rowsep} with
$n=q+1$, treating the numbered types as exterior types. It uses
only the monochromatic and sum-zero bans. Prescribing $k-1$
points of one type bounds its proportion by $u$, and smaller
classes obey this bound since $|S|$ is large. As $(q+m)u=1+(m-1)u$,
all but $O_m(1)$ numbered types have proportion at least $.9u$.
With $x$ first, choose the other $k-2$ entries away from $x$
as in \cref{sec:rowsep}. The two sum-zero completions exclude
distinct numbered types of total proportion at least $1.8u$,
contradicting goodness.

\aside{The case $A$.}
Write $w_\ell$ for the numbered proportions and $w$ for the old
proportion. A point of type $\ell$ loses at least $w_\ell^2$,
so $w_\ell\le u$ and $w\ge b_-u$. The old points are legally
typed by (ii) and have internal average at least
$1-(u/w)^2\ge1-1/b_-^2>d_0$. Thus \cref{prop:scalar} gives
old proportions between $.99/m$ and $1.01/m$ within this set.
Comparing its upper bound with $1-(u/w)^2$ gives
\[
 \sum_{\ell=1}^q(1-w_\ell/u)=w/u-b_-
 \le (1-P_*-10^{-8}/m^2)^{-1/2}-b_-=O(m^{-1/2}).
\]
Here we used $1-P_*\sim 3/m$ and $1-1/b_-^2>d_0$.
Hence $w_\ell>.99u$ for every $\ell$.

If both proposals are old, goodness gives common completion
probability at least $1-(u/w)^2>d_0$ within the old part. This
contradicts the separation proved in \cref{sec:scalar}.

A numbered proposal loses at least $(.99u)^2$. Two different
numbered proposals give disjoint losses, already exceeding $u^2$.
It remains to compare a numbered proposal with an old one. Pairs
of equal old types have conditional probability at least $1/m$,
and only boundedly many reserve profiles through the root can
be exceptions. Thus the old proposal loses at least
$w^2(1/m-O(m^{-2}))>u^2/4$, using $w\ge b_-u$ and $b_-^2>m/3.1$.
This loss is disjoint from the numbered loss, again giving more
than $u^2$. In every case we contradict goodness. Since every
list is nonempty, all the lists in question are the same singleton.
\end{proof}

\subsection{Choice of constants and completion}

\begin{proof}[Proof of \cref{lem:facet}]
We record the order of choices to check that the bound on the
number of vertex colors is independent of the program.
As in \cref{sec:other}, first choose the row parameter.
For $C_3$ require $b_0>B_{1,2}$. This fixes $B_{2,1}$, so we
can choose the scalar type count for $A$ large enough for
$b_0>B_{2,1}$ and the inequalities in \cref{sec:tworounds}.

Choose $\delta,\kappa$ small, then $q$ large for the product
lemmas and the comparisons above. A common $q$ puts both triple
intervals above $a$ in the required order, since the losses
have orders $q^{-1}$ and $q^{-2}$. Use~\eqref{eq:calibration}
for the intervals and programs. The sample size and the orders
in $\mathcal Z_{s,q}$ determine $R$ and $a_*$ independently
of the programs. To obtain $L$, start with the number of colors
to be retained and work backwards through the Ramsey selections.
Only now choose $n$, which may depend on $\D$ and $\B_q$.

\aside{Upper bounds.}
With all admissible arrays excluded, the Ramsey construction
above gives the strongly $L$-colorable graph $G$. Its ordered
facet relation maps to $Y$, so \cref{g:representation} gives
the main and auxiliary upper bounds, using the empty row for
$\sg$ and two fixed entries for $\ch$ on triples. For $C_k$
use $k-1$ fixed entries. In class $A$, every terminal collection
includes a test dominating $\sg$.

\aside{Lower bounds.}
Start with the symmetric palettes of \cref{sec:calibration}.
For $C_k$ first delete all records whose types are distinct,
sum to zero modulo $q+m$ and include at least $k-1$ numbered
types. As shown at the start of this section, the total loss
in each affected row prescribing $k-1$ colors is at most
$1/(q+b)+o(1)$, so the row value is at least $y-o(1)$.
For $A$ use the maximizing weightings without this deletion.

Color the facets independently from the resulting palette.
In each case symmetry ensures that a copy in any order would
give a legal typing of $A(G)$. Each test system in
a terminal collection of class $A$ prescribes at most one pair
color. With no pair prescribed the acceptance probability is
the scalar value. Fixing any one pair color in the support gives
its root degree, which equals the same value by symmetry and
optimality. Thus \cref{lem:palette} gives the joint lower bounds,
completing the proof of \cref{th:program}.
\end{proof}

%% file: sections/consequences.tex
\section{More on simultaneous transfer}\label{scope}

\subsection{Comparing densities}

For a graph or family $G$ put
$b_{\cS}(G)=(1-\pi_{\cS}(G))^{-1/p(\cS)}$. If $\cS$ and $\cT$
have the same level, \cref{eq:shift} translates both coordinates
by the same integer. In particular,
\[
 b_{\cS}(H)-b_{\cT}(H)=b_{\cS}(\F)-b_{\cT}(\F).
\]
If the exponents also agree, the transfer preserves any strict
inequality between the two densities. Fix $\varepsilon>0$. By
taking the shifts sufficiently large, we see that equality on
all finite families follows from equality on connected graphs
whose nondegenerate densities are \emph{all} above $1-\varepsilon$.

\subsection{Algebraic properties}

By \cref{eq:shift}, $\pi_{\cS}(H)$ is algebraic if and only if
$\alpha=\pi_{\cS}(\F)$ is algebraic. Thus a transcendental
density for a family gives one for a single connected graph
with the same uniformity and test system. When $p=1$, as for
codegree density, the map is fractional linear over $\Q$ and
preserves the field generated by the density.

For arbitrary $p$ suppose $\alpha$ is algebraic and write
$b=b_{\cS}(\F)$. We can choose the shifts simultaneously for
all systems and families of the given order bound so that
\[
             \Q(\pi_{\cS}(H))=\Q(b)\supseteq\Q(\alpha).
\]
Indeed, a shift can give the same image to distinct conjugates
$b_1,b_2$ of $b$ only if it is a root of the nonzero polynomial
$(X+b_1)^p-(X+b_2)^p$. There are only finitely many shifts to
exclude, a special case of Xiao and Yang~\cite[Lemma~2.3]{XYfields}.
Since $b^p=1/(1-\alpha)$, the degree increases by a factor between
one and $p$.

\subsection{Palettes for hypergraphs with small edge intersections}

Fix $2\le t<r$ and put $k=\binom rt$. A palette consists of a
finite nonempty set $C$ of colors and a set $P\subseteq C^k$ of
allowed patterns, with coordinates indexed by the $t$-sets of
$[r]$. Its density is $|P|/|C|^k$. The palette colors $F$ if we
can order the vertices of $F$ and color its $t$-sets so that
each edge, read in increasing order, has a pattern in $P$. A
color may occur more than once on an edge.

\begin{corollary}\label{cor:palette}
If any two distinct edges of each $F\in\F$ intersect in at most $t$ vertices, then $\pi_{\binom{[r]}{t-1}}(\F)$ is the supremum of the densities of palettes coloring no member of $\F$.
\end{corollary}

\begin{proof}
For the lower bound color the $t$-sets independently and
uniformly. The test sees none of these colors, so the assertion
follows from \cref{lem:palette}. For the upper bound take $h=t$
in \cref{cor:truncate}. Only the primary positions remain and
the row is empty. By \cref{gf:sample} we may forbid homomorphisms
from $\D_{t,t}(\F)$. Taking the elements as colors and the records
as allowed patterns gives the required palettes.
\end{proof}

For $t=2$ this gives the description suggested by
Lamaison~\cite[Section~8]{LamaisonBeyond}. For $t=r-1$ the
intersection condition is automatic, giving the theorem of
Lin, Sun, Wang and Zhou~\cite[Theorem~1.4]{LSWZ} for finite families.

\subsection{Fixing the transformation in advance}

\begin{proposition}\label{finitelevel}
Fix $t\in[r-1]$ and a positive integer $q$. For every $\F$ there is a finite family $\mathcal G$ of $r$-graphs such that for every nondegenerate $\cS$ of level at least $t$,
\begin{align*}
 \pi_{\cS}(\mathcal G)=
 \begin{cases}
 J_{q,p(\cS)}\bigl(\pi_{\cS}(\F)\bigr)&\text{if }t(\cS)=t,\\
 \pi_{\cS}(\F)&\text{if }t(\cS)>t.
 \end{cases}
\end{align*}
\end{proposition}

\begin{proof}
Apply \cref{weak:obstruction} to $\D_t(\F)$. For each $Y\in\B_q$
take the graph $B_Y$ of \cref{lem:ramsey}, omitting the extra
tags of \cref{cap}. Put $\mathcal G=\{B_Y:Y\in\B_q\}$. At level
$t$ the proof of \cref{cap} applies unchanged. Indeed,
$A_t(B_Y,<_{Y})$ maps to $Y$ for each $Y$, and the legal examples
avoid every ordering of every $B_Y$.

Coloring all $t$-sets by $*$ shows that each $B_Y$ contains a
member of $\F$. Hence $\pi_{\cS}(\mathcal G)\ge\pi_{\cS}(\F)$.
For the opposite inequality at level $j>t$, fix a member $F$ of
$\F$ and an order $<$ on its vertices. Choose $Y\in\B_q$ built
from copies of $A_t(F,<)$ alone. Delete the sorts below $j$.
Since each added record used fresh auxiliary elements, what
remains consists of disjoint copies of $A_j(F,<)$ and isolated
records.

Project $A_j(B_Y,<_{Y})$ to this remaining relation. Folding
the copies onto $A_j(F,<)$ and sending every isolated record to
one fixed record gives a homomorphism to $A_j(F,<)$. Applying
\cref{g:representation,gf:sample} to all orders of all members
of $\F$ proves the reverse inequality.
\end{proof}

When $t=1$ this determines all the densities of $\mathcal G$.
It is natural to ask whether the order bound in \cref{main} can
be removed while allowing the input density to vary with the test.

\begin{question}\label{question:fixed}
For each $r\ge3$, are there strictly increasing functions $f_{\cS}\colon[0,1]\to[0,1]$, one for each nondegenerate system $\cS$, such that for every finite nonempty family $\F$ of $r$-graphs with an edge in each member there is a single $r$-graph $H$ satisfying
\begin{align*}
 \pi_{\cS}(H)=f_{\cS}\bigl(\pi_{\cS}(\F)\bigr)
 \qquad\text{for all nondegenerate }\cS?
\end{align*}
Can all the functions be chosen equal?
\end{question}

Any functions as in \cref{question:fixed} must satisfy
$f_{\cS}(1-)\ge f_{\cT}(1-)$ whenever $\cS\subseteq\cT$.
Indeed, \cref{main} gives a sequence of graphs on which all
nondegenerate densities tend to one from below. Apply the
proposed transfer to the corresponding singleton families and
pass to the limit in $\pi_{\cS}(H)\ge\pi_{\cT}(H)$.

Even for ordinary density the map $x\mapsto x^m$ fails for large
$m$. By~\eqref{eq:strong} with $L=r$, every $r$-graph has density
zero or at least $r!/r^r$. The same bounds give
$0<\pi(K_{r+1}^{(r)})<1$, so its $m$th power eventually falls
in the gap. The maps in \cref{eq:map} avoid this obstruction.

%% file: sections/strip.tex
\section{A compactness lemma for ordered rules}\label{g:stripsection}

We use the same compactness argument at two points in the proof.
Applied to a sequence of finite hosts, it gives a single rule on
the nonempty faces of an edge. Every test sees the faces of size
less than $t$, so we may fix their variables. The resulting rule
may depend on the edge. A second application gives a common rule
on the remaining faces.

\subsection{Keeping prescribed independent variables}

We first prove a representation lemma in which we are given
part of the randomness in advance. Let $L$ be an ordered sum of
finitely many distinguished copies of $(\Q,<)$, which we call
intervals. The \emph{type} of a finite set $E\subseteq L$ records
how many points of $E$ lie in each successive interval. We allow
$E=\varnothing$. All state spaces are standard Borel, so we may
sample regular conditional distributions using independent
uniform variables.

\begin{lemma}\label{g:augment}
Suppose the law of $(X_E,M_E)_{E\subseteq L,\ |E|<\infty}$ is invariant under all order automorphisms preserving the intervals. The state spaces may depend on the type of $E$. If the $M_E$ are mutually independent, then, given these same variables, we can realize the joint law by
\begin{align*}
 X_E=f_{\type(E)}\bigl((M_D,V_D)_{D\subseteq E}\bigr),
\end{align*}
where the $V_D$ are independent uniform variables on $[0,1]$, independent of all the $M_D$. The arguments of the functions are indexed by positions in the increasing enumeration of $E$.
\end{lemma}

\begin{proof}
Suppose first that $L=\Q$. On an increasing sequence the law of
the array restricted to any finite subsequence depends only on
its length. Kallenberg's representation theorem for contractable
arrays~\cite[Theorem~7.15]{Kall} therefore represents $(X_E,M_E)$
as a function of independent uniforms $(Z_D)_{D\subseteq E}$.
The function depends only on $|E|$. We apply the theorem to all
sizes at once by taking the countable disjoint union of the state
spaces. These functions also give the required law on $\Q$, since
every finite ordered set embeds in the sequence.

We claim that for $a=|E|>0$ the mark $M_E$ is independent
of all proper-subset variables jointly. Partition $[0,1]$ into
finitely many cells. Fix a bounded centered function $h(M_E)$
and a Boolean function $g$ of the cells of $(Z_D)_{D\subsetneq E}$.
On $n$ ordered points assign deterministic cells $c_D$ to all
sets of size less than $a$. By independence of the marks,
Hoeffding's inequality gives, for fixed $\epsilon>0$,
\[
 \Pr\left(\left|\sum_{E\in\binom{[n]}a}
    h(M_E)g((c_D)_{D\subsetneq E})\right|
     >\epsilon\binom na\right)\le 2e^{-\Omega(n^a)}.
\]
There are $\exp(O(n^{a-1}))$ choices of the cells $c_D$. By
a union bound the estimate on the sum holds with probability
tending to one simultaneously for all choices, in particular for
the cells containing the $Z_D$. Divide by $\binom na$ and take
expectations. By order invariance all summands have the same
expectation, whose absolute value is thus at most $\epsilon$ by
boundedness. Let $\epsilon$ tend to zero and refine the dyadic
partitions to obtain the claim.

We can now use the prescribed marks. Sample $Z_\varnothing$
conditionally on $M_\varnothing$. Proceeding in increasing order
of $|E|$, use $V_E$ to sample $Z_E$ given $M_E$ and the $Z_D$
for $D\subsetneq E$. To see that this gives the correct law,
condition in the original representation on all variables of
smaller size. The pairs $(M_E,Z_E)$ of the next size are then
independent, and the kernel for each pair depends only on the
variables on proper subsets of $E$. By the claim its first
marginal is the unconditional law of $M_E$. This proves the
assertion by induction.

For several intervals, identify each interval in order with the
same set $\Q$ of ranks. For a finite set $D$ of ranks form the
vector of all pairs indexed by sets projecting onto $D$ exactly.
A rank may occur in several intervals. A common order automorphism
of the ranks acts in every interval, so the case just proved
applies to these vectors.

Choose disjoint open intervals $J_i$ of ranks in increasing order
and retain in interval $i$ only the points with ranks in $J_i$.
Each retained interval has order type $\Q$, and the law on every
finite configuration is unchanged. Each subset of the ranks of
a retained tuple now identifies a unique retained subset $F$.

In the vector indexed by these ranks use the given mark $M_F$.
Use $V_F$ to sample all remaining independent marks in the vector
and the fresh uniform for this rank set. Distinct $F$ use disjoint
randomness. Since the ranks occur in the order of the retained
points, the rule depends only on the type.
\end{proof}

\subsection{A common edge rule}

Fix $1\le t<r$. Write $\mathcal H(B)=\{A\subseteq B:|A|\ge t\}$.
Give the faces in $\N$ of sizes $t,\ldots,r$ independent uniforms
$z_A$. Write $z[B]=(z_A)_{A\in\mathcal H(B)}$. A test $T$ is a
family of proper faces in $\mathcal H([r])$, downward closed
within that family of sizes. Read its positions in each $r$-set
$e$ in increasing order.

\begin{lemma}[Common rule]\label{g:strip}
For each $n$ and $e$ let $Y_{e,n}$ be a Boolean function of $z[e]$.
Suppose every fixed ordered embedding of a forbidden graph has
probability tending to zero of having all its edges accepted.
Suppose also that for each $e$ and each test $T$ on a fixed list,
\begin{equation}\label{eq:compacttest}
 \E\left[(Y_{e,n}-d)\prod_{A\in T}u_A(z[A])\right]\ge-o(1)
\end{equation}
uniformly over measurable Boolean functions $u_A$. Then there is
one Boolean rule $W$ on $z[e]$ avoiding all the forbidden ordered
graphs and satisfying $\E[W\mid z_A,\ A\in T]\ge d$ almost surely
for each listed test.
\end{lemma}

\begin{proof}
We enlarge the array before taking a limit. The extra coordinates
on proper faces will allow us to prove conditional independence
in the limit and hence to sample the array one face size at a time.

\emph{Additional functions.}
Each function has a finite ordered index set $B$ and a
\emph{support} $J\subseteq B$ of size at most $r$. For each $n$
and increasing realization of $B$ in $\N$ it is a Boolean function
of $z[J]$. The indices in $B\setminus J$ can affect the choice
of the function but supply no randomness. Start with the edge
indicator, with $B=J=[r]$.

In each round place any finite list of current functions on a
common $B$ by increasing embeddings. For $t\le|J|\le r$ take a
Boolean combination $f$ of functions with support $J$. Let $g$
be any rational-valued function of finitely many indicators
whose supports are proper subsets of $J$, possibly different ones.
For each $\ell\ge1$ choose witnesses within $1/\ell$ of
\begin{align}
 \sup_{(u_i)}
 \left|\E\left[(f-g)\prod_{i\in J}
 u_i\bigl((z_A)_{A\in\mathcal H(J\setminus\{i\})}\bigr)\right]\right|. \label{eq:witness}
\end{align}
Add these Boolean functions to the list, with index set $B$
and respective supports $J\setminus\{i\}$. Make the choices
separately for each $n$ and realization. After countably many
rounds every finite expression has been treated.

\emph{Passing to a limit.}
First pass to a subsequence in $n$ on which every finite pattern
probability converges for every realization. Next apply the
infinite Ramsey theorem~\cite{Ramsey} on nested infinite subsets
of $\N$. At each step color the realizations of a finite ordered
set by one such limiting probability rounded to a prescribed mesh.
Use arbitrarily fine meshes for each pattern. The resulting limits
depend only on order and are consistent under restriction.

Realize these laws on $\Q$. Let $X_J$ collect the limiting variables
with support $J$, including all choices of external indices. For
$|J|<t$ they are deterministic. Write $Y_e$ for the limiting edge
indicator, a coordinate of $X_e$.

\emph{Conditional independence.}
For every bounded measurable function $f$ of $X_J$, we claim that
\begin{align}
 \E[f\mid X_L\colon J\nsubseteq L]
   =\E[f\mid X_L\colon L\subsetneq J]. \label{eq:cond}
\end{align}
It suffices to consider $|J|\ge t$ and an indicator $f$ depending
on finitely many coordinates of $X_J$. Write $b$ for the right
side and choose a rational-valued function $g$ of finitely many
coordinates of $(X_L)_{L\subsetneq J}$ with $\E[|b-g|]<\eps$.

Let $H$ be a finite product of cylinder indicators, each from
some $X_L$ with $J\nsubseteq L$. Before taking limits, condition
on the $z_A$ with $A\nsubseteq J$. A factor belonging to $X_L$
now depends only on variables on $L\cap J$, so we can assign it
to an $i\in J\setminus L$. Multiplying the factors assigned to
each $i$ gives a product of the form in \cref{eq:witness}.
Thus the supremum there bounds $|\E[(f-g)H]|$ for each
realization.

The witnesses for $f,g,\ell$ use only the common index set of
$f$ and $g$. Taking limits on its union with the indices of $H$
gives
\begin{align*}
 |\E[(f-g)H]|
 \le \left|\E\left[(f-g)\prod_{i\in J}u_i\right]\right|+1/\ell
 \le\eps+1/\ell .
\end{align*}
Indeed, each $u_i$ is now a coordinate of $X_{J\setminus\{i\}}$,
so we may replace $f$ by $b$ in the expectation on the right.
Consequently $|\E[(f-b)H]|\le2\eps+1/\ell$. Let $\eps$ tend to
zero and $\ell$ to infinity. The monotone class theorem now
gives \cref{eq:cond}.

Thus, given the smaller vectors, vectors of one size are
conditionally independent. Apply~\eqref{eq:cond} to each factor
of a finite product in turn. The kernel for $X_J$ uses only
$(X_A)_{A\subsetneq J}$.

\emph{Generating the vectors.}
The remaining issue is locality. The vector $X_J$ includes
coordinates indexed by points outside $J$, whereas an edge must
use only its own faces. Take independent uniforms $\eta_{A,C}$
for disjoint finite $A,C\subseteq\Q$ with $t\le|A|\le r$.
Inductively in $|J|$ we realize the kernels above, given all
uniforms of smaller support size. A coordinate with support $J$
and index set $B$ will use only
\begin{equation}\label{eq:local}
           \eta_{A,C}\quad\text{with } A\subseteq J,\quad A\cup C\subseteq B,
\end{equation}
by a rule invariant under increasing relabeling. This holds
initially for the deterministic vectors.

Fix $J$ and sample $X_J$ from its kernel using the previously
generated vectors on proper subsets. Its joint law with all
$\eta_{A,C}$ for $A\subsetneq J$ is invariant under order
automorphisms fixing $J$, by induction and almost sure uniqueness
of the conditional law. It likewise transports to any other
$J$ of the same size.

The points of $J$ divide $\Q\setminus J$ into $|J|+1$ intervals.
For each finite $E\subseteq\Q\setminus J$, group the coordinates
of $X_J$ with index set exactly $J\cup E$ into a vector. Pair this
vector with the prescribed mark
\begin{align*}
 M_E\coloneqq
 \bigl(\eta_{A,E\cup D}\colon A\subsetneq J,\ |A|\ge t,\ D\subseteq J\setminus A\bigr).
\end{align*}
Each lower uniform occurs just once, with $E=C\setminus J$,
so the $M_E$ are independent. By \cref{g:augment}, coordinates
indexed by $J\cup E$ can use just $M_F,\eta_{J,F}$ with
$F\subseteq E$, as required in~\eqref{eq:local}. This preserves
the joint law with the lower uniforms and hence the conditional
kernel. Use this rule for each $J$ of the same size. Their fresh
uniforms are disjoint, giving the conditional independence required
for the induction.

\emph{The conditional lower bounds.}
Group $(\eta_{A,D\setminus A})_{A\in\mathcal H(D)}$ into a
single uniform $U_D$ for each $t\le|D|\le r$, using increasing
order within $D$. These groups are independent. By~\eqref{eq:local}
each $Y_e$ is the same function $W$ of the $U_D$ on $\mathcal H(e)$.
Forbidden events have probability zero by convergence.

For each listed $T$ we have $\E[Y_e\mid X_A,\ A\in T]\ge d$.
Indeed a cylinder event specifying finitely many coordinates of
these vectors gives exactly a product as in~\eqref{eq:compacttest}
before passing to the limits. Group the indicators by support.
External indices carry no extra randomness. The inequalities
extend from cylinder events to the generated $\sigma$-field.

Expose all uniforms $\eta_{A,C}$ with $A\in T$, and denote their
$\sigma$-field by $\mathcal U_T$. This determines all $X_A$
for $A\in T$ by downward closure. Generate the other vectors
on $\mathcal H(e)$ in increasing size. Their kernels use the
exposed uniforms only through those $X_A$, since exposed uniforms
of the same or larger size are independent of the current fresh
ones and the smaller uniforms. Hence
\[
        \E[Y_e\mid\mathcal U_T]=\E[Y_e\mid X_A,\ A\in T]\ge d .
\]
Every $U_D$ for $D\in T$ is $\mathcal U_T$-measurable by downward
closure. Conditioning on these $U_D$ proves the assertion.
\end{proof}

%% file: sections/palette.tex
\section{Ordered rules and finite relations}\label{g:rep-proof}
Both lower bounds use the following uniform estimate. We allow
the rule to depend on the order $n$ of the host.

\subsection{Uniform sampling}
Fix a test system and an order on the entries of the tested
tuple, and relabel the positions accordingly. For each edge,
first expose the variables on the tested faces. Expose the
remaining variables in increasing order of face size, breaking
ties arbitrarily. The conditional expectation of the edge
indicator runs from the conditional row value to the indicator
itself. We show that, with probability tending to one, the sum
of each increment over any test domain is $o(n^r)$, uniformly
in the domain.

Consider the increment at an untested $j$-face $J$. By downward
closure no tested face contains $J$, and by the exposure order
no earlier untested face does either. Fix the vertices outside
$J$ and denote their set by $B$. Condition on all variables
indexed by sets with fewer than $j$ vertices outside $B$. This
determines all earlier variables for every completion. Each
$j$-set of new vertices gives at most one completion in the
chosen order. Its increment has conditional mean zero and uses
only the fresh variable of this $j$-set. Hence the increments
for distinct $j$-sets are conditionally independent.

With $B$ fixed, each test sees only a proper subset of $J$, so
there are at most $2^{O_r(n^{j-1})}$ restrictions of test domains
to consider. For each one, Hoeffding's inequality~\cite{Hoeffding}
bounds the probability that the absolute error exceeds $\eps n^j$
by $2\exp(-\Omega(\eps^2 n^j))$. We may therefore take a union
bound over these restrictions, the choices of $B$, and the
finitely many orders, systems and increments. Summing the errors
over $B$ proves the estimate.

In particular, it suffices that the initial conditional value
satisfy the lower bound at every sampled tuple. This observation
will also apply when exceptional assignments have positive
probability under the sampling law. For a rule satisfying
\eqref{eq:rule}, almost surely no sampled tuple is exceptional.
This proves the sampling assertion of \cref{lem:palette}. The
lower bound follows since a rule avoiding $\F$ produces an
$\F$-free graph almost surely.

\subsection{The rule obtained from a sequence of hosts}
\begin{proof}[Upper bound in \cref{lem:palette}]
Take $\F$-free $(d,\eta_n,\R)$-dense hosts $G_n$ of growing
orders, with $\eta_n\to0$. Use \cref{g:strip} with $t=1$.
Map the singleton uniforms independently to uniform vertices
of $G_n$ and let $Y_{e,n}$ indicate an edge. Each ordered
forbidden copy requires a collision and thus has probability
$o(1)$.

For each downward-closed system include all permutations of its
family of nonempty tested faces. To verify~\eqref{eq:compacttest},
write each singleton uniform as a uniform vertex and an independent
residual uniform. Fix the residuals and all variables on larger
faces. Each $u_A$ is now a function of the vertices in $A$, so
the product defines an admissible test. By~\eqref{eq:test} the
error is at most $\eta_n$ plus the probability of a vertex
collision. Averaging preserves this uniform bound. The assertion
now follows from \cref{g:strip}.
\end{proof}

\subsection{Passing between rules and finite relations}
\begin{proof}[Proof of \cref{g:representation,cor:truncate}]
For a collection at a common level $t$ take the union of its
rows. At any attainable $d$ take an avoiding ordered rule $W$
of row bound $d$. For $t=1$ use the symmetrization in
\cref{g:repr}. For $t>1$ use \cref{lem:smallfaces}, which follows
directly from \cref{g:strip} and the ordered representation proved
above. In both cases $W$ uses only faces of sizes $t,\ldots,r$.

\aside{Discarding private variables.}
Take $h=r-1$ for \cref{g:representation}, or the given intersection
bound for \cref{cor:truncate}. If $h<t$, different edges of any
ordered $F\in\F$ use disjoint variables. For $d>0$ they all occur
with probability at least $d^{|F|}$, a contradiction. Otherwise set
\[
 P=\ind_{\{w>0\}},\qquad
 w=\E[W\mid z_A,\ t\le |A|\le h].
\]
Averaging the original row bounds gives the bounds for the
truncated rows of $w$, and $P\ge w$. To check avoidance, fix an
ordered $F\in\F$ and condition on all retained variables. Each
discarded variable belongs to at most one edge. Thus the
conditional probability that $W$ accepts every edge is the
product of the corresponding $w$-values. This product is positive
precisely when $P$ accepts every edge, an event of probability
zero.

\aside{Sampling a finite relation.}
Sample $N$ uniform points in each retained sort, independently
over all draws and sorts. Declare an injective tuple of indices
to be a record if $P$ accepts the corresponding points. For any
fixed injection of a member of $\D_{t,h}(\F)$, distinct faces
receive independent points. The probability of a copy is therefore
zero. Taking the union over the finitely many injections proves
avoidance. When $t=1$ the relation also inherits the symmetry of $P$.

For each row expose the points at its prescribed indices.
Almost surely the conditional expected completion probability is
at least $d-K^2/N$, allowing for collisions. Changing one further
point costs at most $K/N$. Thus the bounded differences estimate
of \cref{gf:sample} gives all row bounds $d-o(1)$ simultaneously
with probability tending to one.

\aside{From a relation to an $r$-graph.}
For a host of order $n$ take an extremal $\D_{t,h}(\F)$-free
relation with $N\ge n^{2r+1}$ elements per sort. Independently label
each face of size $t,\ldots,h$ by a uniform element of its sort
and accept edges whose labels form records. With probability
$1-o(1)$ all labels are distinct within sorts. On this event any
copy of an $F$ would give a forbidden relation in its induced order.
Moreover every sampled tuple has distinct prescribed labels, so
its conditional value is at least the minimum row value. The
uniform sampling estimate above now gives the reverse inequality.
The homomorphism assertion follows as explained after \cref{gf:sample}.
\end{proof}

%% file: sections/interpolation.tex
\section{An effective change of variable}\label{sec:interp}
We construct the map in Theorem~\ref{th:interp} by matching
algebraic points alternately in the source and the target. The
arithmetic assertions will follow from the matching. The time
bound requires more care. Two listed points may take arbitrarily
long to distinguish. We arrange that the later we separate them,
the closer their images are.

\subsection{Partitions with one marked pair per interval}
Write $\mathbb A=\Alg$. Enumerate $\mathbb A\cap(-1,2)$ without
repetition by square-free integer polynomials and rational
isolating intervals. Polynomial gcds and interval refinement
decide equality and order. We refer to~\cite{BPR} for the
standard algorithms.

We shall need an effective polynomial bound in $L+m$ for
approximating a point with description length $L$ to $m$ binary
places, using dense coefficient encoding. Bisect an isolating
interval with opposite endpoint signs, stopping if we encounter
a rational root. This takes $O(L+m)$ steps, and each sign test
has polynomial bit cost after clearing denominators. We also
allow a dyadic translate of such a point, with the denominator
written out in binary.

A \emph{cut} must avoid $\mathbb A$ on both sides and all the
$a_i$ on the source side. Any rational open interval contains
a computable cut. Indeed, start with a nontrivial closed rational
subinterval. At step $j$ choose two separated closed rational
subintervals of at most half the current length. Approximate the
$j$th real to be avoided until we can certify a positive distance
from one of the two subintervals, and retain that one. The nested
intervals determine the desired cut. Thus comparison of a listed
point with a source cut always terminates, though we have no
useful bound on the time it takes.

Work on $[-1,2]$ so that every listed point is interior. We maintain
corresponding finite partitions of the two copies of this interval,
with the cuts as interior endpoints. Each pair of corresponding open
intervals $I,J$ carries one permanent pair
\begin{equation}\label{eq:mark}
               u\in I\cap\mathbb A,\qquad v\in J\cap\mathbb A,
                   \qquad v-u\in\Q .
\end{equation}
Initially match $0,1/2,1$ to themselves. On each side put one
cut in $(0,1/2)$ and another in $(1/2,1)$ so that there is just one
mark in each open interval. Match the outer endpoints $-1,2$ to
themselves. At the end we restrict to $[0,1]$.

At stage $j$ introduce the index $j$. For every index $i$ already
introduced, our current approximation to its image is the mark
$v$ in the target interval corresponding to the source interval
containing $a_i$. Perform the following two insertions for the
$j$th algebraic number, skipping either insertion if the number
is already marked on that side.

\aside{Inserting a source point.}
Let $u'$ be the point, and let $(u,v)$ be the marked pair of its
interval. Suppose $u'>u$, the other order being symmetric. Put a
source cut strictly between $u$ and $u'$ and decide which of the
finitely many introduced indices in $I$ are to its right.
We will pair $u'$ to a point $v'>v$ in $J$, arbitrarily close to $v$.
Choose an integer $m$ by the timing rule below. For $\delta=2^{-m}$
we require that $[v-\delta,v+\delta]\subset J$. Compute a dyadic
$q$ within $\delta/8$ of $v-u'+3\delta/4$ and put $v'=u'+q$.
Consequently
\begin{equation}\label{eq:motion}
           \tfrac12 2^{-m}<v'-v<2^{-m}.
\end{equation}
In one update the indicated indices receive the new approximation
$v'$. All other approximations are unchanged. Put a target cut
strictly between $v$ and $v'$. The original pair is retained on
the left and the new pair on the right. For a leftward move use
$-3\delta/4$ in place of $3\delta/4$.

\aside{Inserting a target point.}
Suppose the new target point $v'\in J$ lies to the right of $v$.
Place a target cut between them. In $I$ place a source cut to
the right of both $u$ and all the introduced points in $I$.
There are only finitely many such points, and none is a cut or
an outer endpoint. By density of the dyadics we can choose
$u'=v'+q$ to the right of the cut in $I$, with $q$ dyadic.
The case $v'<v$ is symmetric. In either case all current
approximations remain unchanged.

\subsection{The limiting map}
Every algebraic point on either side is eventually marked.
The matching therefore defines an order isomorphism between
dense sets and extends uniquely to an increasing homeomorphism
$h$. Since all later pairs respect each cut, $h$ sends it to
the corresponding target cut. Both meshes tend to zero. Indeed,
between any two distinct points we can choose two algebraic
points, and a cut separates them once both are marked.

On algebraic inputs both directions are effective. Wait for
the input to be marked and read its partner. To approximate
$h(x)$ for arbitrary $x\in[0,1]$, search in parallel for rational
points $a,b$ in $(-1,2)$ with
\[
                  a<x<b,\qquad h(b)-h(a)<2^{-n}.
\]
These are strict comparisons, and continuity guarantees success.
The midpoint of the two images, rounded to within $2^{-n-1}$,
suffices. The same procedure computes the inverse. Restriction
to $[0,1]$ preserves~\eqref{eq:mark}.

\subsection{A polynomial bound for each listed image}

Only a source insertion can move a previously assigned
approximation. We use the time spent preparing the insertion
to choose the exponent $m$ controlling the move. In this way
even a long comparison with a cut contributes only a small
error if we stop before it finishes.

Run the construction on an ordinary machine, with a counter
initially zero. Increment it at each ordinary step. Just before
a source insertion, prepare a request giving $v,u'$, the direction
of the move, the indices to be updated and an integer $b$ in unary
with $[v-2^{-b},v+2^{-b}]\subset J$. Charge all searches and
comparisons as ordinary steps. Increase the counter by one plus
the length of the request and take its new value as $m$ in
\eqref{eq:motion}. Thus $m>b$, and successive moves have strictly
increasing exponents.

The request covers only the computation and recording of the
new approximation. Approximate $v,u'$ to $m+6$ binary places,
compute the dyadic translation and record it together with $u'$
and the affected indices. Since the description lengths are
bounded by $m$, the bisection estimate gives a fixed effective
polynomial bound in $m+1$. The search for the next cut counts
as ordinary work.

To simulate the construction up to counter value $N$, stop before
processing any request that would take the counter past $N$.
There are at most $N$ ordinary steps and at most $N$ requests,
each of polynomial bit cost in $N+1$. Even scanning the entire
log at every step thus takes polynomial time.

Given $i$, run through the introduction of $i$ in advance and save
the configuration, including the counter and current approximation.
For precision $n$ resume up to $n+4$ if necessary. The remaining
motion is at most
\[
                      \sum_{m>n+4}2^{-m}=2^{-n-4}.
\]
Since the target mesh tends to zero, the limit is $h(a_i)$.
Rounding the current approximation to within $2^{-n-3}$ therefore
gives the required precision. If $L_i$ is the length of the saved
configuration, the simulation and rounding take time bounded by
an effective polynomial in $n+L_i+1$. The preliminary computation
of the configuration always terminates and is performed once,
outside the time bound for the resulting name.\qed

%% file: sections/roots.tex
\section{The ordinary transfer with a bounded set of roots}\label{app:roots}

We give a second construction for ordinary density. In the
extremal example one part carries the original problem and
the other $q$ parts are root classes. A tuple of distinct vertices
meeting a root class forms an edge if and only if it meets each
root class at most once. We describe the finite obstructions
explicitly so that the construction also applies to the study
of nearly extremal graphs.

Let $r\ge3$ and let $\F$ be a nonempty finite family of $r$-graphs,
each with an edge. Put $h=\max(\{r\}\cup\{v(F):F\in\F\})$ and
$\alpha=\pi(\F)$. Write $\D$ for the graphs receiving no homomorphism
from any member of $\F$. Let $\mathcal C_q$ consist of graphs in which
deleting at most $q$ vertices, called roots, leaves a graph in $\D$.
For a probability vector $x$ on $V(G)$ put
\[
   p(G,x)=r!\sum_{e\in E(G)}\prod_{v\in e}x_v,\qquad
   p^*(G)=\max_x p(G,x).
\]
Thus $p(G,x)$ is the probability of an edge in $r$ independent draws.
Define
\begin{align*}
 B_{q,r}(s)&=\sum_{j=0}^r\binom rj\frac{(q)_j}{q^j}s^j(1-s)^{r-j},\\
 \Phi_{q,r}(a)&=\max_{0\le s\le1}
                \bigl(B_{q,r}(s)-(1-a)(1-s)^r\bigr).
\end{align*}

\begin{proposition}\label{prop:root}
There is a computable $Q(r,h)>\max\{r,(r-1)(r-2)\}$ such that the
following holds for every $q\ge Q(r,h)$. Put
\[
 \begin{gathered}
 m=q^2,\qquad c=\binom r2,\qquad N=h\sum_{j=0}^q h^j,\\
 A=3r\left(\binom r3+\binom r4\right)+1,\qquad
 \gamma=1-\frac cq+\frac A{q^2}.
 \end{gathered}
\]
Every graph outside $\mathcal C_q$ has an induced subgraph outside
$\mathcal C_q$ of order at most $N$, and $\Phi_{q,r}(0)>\gamma+c/m$.

List all $r$-graphs $P\notin\mathcal C_q$ of order at most $N+m$
admitting a probability weighting $x$ in multiples of $1/m$ with
$p(P,x)>\gamma$. For each pair of vertices in no edge of $P$, adjoin
an edge consisting of the pair and $r-2$ private new vertices, obtaining
$E(P)$. The list is nonempty. Let $H$ be the categorical product of
all the $E(P)$, so an $r$-tuple is an edge exactly when it projects
to an edge in each factor. Then
\[
   H\not\longrightarrow T\quad(T\in\mathcal C_q),\qquad
   H\longrightarrow G\quad\text{if }p^*(G)>\Phi_{q,r}(\alpha),
   \qquad \pi(H)=\Phi_{q,r}(\alpha).
\]
\end{proposition}

\subsection{The threshold and the list}

The sampling estimates in the proof of \cref{lem:sample}, together
with approximation by blowups, give $\sup_{G\in\D}p^*(G)=\alpha$.
We first compute the effect of adding the roots. We claim that
\[
         \sup_{T\in\mathcal C_q}p^*(T)=\Phi_{q,r}(\alpha)=:\beta.
\]
Fix the total weight $s$ of the roots, padding their weights with
zeros if necessary. For each $j$, the probability that exactly
$j$ draws are roots and these roots are distinct is largest when
all $q$ weights are equal. Indeed, averaging two weights preserves
their sum and can only increase their product in the elementary
symmetric polynomial. Draws avoiding the roots contribute at most
$\alpha(1-s)^r$. This proves the upper bound.

Conversely, take a weighted graph in $\D$ with value arbitrarily
close to $\alpha$. Split each vertex into many clones of equal
weight, rescale the old weights to have sum $1-s$, and add $q$
roots of weight $s/q$ each. Include every simple edge meeting a
root. As the number of clones tends to infinity, collisions among
the old vertices have vanishing probability. Maximizing over $s$
gives the reverse bound. Also $\beta<1$, since $\alpha<1$ and
positive root mass entails a positive probability of collision.

We next bound the size of a witness to $G\notin\mathcal C_q$.
Build a tree starting at $S=\varnothing$. At each node $S$
choose the image $W_S$ of some $F\in\F$ in $G-S$. If $|S|<q$,
give $S$ the children $S\cup\{v\}$ for $v\in W_S$. The union of
the images has at most $N$ vertices. Suppose a set of at most
$q$ vertices meets every image. At each step choose a child by
adding a vertex in the intersection of this set with $W_S$.
Once we exhaust the set, the image at the resulting node is
disjoint from it, a contradiction.

By a union bound $B_{q,r}(s)\ge1-cs^2/q$. Taking $a=A+c+2$ and
$s=1-a/q$ gives
\[
 q^2\bigl(\Phi_{q,r}(0)-\gamma\bigr)
 \ge 2ca-A-ca^2/q-a^r/q^{r-2}>c
\]
for all sufficiently large $q$. In any weighted graph with
$p(G,x)>\gamma+c/m$, the empirical law $\widehat x$ of $m$ independent
draws satisfies
\[
           \E p(G,\widehat x)=\frac{(m)_r}{m^r}p(G,x)>\gamma .
\]
Thus a weighting of denominator $m$ and value above $\gamma$ can
be witnessed on at most $m$ vertices.

Now suppose $p^*(G)>\beta$. By monotonicity,
$\beta\ge\Phi_{q,r}(0)>\gamma+c/m$. Restrict $G$ to the support
of a maximizing weight vector of minimum support size. Every pair
in the restriction lies in an edge. Otherwise the objective is
linear in the split of their combined mass, and moving all this
mass to one endpoint preserves the maximum and reduces the support.

The restriction lies outside $\mathcal C_q$. The two witnesses
just constructed together induce a listed graph $P$. For each
uncovered pair of $P$, choose an edge covering it in the
restriction and use its remaining vertices as images of the
private vertices of $E(P)$. We can make these choices independently.
Large complete graphs have value above $\beta$, so the list is
nonempty. Projection now gives $H\to E(P)\to G$.

\subsection{Weights and products}

Let $P$ be listed and let $\mu$ maximize $p(P,\mu)$. On its support
the conditional edge probability given one entry is $p^*(P)$, by
first variation and averaging. Write $b=\max_x\mu(x)$ and
$S_j=\sum_x\mu(x)^j$. We need the two bounds
\begin{equation}\label{eq:root-moments}
                         b<r/q,\qquad S_2<1/q.
\end{equation}
Indeed $(1-b)^{r-1}\ge p^*(P)>1-c/q\ge1/2$ for large $q$. Integration
gives $(r-1)b/2\le1-(1-b)^{r-1}<c/q$. Now use the first two terms
of inclusion-exclusion on the pair collisions in $r$ draws, noting
$S_3\le bS_2$ and $S_2\le b$. We obtain
\[
 p^*(P)\le1-cS_2+3\binom r3 S_3+3\binom r4 S_2^2
        \le1-\left(c-\frac{A-1}{q}\right)S_2 .
\]
For $S_2\ge1/q$ this contradicts $p^*(P)>\gamma$.

\aside{Exact clique marginals.}
Fix $u\ge r$. For all sufficiently large $q$ we can sample an
ordered $u$-clique of $P$ so that each position has law $\mu$.
Indeed, start with independent draws $X_1,\ldots,X_u$. Given
any one entry, the probability of failure to form a clique,
including a collision, is at most $\epsilon=\binom ur c/q$ by
the conditional edge bound and a union bound. Choose $q$ so
that $(2u-1)\epsilon<1/3$. Apply the singleton case of
\cref{gl:law} below to $\mu^u$, with the cliques as the allowed
set and their indicator as the initial density. The correction
has absolute value less than one on this set, so the corrected
density is nonnegative.

\aside{A product estimate.}
The following observation will also be useful in Appendix~\ref{app:tensor}.
For a function $f$ on a product space write $f_S$ for its orthogonal
component centered in the coordinates of $S$ and constant in the
others. These components are obtained by expanding the identity
in each coordinate as averaging plus subtraction of the average.
Write $W(f)=\sum_i\|f_{\{i\}}\|_2^2$.

\begin{lemma}\label{lem:pairbound}
Let $(X_i,Y_i)$ be independent pairs, each with conditional
expectation operator of norm at most $\rho\le1$ on centered
functions in $L^2$. If $f(X),g(Y)$ take values in $[0,1]$ and
have means $x,y$, then their absolute covariance is bounded by
both
\[
 \rho\sqrt{xy}\qquad\text{and}\qquad
 \rho\sqrt{W(f)W(g)}+\rho^2\sqrt{xy}.
\]
If $M$ is the largest one-coordinate section mean of $f$, then
\begin{equation}\label{eq:energy}
 W(f)^4\le x^3\bigl(M^2W(f)+3W(f)^2\bigr),
 \qquad W(f)\le x(M^2+3x)^{1/3}.
\end{equation}
\end{lemma}
\begin{proof}
Conditional expectation acts separately in the coordinates.
It preserves the centered sets $S$ and contracts each component
by at most $\rho^{|S|}$. Apply Cauchy--Schwarz to the nonconstant
components, separating the singletons for the second bound.

Put $w=\sum_i f_{\{i\}}$. Its summands are independent, centered
and bounded in modulus by $M$. Thus, with $W=W(f)$,
\[
 W^4=(\E fw)^4\le x^3\E w^4\le x^3(M^2W+3W^2)
\]
by H\"older and the fourth moment expansion. Now use $W\le x$.
\end{proof}

\aside{A transition between distinct vertices.}
Partition the unit circle into arcs of lengths $\mu(x)$, one for each
positive weight. From a vertex choose a uniform point of its arc,
add a uniform shift in $[b,1-b]$ modulo one, and read the resulting arc.
This transition preserves $\mu$ and never returns to the same vertex,
up to null endpoints. On mean-zero functions the average over all shifts
is zero. Subtracting it shows that the $L^2$ operator norm on that
subspace is at most
\[
                  \frac{2b}{1-2b}\le \rho:=4r/q .
\]
Indeed each translation on the circle is an isometry and averaging
on each arc is a contraction.

Use independent transitions on the product and let $K$ be their
operator. If no transition leads from one set to another,
\cref{lem:pairbound} gives $xy\le\rho\sqrt{xy}$ for their measures.
Thus $xy\le\rho^2$. In particular a set with no internal transition,
called independent here, has measure at most $\rho$.

If an independent set has measure $x\ge24\rho^2$, apply the second
bound to its indicator on both sides. We get
$x^2\le\rho W+\rho^2x$, so $W\ge x^2/(2\rho)$ and $W^2\ge6x^3$.
By~\eqref{eq:energy},
\[
 M^2\ge W^3/(2x^3)\ge x^3/(16\rho^3).
\]
Thus some section has measure at least $\tfrac14(x/\rho)^{3/2}$.

\subsection{Excluding homomorphisms}

\begin{proof}[Completion of the proof of \cref{prop:root}]
Suppose $H\to T$ by a map $\varphi$, where $T\in\mathcal C_q$ with
root set $R$. Denote the listed graphs by $P_1,\ldots,P_d$, with
optimal laws $\mu_i$ on supports $X_i$. Two tuples of original vertices
differing in every coordinate lie together in an edge of $H$, by pair
coverage in each $E(P_i)$. Thus they have different images. If $d=1$,
deleting the preimages of the roots from $P_1$ already contradicts
$P_1\notin\mathcal C_q$. Assume $d\ge2$.

Take $\eta=2^{-k}$ for the least positive integer $k$ with
$3\eta<2^{-8r^2}$ and $(1+48r)\eta<1/2$, and put $u=\lceil h/\eta\rceil$.
In each factor sample an ordered $u$-clique independently as above.
Align equal positions to obtain a clique in $H$, each vertex having law
$\mu=\bigotimes_i\mu_i$. At most $h-1$ of its vertices map outside $R$,
since otherwise $T-R$ would receive a member of $\F$. By taking
expectations the mass mapping outside $R$ is below $\eta$.

For each $z\in R$ the fiber of $z$ in $\prod_i X_i$ is independent
under the product transition. Call $z$ heavy if this fiber has
mass greater than $\eta/q$. For large $q$, $\eta/q\ge24\rho^2$.
The section estimate therefore gives, for each heavy $z$, a
coordinate $i$ and a value $a_z\in X_i$ such that the corresponding
section has mass at least $m_0=\frac14(\eta/(4r))^{3/2}$. Assign
$z$ to $i$.

Every other section of this fiber in coordinate $i$ has mass at
most $e=\rho^2/m_0$. Indeed, a transition between the two sections
in the remaining coordinates would give two tuples differing
everywhere with the same image. The total mass missed by the
slices $\{x_i=a_z\}$ is thus at most $qe$ on the heavy fibers,
at most $\eta$ on the light fibers and less than $\eta$ outside
the root fibers. Take $qe<\eta$ to obtain a bound of $3\eta$.

Write $x_i$ for the number of heavy roots assigned to $i$ divided
by $q$, and $s_i$ for the mass of the union of their slices there.
By \cref{eq:root-moments} and Cauchy--Schwarz,
\[
 \sum_i x_i\le1,\qquad
 s_i\le\min\{rx_i,\sqrt{x_i}\},\qquad \prod_i(1-s_i)\le3\eta.
\]
Some $x_j>1-1/(2r)$. Otherwise $s_i\le1-1/(4r)$ for all $i$ and
$-\sum_i\log(1-s_i)\le4r^2$, contradicting the choice of $\eta$.
Now $\sum_{i\ne j}s_i<1/2$, so the product is at least
$(1-\sqrt{x_j})/2\ge(1-x_j)/4$. Thus all but at most $12\eta q$
roots are heavy and assigned to $j$.

Fix a point $w$ of the product over the remaining coordinates.
Consider the line of images $\varphi(x,w)$ as $x$ ranges over
\emph{all} vertices of $P_j$, including those of weight zero.
For $z\in R$ let $Z_z$ consist of the $w$ for which $z$ occurs
at least twice on the line. Two such lines cannot be joined by
a transition, since we could choose occurrences of $z$ at
distinct vertices of $P_j$. Hence $Z_z$ is independent. If $z$
is heavy and assigned to $j$, we can choose an occurrence other
than $a_z$, so there is also no transition from the chosen section
of its fiber to $Z_z$. Consequently
\[
              \mu_{-j}\Bigl(\bigcup_{z\in R}Z_z\Bigr)
                \le qe+12\eta q\rho<(1+48r)\eta<1/2 ,
\]
where $\mu_{-j}$ is the product law on the other coordinates.

Sample aligned cliques in the remaining coordinates. The expected
number of positions outside this union exceeds $u/2\ge h$, so
we can choose $h$ such positions $w_1,\ldots,w_h$ in one outcome.
Each root occurs for at most one $x\in V(P_j)$ among the images
$\varphi(x,w_\ell)$. Indeed, two occurrences at distinct $x,y$
on one line are excluded by the choice of the lines. On different
lines the corresponding tuples differ in every coordinate.

Delete from $P_j$ every vertex mapping to a root at any chosen
position. This deletes at most $q$ vertices. If some $F\in\F$
mapped to the remaining graph, assign its vertices distinct
positions among the $w_\ell$. Pairing their images in $P_j$ with
these positions gives a homomorphism into $H$, hence one into
$T-R$, a contradiction. Thus the remaining graph lies in $\D$,
contrary to $P_j\notin\mathcal C_q$. This proves the exclusion.

For an explicit algorithm take $Q(r,h)$ to be the first integer
$q>\max\{2c,4r,a,(r-1)(r-2)\}$, with $a=A+c+2$ as above, for which
\[
  \frac{ca^2}q+\frac{a^r}{q^{r-2}}<1,\quad
  (2u-1)\binom ur\frac cq<\frac13,\quad
  24q\rho^2<\eta,\quad q\rho^2/m_0<\eta .
\]
All four left sides decrease to zero. These inequalities suffice
for every estimate above. The list and the extensions are obtained
by finite search.
Finally the graphs receiving no homomorphism from $H$ include
$\mathcal C_q$ and have $p^*$ at most $\beta$. Applying
\cref{lem:sample} and taking blowups as before yields $\pi(H)=\beta$.
\end{proof}

%% file: sections/tensor.tex
\section{The transversal estimates}\label{app:tensor}
The estimates in \cref{gt:tensor} must hold uniformly in the
number $N$ of factors. In particular, we cannot afford an error
of order $1/n$ for each factor. We first allow repetitions so
that the entries in each prescribed row can be sampled
independently and uniformly. We then bound the cost of removing
repetitions in the entire product by $O_k(1/n)$.

Both estimates use successive exposure of the coordinates.
A change in the probability of a rectangle involves at least
two positions. In \cref{sec:marginalcost} we average these two
positions in opposite directions. In \cref{sec:tworows} we
retain a row through each of them. In either case the resulting
sum of squared norms is bounded independently of $N$.

\subsection{Correcting marginals}\label{sec:correction}
Use a finite product probability space with $k$ entries. Let $T_A$
denote averaging with the entries in $A$ fixed. For a nonempty
collection of rows let $\B$ be its downward closure, including
$\varnothing$, and put
\[
  \mathcal P=\sum_{B\in\B}\sum_{A\subseteq B}(-1)^{|B|-|A|}T_A .
\]
This keeps precisely the orthogonal components indexed by $\B$
in the decomposition before \cref{lem:pairbound}. In particular
$T_R\mathcal P=T_R$ on every row $R$. Write $c$ for the sum
of the absolute coefficients after collecting terms. We have
$c\le3^k$, and $c=2k-1$ for the collection of all singletons.

\begin{lemma}[Correction on an allowed set]\label{gl:law}
Suppose $E$ is missed with probability at most $\eps$ conditional
on any row, and $c\eps<1$. If $g$ vanishes outside $E$ and
$\|T_Rg-1\|_\infty\le\delta$ on every row, one may change $g$
on $E$ by at most $c\delta/(1-c\eps)$ in supremum norm so that
all its row averages are one.
\end{lemma}
\begin{proof}
Put $h=\mathcal P(1-g)$. The error bound passes to subrows,
so $\|h\|_\infty\le c\delta$. Adding $h$ to $g$ would give the
desired row averages but might change $g$ outside $E$. Add
$\ind_E h$ instead. On row $R$ the remaining error is
$T_R(\ind_{E^c}h)$, of norm at most $c\eps\delta$. Iterating
this correction and summing the geometric series gives the bound.
\end{proof}

\subsection{Two laws for each factor}
Let $\sigma$ denote the uniform law on $[n]$. Omit the factor
index, put $p=k-s$, $\eps=k\lambda^p$, and take $n$ large enough
that $1/n\le\lambda^{2k}$. Enlarge $E$ by all tuples with a
repetition. Now \emph{every} prescription on a row has failure
probability at most $\eps$ under independent uniform completion.

\aside{Keeping well-supported tuples.}
We first ensure that every partial assignment occurring in the
support has many completions. For $A\subsetneq[k]$ let $d_A$
be the conditional probability of failure given the entries in
$A$. Put $\theta=2^{-k-6}$ and let $D$ consist of the allowed
tuples satisfying $d_A\le\theta^{k-|A|}$ for all such $A$.
We use the identity
\[
                    T_B d_A=d_{A\cap B}
\]
to estimate the loss in two cases. If $B$ is a prescribed row,
then $d_{A\cap B}\le\eps$. Markov's inequality and a union bound
therefore give $T_B\ind_{D^c}=O_k(\eps)$.

Now fix a proper partial assignment on $B$ occurring in $D$.
All conditions with $A\subseteq B$ already hold. For
$A\nsubseteq B$ the probability of violating the condition is at
most $\theta^{|A|-|A\cap B|}\le\theta$, again by Markov's
inequality. Including the original failure, the total loss is
at most $(1+2^k)\theta<1/4$.

Apply \cref{gl:law} to $\ind_D$ with the prescribed rows.
We obtain a law $Q$ supported on $D$ with density $1+O_k(\eps)$
there relative to $\sigma^k$ and $Q_R=\sigma^R$ on every row.

Remove all repeated tuples from this density. Given any one
entry, the mass lost is $O_k(1/n)$. Apply \cref{gl:law} again,
now with singleton rows and with the injective part of $D$ as
the allowed set. Given any entry, the probability of missing
this set is $O_k(\eps)$, so the correction is $O_k(1/n)$. The
resulting law $P$ is supported on genuine records and has uniform
singleton marginals. For each position $j$ we have
\begin{equation}\label{eq:change}
                  |P-Q|_j\le O_k(1/n)\,\sigma .
\end{equation}
Here we take the absolute value of each atom of $P-Q$ before projecting.

\aside{Conditional expectations.}
Under either law, conditioning a position on all the others gives
a density bounded by four relative to $\sigma$. Indeed, every
occurring prescription has completion probability at least
$3/4-O_k(1/n)$ before weighting. The full density is at most
$1+O_k(\eps)$ and has integral one, hence is within $O_k(\eps)$
of one in $L^1$. The same holds for the marginal on the other
positions. By subtraction the conditional density differs from
one by $O_k(\eps)$ in $L^1$ averaged over that marginal, hence
by $O_k(\sqrt\eps)$ in $L^2$.

Let $T$ average a function of one entry conditionally on any
subset of the others. For centered $h$, Cauchy--Schwarz gives
$\|Th\|_\infty\le2\|h\|_2$ and
$\|Th\|_2\le O_k(\sqrt\eps)\|h\|_2$. We record the consequence
\begin{equation}\label{gt:hc}
 \|Tf\|_m\le\|f\|_2,\qquad
 m=\text{largest even integer at most }\frac{\log(1/\lambda)}{2\log 3}.
\end{equation}
Indeed normalize $\|f\|_2=1$ and write $f=b+h$ with $b$ constant
and $h$ centered. In the expansion of $\E(b+Th)^m$ the linear
term vanishes. The terms of degree at least two have total
absolute value at most $3^m\|Th\|_2^2\le\|h\|_2^2$ for small
$\lambda$. Now $|b|^m+\|h\|_2^2\le1$.
The same bound holds on any product of factors. Apply it in
one coordinate at a time, using Minkowski's inequality to move
the $L^2$ norm outside the $L^m$ norm at each step.

\subsection{The cost of removing repetitions}\label{sec:marginalcost}
Write $X_v$ for the vector in position $v$ and use subscripts
$P,Q$ for the products of the corresponding laws.
For any $0\le f_v\le1$ we claim that
\begin{equation}\label{eq:replace}
 \left|\E_P\prod_v f_v(X_v)-\E_Q\prod_v f_v(X_v)\right|
                       =O_k(1/n).
\end{equation}
Pass from $Q$ to $P$ by replacing the factors from left to right.
At step $i$ the earlier coordinates have law $P$ and the later
ones have law $Q$. We use these two groups of coordinates to
average two different positions.

Write $D_i f$ for the difference between $f$ and its average in
coordinate $i$. Expand each $f_v$ as its average plus $D_i f_v$.
Since $P_i$ and $Q_i$ have the same singleton marginals, terms
with fewer than two differences cancel. Fix a set of at least
two positions carrying differences and choose two of them, $u,w$,
independently of $i$.

For position $u$ let $T_j$ average its entry in coordinate $j$
conditionally on the other entries of that coordinate under
$P_j$. Write $T_{<i}=T_1\cdots T_{i-1}$. By the centered norm
bound in the preceding subsection,
\[
 \|T_{<i} f\|_2^2-\|T_{\le i} f\|_2^2
                  \ge \tfrac34\|T_{<i}D_i f\|_2^2 .
\]
Indeed $T_i$ fixes the average in coordinate $i$ and contracts
the centered part to at most half its norm. Thus
$\sum_i\|T_{<i}D_i f\|_2^2\le\tfrac43\|f\|_2^2$ by telescoping.
The same estimate holds from right to left with operators
$U_{>i}$ for position $w$ under $Q$.

Condition on all entries except $X_{u,<i}$ and $X_{w,>i}$.
These vectors involve disjoint coordinates and hence are
conditionally independent. We may thus replace the differences
at $u$ and $w$ by their respective conditional averages. All
other factors have absolute value at most one. Cauchy--Schwarz
with respect to the product of $P_{<i},|P_i-Q_i|,Q_{>i}$ bounds
the contribution by
\[
  \frac{O_k(1)}n\,
     \|T_{<i}D_i f_u\|_2\,\|U_{>i}D_i f_w\|_2 .
\]
Here each norm uses only one entry in coordinate $i$, so
\eqref{eq:change} applies. Sum over $i$ by Cauchy--Schwarz and
use the two telescoping estimates. Summing over the at most $2^k$
sets of difference positions proves~\eqref{eq:replace}.

\subsection{Exposing a block of coordinates}\label{sec:tworows}
Group equal row collections into consecutive blocks. There are at
most $2^{2^k}$ blocks. Put the block with $p=1$ first if present.
It is unique since balance then forces all $(k-1)$-sets to be rows.

We work under $Q$. For $0\le f_v\le1$ write $a_v=\E f_v$ and put
\[
 F_{v,i}=\E[f_v(X_v)\mid X_{v,1},\ldots,X_{v,i}],
 \qquad Z_{v,i}=F_{v,i}-F_{v,i-1}.
\]
We have $F_{v,0}=a_v$ and, by orthogonality,
$\sum_i\E Z_{v,i}^2\le a_v$.
To compare $\E\prod_v F_{v,i}$ at the two ends of a block $L$,
expand each step using $F_{v,i}=F_{v,i-1}+Z_{v,i}$. A nonempty
set $A$ of increment positions contributes zero whenever a row
contains $A$, by independence on that row. For every other $A$
put $G_{v,i}=|Z_{v,i}|$ on $A$ and $G_{v,i}=F_{v,i-1}$ elsewhere.
The contribution under the independent law vanishes. Subtracting
it bounds the absolute contribution by $\int_L\prod_v G_{v,i}$,
where
\begin{equation}\label{eq:changeblock}
 \int_L W_i\coloneqq\sum_{i\in L}\int \E_{<i}W_i\,d|Q_i-\sigma^k|.
\end{equation}
In this notation we average the past under $Q$, integrate the
current entries against the absolute difference and sum over
the block. The projection of $|Q_i-\sigma^k|$ onto any row $R$
is bounded by $O_k(\lambda^p)\sigma^R$. Indeed, the two row
marginals agree, so the positive and negative parts have equal
projections, and the density of $Q_i$ is at most $1+O_k(\lambda^p)$.

\aside{The cost of retaining a row.}
For $u\in A\cap R$ put
\[
 H_{u,R,i}=Z_{u,i}^2\prod_{v\in R\setminus\{u\}}G_{v,i},
 \qquad b_v=F_{v,\min L-1}.
\]
We claim
\begin{equation}\label{gt:retain}
       \int_L H_{u,R,i}\le O_k(\lambda^p)\,\E\prod_{v\in R} b_v.
\end{equation}
Indeed, use the row projection bound and condition on all earlier
blocks. Within $L$ the positions in $R$ are independent. Each
$G_{v,i}$ has conditional mean at most $2b_v$, while the sum
of the conditional second moments of $Z_{u,i}$ is at most $b_u$.

Choose a row $R$ meeting $A$, a position $u\in A\cap R$ and
a position $w\in A\setminus R$. Since $R$ contains $u$ but
omits $w$, balance gives a row $R'$ containing $w$ but omitting
$u$. Moreover, we can require $R$ to omit any specified position
$z$. Otherwise every row meeting $A$ would contain $z$. By
balance each member of $A$ would then lie in exactly the same
rows as $z$, contrary to the choice of $A$. Since
\[
 \prod_v G_{v,i}\le(H_{u,R,i}H_{w,R',i})^{1/2},
\]
Cauchy--Schwarz bounds $\int_L\prod_v G_{v,i}$ by the geometric
mean of the two row bounds in~\eqref{gt:retain}.

\aside{Consequences for rectangles.}
Put $\nu=\lambda^{1+1/(2k)}$. Suppose $a_v\le x$ on a proper
set $S$ of positions, with $\nu\le x\le1$. On every initial
segment of whole blocks we have
$\E\prod_{v\in S}F_{v,i}=O_k(x^{|S|})$.
Indeed this holds initially. Assuming it for all proper sets at
the start of $L$, apply~\eqref{gt:retain} on the two rows, choosing
$R$ to omit a position outside $S$. Even with arbitrary functions
off $S$, the change of the full product expectation is at most
\begin{equation}\label{eq:block}
 O_k(\lambda^p)x^{(|R\cap S|+|R'\cap S|)/2}
 \le O_k(\lambda^p)x^{|S|-p+1/2}=o(x^{|S|}),
\end{equation}
for each $A$, since $\lambda^p/\nu^{p-1/2}\to0$.
Taking the other functions to be one proves the induction.
When $S=[k]$ the two rows are still proper, so the change is
$O_k(\lambda^p)x^{k-p}$ without the extra half power.

For part (i) of \cref{gt:tensor}, scale the indicators down to a
common mean $x=C\lambda$. For large $C$ the total error is less
than $x^k/2$. For (ii) scale to means $\nu$ on $S$ and $3/4$
off $S$. The error in~\eqref{eq:block} is negligible compared
with the initial product. In both cases take $n$ large enough
in~\eqref{eq:replace} to obtain positive probability under $P$.

\aside{Arbitrary means.}
For (iv) put $D=\prod_v a_v$. If the block with $p=1$ occurs,
it comes first, so $b_v=a_v$. Its two distinct rows cover $[k]$,
and~\eqref{gt:retain} bounds the change by
\[
 O_k(\lambda)
       \left(\prod_{v\in R}a_v\prod_{v\in R'}a_v\right)^{1/2}
       \le O_k(\lambda)\sqrt D .
\]
The other blocks together cost $O_k(\lambda^2)$ by taking $x=1$.
In the absence of a transversal, \eqref{eq:replace} now gives
$D\le O_k(\lambda)\sqrt D+O_k(\lambda^2)$ for large $n$, proving (iv).

\subsection{Finding a large section}
For part (iii) scale the indicators to a common mean
$a=\lambda/4$ and suppose every section has mean at most $M$.
We shall show that for small $M$ the total change over the blocks
is too small to cancel the initial product $a^k$.

\aside{One free position.}
Suppose the block with $p=1$ is present. It comes first.
Expose its first $k-2$ positions. The last two positions
still have uniform marginals by independence on every proper
set. Their conditional law is a product of pairs. Each pair has
density at most $1+O_k(\lambda)$ relative to independent entries.
Each row and column of the difference from one thus has absolute
integral $O_k(\lambda)$, giving centered operator norm at most
$\rho=O_k(\lambda)$ by Cauchy--Schwarz.

Averaging over later blocks preserves the section bound $M$.
Apply the second estimate of \cref{lem:pairbound} to the last
two functions. By independence of the exposed positions
and~\eqref{eq:energy} the change in the first block is at most
\[
      a^{k-2}\bigl(\rho a(M^2+3a)^{1/3}+\rho^2a\bigr).
\]
\aside{At least two free positions.}
Suppose now that $p\ge2$. Fix a set $A$ of increment positions
contained in no row and choose $R,R',u,w$ as above. Each bound
in~\eqref{gt:retain} is $O_k(\lambda^p a^s)=O_k(a^k)$. It suffices
to improve one of the two bounds by a small factor. Since at
least two positions lie outside $R$, we can choose
$j\notin R\cup\{w\}$. Then
\[
 \prod_v G_{v,i}
 \le (H_{u,R,i} G_{j,i} H_{w,R',i})^{1/2}.
\]
Write $H_i=H_{u,R,i}$. We estimate the weighted average of
$G_{j,i}$ with weight $H_i$. For fixed current entries, let
$U_i$ be the conditional mean of $G_{j,i}$ given the past of
$R$. Replacing $G_{j,i}$ by $U_i$ preserves the weighted integral,
since $H_i$ uses only the past and present of $R$.

Put $d=m/2$ with $m$ from~\eqref{gt:hc}. We claim
\[
              \int_L H_i U_i^d\le O_k(\lambda^p)(M+a)^{d/2}.
\]
Since $d$ grows proportionally to $\log(1/a)$, we have
$a^{-k/d}=O_k(1)$. With $\int_L H_i=O_k(a^k)$, H\"older gives
\[
 \int_L H_iG_{j,i}=\int_L H_i U_i
  \le \left(\int_L H_i\right)^{1-1/d}
      \left(\int_L H_i U_i^d\right)^{1/d}
  = O_k(a^k)\sqrt{M+a}.
\]

To prove the claim, first let $j\in A$, so $G_{j,i}=|Z_{j,i}|$.
Fix its current entry $x$. The section bound gives
$e_i(x)=\E_{<i} Z_{j,i}^2\le \E_{<i}|Z_{j,i}|\le M+a$.
By~\eqref{gt:hc} on the past, $\E_{<i}U_i^d\le e_i(x)^{d/2}$.
Bound $H_i$ by one and project onto $j$. This suffices since
\[
 \sum_{i\in L}\int e_i^{d/2}\,d\sigma
 \le (M+a)^{d/2-1}\sum_{i\in L}\E Z_{j,i}^2
 \le (M+a)^{d/2-1}a .
\]

If $j\notin A$, then $G_{j,i}=F_{j,i-1}$. Write $\mathcal F_i$
for the history of $R$ through step $i$. By independence of
future coordinates $U_i=\E[V\mid\mathcal F_{i-1}]$, where
$V=\E_Q[f_j\mid X_R]$. Use $H_i\le Z_{u,i}^2$ and project onto
$R$. With $h_i=\E[Z_{u,i}^2\mid\mathcal F_{i-1}]$, Jensen gives
\[
 \int_L H_i U_i^d\le O_k(\lambda^p)\E\sum_{i\in L} h_i U_i^d
 \le O_k(\lambda^p)\E\left[V^d\sum_{i\in L}h_i\right].
\]
To bound the last expression, note that $F_{u,i}$ is a
$[0,1]$-valued martingale in this history. Thus $0\le h_i\le1$
and the conditional expected sum of later $h_\ell$ is at most
one by orthogonality. Expanding the square gives
\[
 \E\Big(\sum_{i\in L}h_i\Big)^2
 \le \E\sum_{i\in L}h_i\Big(1+2\E\Big[\sum_{\ell\in L,\,\ell>i}
                  h_\ell\ \Big|\ \mathcal F_{i-1}\Big]\Big)\le3a .
\]
Since $\|V\|_{2d}\le\sqrt a$ by~\eqref{gt:hc}, Cauchy--Schwarz
proves the claim.

Use the ordinary estimate~\eqref{gt:retain} on $R'$. By
Cauchy--Schwarz and~\eqref{eq:replace}, the absence of a
transversal implies
\[
 a^k\le O_k(1/n)+O_k(a^k)
       \bigl((M^2+3a)^{1/3}+(M+a)^{1/4}\bigr).
\]
Choose $\tau$ small, then $\lambda$ small and $n$ large. This is
impossible if $M\le\tau$, proving (iii).

All choices are effective. We used boundedly many blocks, geometric
series and estimates uniform in the number of factors.